\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\newcommand{\versiondate}{December 29, 2026}
\hypersetup{
  pdftitle={A Szpiro-type inequality and Shafarevich finiteness for Drinfeld modules (Version 2.1)},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 2.1, \versiondate}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}
\newtheorem{introthm}{Theorem}

\newtheorem{claim}[theorem]{Claim}
\newtheorem{introclaim}[introthm]{Claim}
\newtheorem*{introclaimCp}{Claim C$'$}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Fq}{\mathbb{F}_q}

\newcommand{\kbar}{\overline{k}}
\newcommand{\Ahat}{\widehat{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cD}{\mathcal{D}}

\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\fD}{\mathfrak{D}}
\newcommand{\fm}{\mathfrak{m}}
\newcommand{\fp}{\mathfrak{p}}

\newcommand{\fst}{\mathfrak{f}_*}
\newcommand{\fArt}{\mathfrak{f}_{\mathrm{Art}}}
\newcommand{\hmod}{h_{\mathrm{mod}}}
\newcommand{\Hv}{\mathcal{H}^{\vee}}
\newcommand{\Pp}{P_p}
\newcommand{\Qq}{Q_q}
\newcommand{\ins}{\mathrm{ins}}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Fix}{Fix}

\DeclareMathOperator{\divv}{div}
\DeclareMathOperator{\PrePer}{PrePer}

\title[A Szpiro-type inequality for Drinfeld modules]{A Szpiro-type inequality and Shafarevich finiteness\\ for Drinfeld modules}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}


\begin{document}

\begin{abstract}
Let $q$ be a power of a prime $p$, let $k=\Fq(t)$, and let $L$ be a finite
extension of $k$.  For a Drinfeld $\Fq[T]$-module $\phi$ of rank $r\ge2$ over
$L$ with characteristic map $T\mapsto t$ we prove an explicit upper bound for
its stable modular height that is linear in the degree of a conductor
$\fst(\phi)$.  This conductor is defined intrinsically from the Galois
representations on the Tate modules of $\phi$: it consists of the places of
bad reduction together with the largest wild upper ramification break at
every place, including the places over $\infty$.  The coefficient of
$s\deg\fst(\phi)/[L:k]$ is $q/(q-1)$ in every rank, where $s$ is the
inseparable degree of $L/k$, and in rank two the bound
reads $h(j(\phi))\le q(q+1)\bigl[1+s\bigl((c_L(2g_L-2)+\deg\fst(\phi))/[L:k]
+2+4p/(p-1)\bigr)\bigr]$, where $g_L$ is the genus of $L$ and $c_L$ the
degree over $\Fq$ of its field of constants.  No open image theorem is used.  As a consequence, over a fixed $L$ there are only
finitely many $L$-isomorphism classes of Drinfeld modules of given rank and
bounded conductor, with an explicit count.  Conversely, the wild part of the
conductor is bounded by an explicit multiple of the height.  We also determine
how much a single torsion marking can replace the conductor.
For modules
with good reduction outside a fixed finite set $S$ of places containing the
places over $\infty$, in every rank, a single point of exact order of degree
at least $r+1$, a single cyclic subgroup of squarefree order of degree at
least $r+1$, or a single cyclic subgroup of order $T^{m}$ with $m\ge r^2+1$
bounds the height linearly in the wild different of its field of definition
at $S$ (for a point or a squarefree subgroup, also in the degree of its
order).  In rank $r\ge3$ a rational
point of exact order of degree $r$ does not.  The proofs use a
logarithmic estimate for Moore determinants, a rotation of the
Kodaira--Spencer class by an isogeny, and the Kummer theory of Drinfeld
modules with good reduction.  The following are stated as
claims: the wild ramification at $\infty$ cannot be omitted, since there are
rank-two modules with
endomorphism ring $\Fq[T]$, good reduction at all finite places outside a
fixed one, bounded finite conductor and unbounded height; in rank two a
cyclic subgroup of order $T^3$ suffices and one of order $T^2$ does not, and
the normalized different of the field of definition of a single cyclic
subgroup of order $T^m$, $m\ge3$ ($m\ge4$ if $q=2$), bounds the height with
an explicit constant for every $q$, without any hypothesis on the reduction; and
with the uniform open image result for rank-two Drinfeld modules of the
author's earlier work this gives a two-sided law for the different of
individual division fields.
\end{abstract}

\maketitle

\begin{center}
\small Version 2.1, \versiondate
\end{center}

\section{Introduction}
\label{sec:intro}

\subsection{Setting}
\label{subsec:setting}

Let $q$ be a power of a prime $p$, let $A=\Fq[T]$, and let $k=\Fq(t)$,
regarded as an $A$-field through $T\mapsto t$.  Throughout, $L$ is a finite
extension of $k$, not necessarily separable.  We write
\[
  D=[L:k],\qquad s=[L:k]_{\ins},\qquad c_L=[\mathbb{F}_L:\Fq],\qquad
  \kappa_L=\frac{c_L(2g_L-2)}{D},
\]
where $\mathbb{F}_L$ is the full constant field of $L$ and $g_L$ the genus.
Places $v$ of $L$ have degrees $\deg v$ over $\Fq$, and valuations have value
group $\mathbb{Z}$ on $L$.  A place is \emph{infinite} if $v(t)<0$ and
\emph{finite} otherwise.  A Drinfeld $A$-module of rank $r$ over $L$ with
characteristic map $T\mapsto t$ is given by
\begin{equation}\label{eq:phiT}
  \phi_T=tX+\sum_{i=1}^{r}a_iX^{q^i},\qquad a_i\in L,\ a_r\ne0,
\end{equation}
and we always mean such modules (generic characteristic) unless the contrary
is said \cite{Dri74,Gos96,Pap23}.  Two modules are isomorphic over a field
$F\supseteq L$ if they are conjugate by a scalar of $F^\times$.

We use the \emph{stable modular height}
\begin{equation}\label{eq:hmod-intro}
  \hmod(\phi)=\frac1D\sum_v\deg v\,\max_{1\le i\le r}\frac{-v(a_i)}{q^i-1},
\end{equation}
where zero coefficients are omitted from the maximum.  It does not change
under isomorphism or under finite extension of $L$, and in rank two
$\hmod(\phi)=h(j(\phi))/(q^2-1)$ for the invariant $j=a_1^{q+1}/a_2$ and the
absolute height $h$ normalized by $h(t)=1$ (Section~\ref{sec:prelim}).

For a place $v$ let $I_v^u$ ($u\ge0$) be the upper ramification subgroups of
a decomposition group at $v$, with $I_v^0=I_v$ the inertia group.  Let
$V_\lambda(\phi)$ be the rational $\lambda$-adic Tate module for a prime
$\lambda$ of $A$, taken different from the residue characteristic of $v$ when
$v$ is finite.  Put
\[
  \beta_v(\phi)=\sup\{u>0:\ I_v^u\text{ acts nontrivially on }V_\lambda(\phi)\},
\]
the empty supremum being zero.  We show that $\beta_v(\phi)$ is finite and
does not depend on $\lambda$ (Theorem~\ref{thm:local}).  The \emph{conductor}
of $\phi$ is the $\mathbb{Q}$-divisor
\begin{equation}\label{eq:fstar-intro}
  \fst(\phi)=\sum_{v\ \text{finite, bad}}[v]+\sum_{v}\beta_v(\phi)[v],
\end{equation}
the first sum over the finite places of bad reduction and the second over all
places, the infinite ones included.  It is bounded above by the Artin-type
conductor $\fArt(\phi)=\sum_v n_v(\phi)[v]$ of Definition~\ref{def:conductors},
and its degree is $\deg\fst(\phi)=\sum_v\deg v\,\mathrm{coeff}_v\fst(\phi)$.
Finally we write
\[
  \Pp=\frac{p}{p-1},\qquad \Qq=\frac{q}{q-1},
\]
and $\sigma_\infty$, $\sigma_0$ for the normalized degrees
$\frac1D\sum\deg v$ of the sets of places with $v(t)<0$ and with $v(t)>0$
respectively; both are at most $1$.

\subsection{The conductor and the height}

\begin{introthm}
\label{thm:A}
Let $\phi$ be a Drinfeld $A$-module of rank $r\ge2$ over $L$.  Then
\begin{align*}
  \hmod(\phi)&\le \Qq\Bigl[1+s\Bigl(\kappa_L+\sigma_\infty+\sigma_0
  +\frac{\deg\fst(\phi)}{D}+2\Pp r\Bigr)\Bigr]\\
  &\le \Qq\Bigl[1+s\Bigl(\frac{c_L(2g_L-2)+\deg\fst(\phi)}{D}+2+2\Pp r\Bigr)\Bigr].
\end{align*}
In rank two,
\[
  h(j(\phi))\le q(q+1)\Bigl[1+s\Bigl(\frac{c_L(2g_L-2)+\deg\fst(\phi)}{D}
  +2+4\Pp\Bigr)\Bigr].
\]
The same bounds hold with $\fArt(\phi)$ in place of $\fst(\phi)$.
\end{introthm}

The inseparable degree $s$ is that of $L/k$, that is, of the characteristic
map; no separability of the $j$-invariant or of any other modular coordinate
is assumed.  The proof uses no open image theorem.  No optimality of the constants is asserted.
A positive term not involving the conductor is unavoidable: there are
modules with nonconstant $j$-invariant and $\fst(\phi)=0$
(Remark~\ref{rem:field-term}).

\begin{introthm}
\label{thm:B}
Fix $L$, an integer $r\ge2$ and a real number $B\ge0$.  There are only
finitely many $L$-isomorphism classes of Drinfeld $A$-modules $\phi$ of rank
$r$ over $L$ with $\deg\fst(\phi)\le B$.  The same holds with $\fArt$ in place
of $\fst$.  Equivalently, for every finite set $S$ of places of $L$
containing the infinite places there are only finitely many $L$-isomorphism
classes of rank-$r$ modules with good reduction outside $S$ and
$\sum_{v\in S}\beta_v(\phi)\deg v\le B$.
\end{introthm}

Theorem~\ref{thm:B} is the analogue for Drinfeld modules of the finiteness
theorem that Shafarevich conjectured and Faltings proved for abelian
varieties over number fields \cite{Fal83}, with the conductor in place of the
set of places of bad reduction.  An explicit count is given in
Theorem~\ref{thm:shaf}.  The converse inequality is the following.

\begin{introthm}
\label{thm:C}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\phi$ of rank $r\ge2$ over $L$,
  \[
    \frac1D\sum_v\beta_v(\phi)\deg v\le C_{q,r}\,\hmod(\phi),\qquad
    C_{q,r}=\Pp\,\frac{r(q^r-1)^2q^{2-r}}{(q-1)^2}.
  \]
\end{enumerate}
\end{introthm}

So for a fixed set $S$ of places containing the infinite ones and the bad
ones, bounding $\sum_{v\in S}\beta_v\deg v$ is equivalent to bounding the
height, with explicit linear constants in both directions.  The inequality of
Theorem~\ref{thm:A} is a statement about a geometric quantity, the height,
in terms of a Galois-theoretic one; Theorem~\ref{thm:C}(a) is the easier
converse.

We state as a claim (Section~\ref{subsec:status}; the labels continue those
of Theorem~\ref{thm:C}) that the conductor cannot be replaced by the set of
bad places, and that the infinite places cannot be dropped from it:

\begin{introclaimCp}
\begin{enumerate}[label=\textup{(\alph*)},start=2]
\item Over $k$, the rank-two modules $\phi^{(n)}_T=tX+t^nX^q+X^{q^2}$ have
  good reduction at every finite place, and $\hmod(\phi^{(n)})=n/(q-1)$.
\item Over $k$, the rank-two modules $\psi^{(n)}_T=tX+(t^n+1)X^q+tX^{q^2}$
  \textup{(}$n\ge1$\textup{)} satisfy $\End_{\kbar}(\psi^{(n)})=A$ and have good reduction at every
  finite place except $t=0$; the terms of $\fst(\psi^{(n)})$ at the finite
  places have total degree bounded independently of $n$, and
  $h(j(\psi^{(n)}))=n(q+1)$.
\end{enumerate}
\end{introclaimCp}

\subsection{Torsion markings}

Instead of bounding the conductor one can ask for a single torsion structure
with bounded wild ramification.  For a finite set $S$ of places of $L$ and a
finite separable extension $M/L$ let
\[
  W_S(M/L)=\frac1D\sum_{v\in S}\deg v\;\frac{1}{[M:L]}\sum_{w\mid v}
  f_w\,(d_w-e_w+1),
\]
the normalized wild different of $M/L$ at $S$; here $e_w$, $f_w$, $d_w$ are
the ramification index, the residue degree and the different exponent.  Put
$\sigma_S=\frac1D\sum_{v\in S}\deg v$.

\begin{introthm}
\label{thm:D}
Let $\phi$ have rank $r\ge2$ and good reduction outside a finite set $S$ of
places of $L$ containing the infinite places, and put
$K_{q,r}=2(rq^r+r+1)/(q-1)^2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $x\in L^{\rm sep}$ has exact order $a$, with $a\in A$ monic of degree
  $n\ge r+1$, then
  $\hmod(\phi)\le K_{q,r}\,s\,\bigl(\kappa_L+\sigma_S+W_S(L(x)/L)+2n\bigr)$.
\item If $C$ is a cyclic $A$-submodule of squarefree order $a$ of degree
  $n\ge r+1$, the bound of \textup{(a)} holds with $L(C)$, the field of
  definition of $C$, in place of $L(x)$.
\item If a cyclic submodule of order $T^m$, with $m\ge r^2+1$, is defined
  over a finite separable extension $E/L$, then
  \[
    \hmod(\phi)\le K_{q,r}\,s\,\bigl(\kappa_L+\sigma_S+W_S(E/L)
    +\Pp r(r^2+1)\theta_S+2(r+1)\bigr),
  \]
  where $\theta_S=\frac1D\sum v(t)\deg v\le1$, the sum over the $v\in S$
  with $v(t)>0$.
\end{enumerate}
\end{introthm}

No hypothesis on the endomorphism ring is needed.  The degree $r+1$ in (a)
cannot be lowered to $r$ once $r\ge3$:

\begin{introthm}
\label{thm:E}
Fix $q$, an integer $r\ge3$ and a monic $a\in A$ of degree $r$.  There are a
finite separable extension $L/k$, a finite set $S$ of places of $L$ and
infinitely many Drinfeld $A$-modules of rank $r$ over $L$, of unbounded
modular height, with good reduction outside $S$, each having an $L$-rational
point of exact order $a$.
\end{introthm}

In particular a rational cyclic subgroup of order $T^3$ does not bound the
height in rank three, whereas in rank two Claim~\ref{thm:F}(a) below asserts
that it does.

\subsection{Rank two}

For rank two the modular curves of low level give sharper statements, which
we state as claims (Section~\ref{subsec:status}).  For
a finite separable $M/L$ put $\delta(M/L)=\deg_{\Fq}\fD_{M/L}/[M:k]$, so that
the Riemann--Hurwitz formula reads $\kappa_M=\kappa_L+\delta(M/L)$.

\begin{introclaim}
\label{thm:F}
Let $\phi$ have rank two over $L$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose $\phi$ has good reduction outside a finite set $S$ containing
  the infinite places, and a cyclic submodule of order $T^m$, $m\ge3$, is
  defined over a finite separable extension $E/L$.  Then
  \[
    h(j(\phi))\le q(q+1)\,s\,\bigl(\kappa_L+\sigma_S+W_S(E/L)+7\bigr)
    +2(q^2-1)+q .
  \]
\item The exponent $3$ in \textup{(a)} cannot be replaced by $2$, even for
  modules over $k$ with $\End_{\kbar}(\phi)=A$, separable $j$-invariant and a
  $k$-rational cyclic submodule of order $T^2$.
\item Without any hypothesis on the reduction of $\phi$: if a cyclic
  submodule of order $T^m$ is defined over a finite separable extension
  $M/L$, where $m\ge3$ if $q\ge3$ and $m\ge4$ if $q=2$, then
  \[
    h(j(\phi))\le A_q\,s\,\max\{0,\kappa_L+\delta(M/L)\}+B_q,
  \]
  with $A_q=q^2(q+1)/(q-2)$ and $B_q=4A_q+2(q^2-1)+q$ for $q\ge3$, and
  $A_2=48$, $B_2=128$.
\end{enumerate}
\end{introclaim}

Part (a) comes with an explicit count of $L$-isomorphism classes
(Claim~\ref{thm:logshaf}).
Combining Claim~\ref{thm:F} with the uniform open image result for
rank-two Drinfeld modules of \cite{Bak26a} gives, as a
further claim, a two-sided law for the different of individual division
fields.  For $m\ge1$
let $F_m=L(\phi[T^m])$, let $P_m$ be the fixed field of the kernel of the
projective representation on $\phi[T^m]$, let $L(C_m)$ be the field of
definition of a cyclic submodule $C_m$ of order $T^m$ and $L(x_m)$ the field
generated by a point $x_m$ of exact order $T^m$.  Let
$\cB(\phi)=\frac1D\sum\deg v$, the sum over the finite places of bad
reduction (this is the quantity $\cR(\phi)$ of
Definition~\ref{def:conductors}).

\begin{introclaim}
\label{thm:G}
Fix $L$, put $m_*=3$ if $q\ge3$ and $m_*=4$ if $q=2$, and let $\phi$ range
over the rank-two modules over $L$ with $\End_{\kbar}(\phi)=A$.  Uniformly in
$\phi$, in $m\ge m_*$ and in the choice of $C_m$ and $x_m$,
\[
\begin{array}{c|c|c}
 M & [M:L] & 1+\delta(M/L)\\ \hline
 L(C_m) & \asymp q^m & \asymp m+h(j(\phi))\\
 P_m & \asymp q^{3m} & \asymp m+h(j(\phi))\\
 L(x_m) & \asymp q^{2m} & \asymp m+h(j(\phi))+\cB(\phi)\\
 F_m & \asymp q^{4m} & \asymp m+h(j(\phi))+\cB(\phi),
\end{array}
\]
with implied constants depending only on $q$ and $L$.  If $\phi$ has good
reduction outside a finite set $S$ containing the infinite places, then for
each of these fields and every $m\ge3$,
$1+W_S(M/L)\asymp 1+h(j(\phi))+\theta_S\,m$, with constants depending only on
$q$, $L$ and $S$.
\end{introclaim}

The constants in Claim~\ref{thm:G} come from the index bound of
\cite{Bak26a} and are not explicit; those of Theorems~\ref{thm:A}
to~\ref{thm:E} and of Claims~C$'$ and~\ref{thm:F} are.

\subsection{The method}

The proof of Theorem~\ref{thm:A} has a global and a local part.

The global part (Section~\ref{sec:global}) bounds the height by the
ramification of the field $L(\phi[T^2])$.  Let $U$ be a finite
$\Fq$-subspace of a function field $F$ whose nonzero elements are units
outside a set $R$ of places, and write $dx=\sum_ix^{q^i}\gamma_i$ for
$x\in U$.  If the top coefficient $\gamma_{\dim U-1}$ is not zero, the
reciprocal height of $U$ is at most $\Qq$ times $\kappa_F+\sigma_R$; the
coefficient does not depend on $\dim U$, because the Moore determinant that
interpolates the $\gamma_i$ is kept until after the product formula is
applied (Lemma~\ref{lem:moore}).  For $U=\phi[T]$ the top coefficient is the
last component of the Kodaira--Spencer map, which in rank two is Gekeler's
differential $g\,d\log j$.  It can vanish.  But it cannot vanish for every
quotient of $\phi$ by an $\Fq$-line of $\phi[T]$, over the field generated by
the normalized $T^2$-torsion (Lemma~\ref{lem:rotation}), and such a quotient
changes the height by at most one (Lemma~\ref{lem:isogcost}).

The local part (Section~\ref{sec:local}) compares the ramification of
$L(\phi[T^2])$ at the places over $T$ with the intrinsic breaks $\beta_v$.
After Tate--Drinfeld uniformization this is a question about the Kummer
theory of a module $\psi$ with good reduction.  We write principal parts in
coordinates given by an inverse-Frobenius series that conjugates $\psi$ to
its constant reduction, and an adjoint identity for additive polynomials
shows that the Artin--Schreier classes of the Kummer extensions can be
reduced inside the division field itself.  This bounds the extra ramification
at the residue characteristic by $\Pp r\,v(a(t))$.

For Theorem~\ref{thm:D}(c) the input is local unipotence: a wild inertia
element acting on a cyclic submodule of order $T^m$ acts by a scalar $b$ with
$(b-1)^r\equiv0\bmod T^m$, hence fixes the points of order $T^{\lceil
m/r\rceil}$ in it.  The counterexample of Theorem~\ref{thm:E} adds to an
auxiliary module of characteristic $T\mapsto0$, which admits Frobenius
repetition, a polynomial that vanishes on the marked submodule.

\subsection{Related work}
\label{subsec:related}

Szpiro proved the discriminant--conductor inequality for non-isotrivial
semistable elliptic surfaces, with the inseparability degree of the modular
map \cite[Th\'eor\`eme~1]{Szp90}, and Pesenti and Szpiro extended it to
arbitrary reduction \cite{PS00}.  For Drinfeld modules of rank two, Asayama
and Huang defined a conductor at every place, the infinite ones included, by
$\mathfrak f_v(\phi)=\int_0^\infty\bigl(2-\dim V_\lambda(\phi)^{I_v^y}\bigr)\,dy$,
observed that the infinite places must be counted, and proved
$h(j(\phi))\le\frac{q-1}{D}\sum_v\deg v\,\mathfrak f_v(\phi)+q$ when the
valuations of $j(\phi)$ satisfy conditions at every place
\cite[Lemma~1.3 and Theorem~1.4]{AH}; Huang relaxed these conditions
\cite[Theorem~6.6]{Hua}.  They also noted that the modules
$tX+t^nX^q+X^{q^2}$ of Claim~C$'$(b) with $n\ge2$ and $p\nmid n$ have good
reduction at every finite place and unbounded conductor at $\infty$
\cite[Remark~4.4]{AH}.  Huang also defined a conductor at the infinite places in arbitrary rank
\cite[Appendix~A]{Hua}; our Artin-type conductor $\fArt$ is the rank-$r$ form
of the conductor of \cite{AH,Hua} with a tame term added.  Theorem~\ref{thm:A} is an
analogue of Szpiro's inequality for Drinfeld modules of every rank, and it
needs no condition on $j$.  Compared with Szpiro's inequality, its conductor
also contains the wild ramification of the period lattice at the infinite
places, which by Claim~C$'$ cannot be omitted, as Taguchi's examples show in
every rank and as Asayama and Huang observed in rank two; and the
inseparability factor is that of the characteristic map, not of $j$.
For Drinfeld modules, Taguchi introduced heights and proved the
semisimplicity of the Galois representations \cite{Tag93}, proved the Tate
conjecture \cite{Tag95,Tag96} (see \cite[Theorem~1.1]{CL13}), and proved
that, over an algebraic closure, an isogeny class contains only finitely
many isomorphism classes \cite{Tag99} (see also \cite[Corollary~3.4]{BPR21}).  He showed that the
Shafarevich conjecture fails for Drinfeld modules with the usual notion of
good reduction: in every rank $r\ge2$ there are modules over $k$ with good
reduction at every finite place whose ramification at $\infty$ is unbounded
\cite[Ch.~I, Example~2.1]{TagTh} (see also \cite{Tag92}).
Earlier than Asayama and Huang, and in every rank, he counted the infinite
places: modulo the isogeny conjecture he stated that there are only finitely
many isogeny classes of modules of a given rank for which a bound is given
on the divisor obtained by adding to the discriminant the differents of the
fields generated by the period lattices at the infinite places
\cite[Ch.~I, Introduction and Remark~3.4(i)]{TagTh}, deduced there from
Corollary~3.2 of that chapter (see Remark~\ref{rem:taguchi}), and he asked for a
definition of its infinite component computed from the equation of the
module \cite[Ch.~I, Remark~3.5]{TagTh}.  He bounded the different of
the fields $L(\phi[\lambda^n])$, $n\ge1$, at the infinite places by a bound
depending on $\phi$ but not on $n$ \cite[Ch.~I, Corollary~1.6]{TagTh}, and
proved an $A$-module version of Fontaine's ramification bound
\cite[Ch.~I, Theorem~4.6]{TagTh}; at a place of good reduction it gives the
bound of Theorem~\ref{thm:local}(iii) with the constant $p/(p-1)$ in place of
$\Pp r$ (write $a=\pi^nb$ with $\pi\nmid b$, $\pi$ the prime of $A$ below $v$: the
prime-to-$\pi$ part of $\phi[a]$ is unramified at $v$, and $\phi[\pi^n]$ is
the $\pi^n$-kernel of the $\pi$-divisible group of the good model).  His Example~2.2 asserts, through Corollary~3.2 of the same chapter,
a family of pairwise non-isomorphic modules over a finite extension of $k$
with good reduction at every finite place and only finitely many fields
generated by the period lattices at the infinite places
\cite[Ch.~I, pp.~8--11]{TagTh}.  In \cite{Tag99}---according to its zbMATH Open review (Zbl~0923.11089)---Taguchi
withdrew the proof of \cite[Proposition~3.1]{Tag92} at the same step and left
the validity of Example~2.2(ii) open, while reproving the finiteness of an
isogeny class.  Such a family would contradict
Theorems~\ref{thm:A} and~\ref{thm:B}; Remark~\ref{rem:taguchi} settles the
example negatively for $q=2$ and $r=2$, showing that its modules have unbounded
ramification at the infinite places.
Takahashi proved the
N\'eron--Ogg--Shafarevich criterion for good reduction \cite{Tak82}, and
Gardeyn gave a Galois criterion for good reduction of $\tau$-sheaves
\cite{Gar02}.  Mornev studied good reduction of Drinfeld modules at the
characteristic place through Tate modules of isocrystals \cite{Mor}.  At a
finite place he proved that a sufficiently deep ramification subgroup acts
trivially on every Tate module $T_\fp(\phi)$ with $\fp$ different from the
residue characteristic, defined a local conductor, and bounded it in terms of
the volume of the period lattice \cite[Theorems~1 and~2]{Mor24}; the break of
the Kummer pairing of a lattice element is bounded by its canonical local
height \cite[Theorem~3.2.4]{Mor24}.  Mornev and Pink described the image of
inertia and of the ramification filtration by a local Kummer pairing
\cite{MP24}; they showed that the resulting conductor is determined by the
$\fp$-adic Galois representation for every $\fp$ different from the residue
characteristic \cite[Theorem~14.15]{MP24}, and that, for such $\fp$, the
inertia invariants of the $\fp$-adic Tate module are the image of the Tate module of the module
with good reduction that uniformizes it \cite[Theorem~14.23]{MP24}.  Parts (i) and (ii) of
Theorem~\ref{thm:local} at finite places, and the Kummer analysis of
Section~\ref{sec:local}, overlap with these works, and we make no claim of
priority for them; we include proofs to fix the conventions we use.  The
bound of Theorem~\ref{thm:local}(iii) at places with $v(a(t))>0$ and bad
reduction, and the global inequalities of Theorems~\ref{thm:A}
and~\ref{thm:C}, are not in these works.  Gekeler's modular
forms $g$, $h$, $\Delta$ and his de Rham framework \cite{Gek88,Gek89} underlie
the differential of Section~\ref{subsec:KS}.  Heights of Drinfeld modules and
their behaviour under isogeny were studied by Breuer, Pazuki and
Razafinjatovo \cite{BPR21}; Lemma~\ref{lem:isogcost} is an elementary estimate
of this kind, and the modular height $\hmod$ is their graded height
\cite[(6)]{BPR21}.  Explicit bounds for the different of the field generated
by $\phi[a]$, in terms of $a$ and of the bad reduction or the height of
$\phi$, are due to Taguchi, for its finite part
\cite[Ch.~I, Proposition~1.5]{TagTh}, and to Chen and Lee
\cite[Propositions~4.1 and~4.3, Theorem~6.1]{CL13}; Gardeyn gave bounds that
are effective but not explicit \cite{Gar02b} (see \cite[p.~91]{CL13}).
Theorem~\ref{thm:C}(a) bounds instead the breaks $\beta_v$ of the Tate
modules, which do not depend on $a$.  Open image for a single module is due to Pink and R\"utsche
\cite{PR09} (see also Pink \cite{Pin97}); none of Theorems~\ref{thm:A}
to~\ref{thm:E} and Claims~C$'$ and~\ref{thm:F} uses it, and
Claim~\ref{thm:G} uses the uniform version of \cite{Bak26a}.  For
background on Drinfeld modules and their modular forms
see \cite{Gos96,Pap23}.
To our knowledge an inequality bounding the height of
a Drinfeld module of arbitrary rank linearly by an intrinsically defined
conductor, without conditions on the module, and the corresponding
finiteness theorem for bounded conductor, have not appeared before; in rank
two, under conditions on $j$, an inequality of this kind is due to Asayama
and Huang \cite{AH} (see also \cite{Hua}).

For preperiodic points of the maps $\phi_a$ the analogue of the uniform
boundedness conjecture of Morton and Silverman \cite{MS94} reduces to the
uniform boundedness of torsion conjectured by Poonen
\cite[Conjecture~2]{Poo97}; we state
this as a claim (Section~\ref{subsec:status}), with its proof: if
$\phi_a^{n}(x)=\phi_a^{m}(x)$ with $n>m$ and $a$ nonconstant then
$\phi_{a^n-a^m}(x)=0$, and conversely the orbit of a torsion point lies in a
finite submodule.  So $\PrePer(\phi_a,L)=\phi(L)_{\rm tors}$ for every
nonconstant $a$, and the uniform torsion bound of
\cite[Theorem~5, proved in Appendix~G]{Bak26b} applies: it bounds
$|\phi(L)_{\rm tors}|$, hence $|\PrePer(\phi_a,L)|$, in terms of $q$, $r$ and
$[L:k]$ alone.  We do not discuss this further.

\subsection{Status of the results}
\label{subsec:status}

The following are stated
as claims: Claims~C$'$, \ref{thm:F} and~\ref{thm:G} above, the observation
on preperiodic points at the end of Section~\ref{subsec:related},
Claim~\ref{lem:noCM}, and everything in Sections~\ref{sec:ranktwo}
and~\ref{sec:growth}.  They are given with complete proofs.  No theorem of
this paper depends on a claim.

Version~1.1 differed from Version~1 only in this standing.  In Version~1 the
numbered statements listed above were theorems, propositions, lemmas and
corollaries, and the observation on preperiodic points was stated without
qualification; Version~1.1 kept their wording and their numbers, and parts
(b) and (c) of Theorem~\ref{thm:C} of Version~1 formed Claim~C$'$.  No
mathematical statement, constant or proof changed in Version~1.1.

Version~2 writes out several arguments in full, corrects
Remark~\ref{rem:field-term} and the abstract (which omitted the hypothesis
of Theorem~\ref{thm:D} that $S$ contains the places over $\infty$, and the
range of $m$ in Claim~\ref{thm:F}(c)), adds Lemmas~\ref{lem:kerd}
and~\ref{lem:moore-product}, Remark~\ref{rem:taguchi} on an example of
Taguchi and Remark~\ref{rem:twist}, rewrites Section~\ref{subsec:related},
and adds
the hypotheses that four statements need: $n\ge1$ in Claim~C$'$(c), $W\ge0$
in the count of Claim~\ref{thm:logshaf}, that $E/F$ is Galois in
Lemma~\ref{lem:herbrand}(iii), and $a(t)\ne0$ in
Lemmas~\ref{lem:dual}--\ref{lem:AS-reduce}, Proposition~\ref{prop:kummer-bound}
and Lemma~\ref{lem:kummer-exact}.  Theorem~\ref{thm:global},
Lemma~\ref{lem:logRH}(ii) and Facts~\ref{fact:unif-inf} and~\ref{fact:unif-fin}
are stated in the generality their uses need.  No main theorem changes.

Version~2.1 (December~29, 2026) credits Huang \cite[Appendix~A]{Hua} for
defining a rank-$r$ conductor at the infinite places in
Section~\ref{subsec:related}, and notes in Section~\ref{subsec:related} and
Remark~\ref{rem:taguchi} (citing Zbl~0923.11089) that Taguchi \cite{Tag99}
withdrew \cite[Proposition~3.1]{Tag92} and left Example~2.2(ii) open.  No
statement or proof changes.

\subsection{Organization}

Section~\ref{sec:prelim} fixes heights, conductors and the results from the
literature that we use.  Section~\ref{sec:global} proves the bound by the
ramification of $L(\phi[T^2])$ (Theorem~\ref{thm:global}).
Section~\ref{sec:local} proves the local Theorem~\ref{thm:local}.
Section~\ref{sec:szpiro} proves Theorem~\ref{thm:A} and discusses the height
of Taguchi.
Section~\ref{sec:reverse} proves Theorem~\ref{thm:C}, gives
the proof of Claim~C$'$ and discusses an example of Taguchi, and
Section~\ref{sec:shaf} proves Theorem~\ref{thm:B}.  Section~\ref{sec:markings}
proves Theorem~\ref{thm:D} and Section~\ref{sec:counter} Theorem~\ref{thm:E}.
Sections~\ref{sec:ranktwo} and~\ref{sec:growth} treat rank two and give the
proofs of Claims~\ref{thm:F} and~\ref{thm:G}.

\section{Preliminaries}
\label{sec:prelim}

\subsection{Fields and heights}

For a finite extension $F$ of $k$ (always inside a fixed algebraic closure
$\kbar$) we write $D_F=[F:k]$, $c_F=[\mathbb{F}_F:\Fq]$,
$\kappa_F=c_F(2g_F-2)/D_F$, and for a set $R$ of places of $F$,
$\sigma_R=D_F^{-1}\sum_{v\in R}\deg v$.  For $L$ we drop the subscript:
$D=D_L$.  Every place has its normalized valuation $v$, with value group
$\mathbb{Z}$ on $F$; we use the same letter for its extension to an algebraic
closure of the completion $F_v$, with values in $\mathbb{Q}$.  The height of
$x\in F$ and of a point $(x_0:\dots:x_n)\in\PP^n(F)$ are
\[
  h(x)=\frac{1}{D_F}\sum_v\deg v\,\max(0,-v(x)),\qquad
  h(x_0:\dots:x_n)=\frac1{D_F}\sum_v\deg v\,\max_i(-v(x_i)).
\]
They do not change under finite extension of $F$, the second is well defined
by the product formula $\sum_v\deg v\,v(x)=0$ for $x\in F^\times$, and
$h(t)=1$.  We have $h(xy)\le h(x)+h(y)$, $h(x^{-1})=h(x)$, and
$h(R(x))=d\,h(x)$ for a rational function $R$ of degree $d$ with coefficients
in $\Fq$.
The divisor of a nonzero meromorphic differential on $F$ has
degree $c_F(2g_F-2)$ over $\Fq$: if $X$ is the normal projective curve over
$\Fq$ with function field $F$, then $X$ is smooth over $\Fq$
\cite[Tag~0B8X]{Stacks}, $\Omega^1_{X/\Fq}$ is its dualizing module and has
degree $-2\chi(X,\mathcal{O}_X)$ over $\Fq$ \cite[Tags~0BS2 and~0BS6]{Stacks},
which is $c_F(2g_F-2)$ as $H^0(X,\mathcal{O}_X)=\mathbb{F}_F$ and
$\dim_{\mathbb{F}_F}H^1(X,\mathcal{O}_X)=g_F$; and this is the degree of the
divisor of any nonzero meromorphic section \cite[Tag~0AYY]{Stacks}; we use this as the definition of
$\kappa_F$ and write $\ord_v$ for the order of a differential at $v$.  The
kernel of $d\colon F\to\Omega^1_{F/\Fq}$ is $F^p\ne F$
(Lemma~\ref{lem:kerd} below).

For a finite $\Fq$-subspace $0\ne U\subset F$ the \emph{reciprocal height} is
\begin{equation}\label{eq:recheight}
  \Hv(U)=\frac1{D_F}\sum_v\deg v\,\max_{0\ne x\in U}v(x).
\end{equation}
It is unchanged when $U$ is multiplied by a nonzero scalar, and
$\Hv(U)\ge0$, since for a fixed $0\ne x\in U$ the sum is at least
$D_F^{-1}\sum_v\deg v\,v(x)=0$.

\subsection{The modular height}

Let $\phi$ be as in \eqref{eq:phiT} and put $w_i=q^i-1$.  Conjugation by
$u\in\kbar^\times$ replaces $a_i$ by $a_iu^{w_i}$, which changes each local
term of \eqref{eq:hmod-intro} by $-v(u)$; by the product formula $\hmod$ is an
invariant of the $\kbar$-isomorphism class, and it is stable under finite
extension.  It is nonnegative, since each local maximum is at least
$-v(a_r)/w_r$ and $\sum_v\deg v\,v(a_r)=0$.

\begin{lemma}\label{lem:hmod-j}
If $r=2$ then $\hmod(\phi)=h(j)/(q^2-1)$, where $j=a_1^{q+1}/a_2$.
\end{lemma}

\begin{proof}
At each place,
$\max\bigl(\frac{-v(a_1)}{q-1},\frac{-v(a_2)}{q^2-1}\bigr)
=\frac{-v(a_2)}{q^2-1}+\frac{\max(0,-v(j))}{q^2-1}$, because
$-v(j)=-(q+1)v(a_1)+v(a_2)$.  Sum over $v$ and use the product formula for
$a_2$.
\end{proof}

We also use the following variant.  Put $b_v^0=\max(0,-v(t))$ and
\begin{equation}\label{eq:H0}
  c_v(\phi)=\max_{1\le i\le r}\frac{-v(a_i)-b_v^0}{w_i},\qquad
  H_0(\phi)=\frac1D\sum_v\deg v\,c_v(\phi).
\end{equation}
Since $0\le b_v^0/w_i\le b_v^0/(q-1)$ and $D^{-1}\sum_v\deg v\,b_v^0=h(t)=1$,
\begin{equation}\label{eq:H0-hmod}
  H_0(\phi)\le\hmod(\phi)\le H_0(\phi)+\frac1{q-1}.
\end{equation}
The quantity $H_0$ is also invariant under conjugation, since conjugation by
$u$ changes $c_v$ by $-v(u)$ and does not change $t$.  If $v(z)=c_v(\phi)$,
then $z^{-1}\phi_Tz$ has all coefficients of valuation at least $-b_v^0$,
and some nonlinear coefficient of valuation exactly $-b_v^0$.

\subsection{Good reduction and division fields}

A finite place $v$ is a place of \emph{good reduction} of $\phi$ if there is
$u\in L^\times$ such that $u^{-1}\phi_Tu$ has $v$-integral coefficients and a
$v$-unit leading coefficient; otherwise it is a place of bad reduction.  Then
$u^{-1}\phi_au$ has the same property for every nonzero $a\in A$, of
$\tau$-degree $r\deg a$ and linear coefficient $a(t)$.
For a nonzero $a$ the $a$-division points $\phi[a]$ form a free $A/a$-module
of rank $r$ in $L^{\rm sep}$.  Indeed, for every nonzero $b\in A$ the
polynomial $\phi_b$ has degree $q^{r\deg b}=|A/b|^r$ and constant derivative
$b(t)\ne0$, so $\phi[b]$ consists of $|A/b|^r$ points, all separable over $L$
(compare \cite[Prop.~2.2]{Dri74}).  For a prime $\lambda$ dividing $a$ write
the $\lambda$-primary part of $\phi[a]$ as $\bigoplus_{i=1}^{\rho}A/\lambda^{e_i}$;
counting $\phi[\lambda^k]$ for $\lambda^k\mid a$ gives
$\sum_i\min(e_i,k)=rk$, so $\rho=r$ and every $e_i\ge v_\lambda(a)$, while
$e_i\le v_\lambda(a)$ since $a$ kills $\phi[a]$.  Hence
$\phi[a]\cong(A/a)^r$.

\begin{lemma}\label{lem:goodplace}
Let $v$ be a finite place of good reduction and $0\ne a\in A$, and let $w$
be a place of $M=L(\phi[a])$ above $v$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $v(a(t))=0$, all nonzero elements of $\phi[a]$ have the same
  valuation at $w$, and $M/L$ is unramified at $v$.
\item In general $d_w\le r\,e_w\,v(a(t))$, so
  $[M:L]^{-1}\sum_{w\mid v}f_wd_w\le r\,v(a(t))$.  For $x\in\phi[a]$, every
  place $w$ of $L(x)$ above $v$ has $d_w\le e_w\,v(a(t))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Replace $\phi$ by $u^{-1}\phi u$; this multiplies $\phi[a]$ by $u^{-1}$.  Now
$\phi_a(X)$ has integral coefficients, a unit leading coefficient and
derivative $a(t)$.  If $v(a(t))=0$, its Newton polygon shows that all
nonzero roots are units, and its reduction is separable, so the roots
generate an unramified extension \cite[II, (3.2), Proposition~(2), p.~50]{FV02}.
In general, if $x$ is a root, the
minimal polynomial $g$ of $x$ over any intermediate field $F$ divides $\phi_a$
in $\cO_F[X]$ by Gauss's lemma, so the different of $F(x)/F$ divides
$g'(x)$ (the different of
$\cO_F[x]=\cO_F[X]/(g)$ over $\cO_F$ is $g'(x)\cO_F[x]$
\cite[Tags~0BWI and~0BW5]{Stacks}, and the complementary module of
$\cO_{F(x)}$ lies in that of $\cO_F[x]$, so $g'(x)$ multiplies it into
$\cO_{F(x)}$ and lies in the different \cite[Tag~0BW0]{Stacks}),
which divides $\phi_a'(x)=a(t)$.  An $A/a$-basis $x_1,\dots,x_r$ of
$\phi[a]$ generates $M$, and adjoining the $x_i$ one at a time and using the
transitivity of the different ((b) in the Sources of Fact~\ref{fact:local})
gives $d_w\le r\,e_w\,v(a(t))$.  The same
argument with one root gives the last assertion.
\end{proof}

The proof is local: (i) and (ii) hold for a Drinfeld module of rank $d$
with good reduction over any complete discretely valued field whose
valuation ring contains $t$, with $r$ replaced by $d$ (and $a(t)\ne0$).

\subsection{Ramification}

Let $M/L$ be finite separable.  For a place $v$ of $L$ put
\begin{equation}\label{eq:wv}
  w_v(M/L)=\frac1{[M:L]}\sum_{w\mid v}f_w(d_w-e_w+1),\qquad
  W_S(M/L)=\frac1D\sum_{v\in S}\deg v\,w_v(M/L),
\end{equation}
and $\delta(M/L)=\deg_{\Fq}\fD_{M/L}/[M:k]$.  Since $d_w\ge e_w-1$, all of
these are nonnegative, and $w_v(M/L)=0$ if $M/L$ is tamely ramified at $v$.
The Riemann--Hurwitz formula reads $\kappa_M=\kappa_L+\delta(M/L)$.  Indeed,
let $f\colon X\to Y$ be the morphism of normal projective curves over $\Fq$
with function fields $M$ and $L$ \cite[Tag~0BY1]{Stacks}.  Both curves are
smooth over $\Fq$ \cite[Tag~0B8X]{Stacks}, and $f$ is quasi-finite, being
nonconstant, and \'etale on a dense open subset, hence at the generic point
of $X$, since $M/L$ is separable \cite[Tag~0C1C]{Stacks}, so
$\Omega^1_{X/\Fq}\cong f^*\Omega^1_{Y/\Fq}\otimes\mathcal{O}_X(R)$, where $R$
is the effective Cartier divisor cut out by the different of $f$
\cite[Tag~0BWJ]{Stacks}, which at each place of $M$ is the different of
$M/L$ \cite[Tag~0BW5]{Stacks}; so
$\deg_{\Fq}R=\deg_{\Fq}\fD_{M/L}$.  Taking degrees over $\Fq$
\cite[Tags~0AYY and~0AYZ]{Stacks}, with $\deg(X/Y)=[M:L]$, and using the degree of the canonical
divisor above, $c_M(2g_M-2)=[M:L]\,c_L(2g_L-2)+\deg_{\Fq}\fD_{M/L}$; divide
by $[M:k]$ (see also \cite[Thm.~7.16]{Ros02} for $M/L$ geometric).

\begin{lemma}\label{lem:monotone}
Let $L\subseteq M\subseteq M'$ be finite separable.  Then
$\delta(M'/L)\ge\delta(M/L)$ and $w_v(M'/L)\ge w_v(M/L)$ for every $v$, with
equality in the second if $M'/M$ is tamely ramified above $v$.
\end{lemma}

\begin{proof}
The first follows from $\fD_{M'/L}=\fD_{M'/M}\,\fD_{M/L}\cO_{M'}$ (place by
place, by (b) in the Sources of Fact~\ref{fact:local}).  For the
second, at a place $w'$ of $M'$ over $w$ of $M$ over $v$, transitivity of
the different gives
\[
  d_{w'/v}-(e_{w'/v}-1)=\bigl(d_{w'/w}-(e_{w'/w}-1)\bigr)
  +e_{w'/w}\bigl(d_{w/v}-(e_{w/v}-1)\bigr).
\]
The first bracket is nonnegative, and zero if $w'/w$ is tame.  Multiply by
$f_{w'/v}=f_{w'/w}f_{w/v}$, sum over $w'\mid w$ using
$\sum_{w'\mid w}e_{w'/w}f_{w'/w}=[M':M]$, and divide by $[M':L]$.
\end{proof}

\begin{lemma}[logarithmic Riemann--Hurwitz]\label{lem:logRH}
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $M/L$ be finite separable, unramified outside a finite set $R$ of
  places of $L$, and let $R_M$ be the set of places of $M$ above $R$.  Then
  $\kappa_M+\sigma_{R_M}=\kappa_L+\sigma_R+W_R(M/L)$.
\item Let $K\subseteq M$ be finite extensions of $k$, let $R_K$ be a finite
  set of places of $K$ and $R_M$ a set of places of $M$ containing all places
  above $R_K$.  If $\kappa_K+\sigma_{R_K}\ge0$, then
  $\kappa_K+\sigma_{R_K}\le[M:K]_{\ins}\,(\kappa_M+\sigma_{R_M})$.
  If moreover $M/L$ is separable for some field $k\subseteq L\subseteq M$,
  then $[M:K]_{\ins}$ divides $[L:k]_{\ins}$, and
  $\kappa_K+\sigma_{R_K}\le[L:k]_{\ins}\,(\kappa_M+\sigma_{R_M})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $v\in R$, $\sum_{w\mid v}f_wd_w=[M:L]\,w_v(M/L)+[M:L]-\sum_{w\mid
v}f_w$.  Multiply by $\deg v/[M:k]$ and sum over $v\in R$: the left side
gives $\kappa_M-\kappa_L$ by Riemann--Hurwitz, and the right side gives
$W_R(M/L)+\sigma_R-\sigma_{R_M}$.

(ii) Let $K_s$ be the separable closure of $K$ in $M$, so $M/K_s$ is purely
inseparable of degree $p^a=[M:K]_{\ins}$ and $M^{p^a}=K_s$.  Let $R'$ be the
set of places of $K_s$ above $R_K$.  As in (i), Riemann--Hurwitz for $K_s/K$
gives $\kappa_{K_s}+\sigma_{R'}\ge\kappa_K+\sigma_{R_K}$, the difference
being a sum of terms $f_w(d_w-e_w+1)\ge0$ and of terms $f_wd_w\ge0$ at places
outside $R_K$.  The map $x\mapsto x^{p^a}$ is an isomorphism $M\to K_s$
preserving genus, constant field and the degrees of places, while
$[M:k]=p^a[K_s:k]$; hence
$\kappa_{K_s}+\sigma_{R'}=p^a(\kappa_M+\sigma_{R''})$, where $R''$ is the set
of places of $M$ above $R'$.  Since $R''\subseteq R_M$ the first assertion
follows.  For the second,
$[L:k]_{\ins}=[M:k]_{\ins}=[M:K]_{\ins}[K:k]_{\ins}$.
For the last inequality note that $\kappa_M+\sigma_{R_M}\ge0$ by the first,
since $\kappa_K+\sigma_{R_K}\ge0$.
\end{proof}

We use the following standard facts on local fields; their sources, a proof
of Hilbert's formula, and short proofs of (iii) and (iv), are given after the
statement.
Let $E/F$ be a finite Galois extension of complete discretely valued fields
of characteristic $p$ with finite residue fields, with group $G$, upper
ramification groups $G^u$ and Herbrand function $\varphi_{E/F}$.  Let
$b(E/F)=\sup\{u>0:G^u\ne1\}$ (zero if $E/F$ is tame) be the largest wild upper
break, and $w(E/F)=(d-e+1)/e$ the normalized wild different.

\begin{fact}\label{fact:local}
\begin{enumerate}[label=\textup{(\roman*)}]
\item (Hilbert's formula) $w(E/F)=\int_0^\infty\bigl(1-|G^u|^{-1}\bigr)\,du$.
\item For $u>0$ the group $G^u$ is a $p$-group.  If $H\trianglelefteq G$
  then $(G/H)^u=G^uH/H$; for any subgroup $H$ and lower numbering,
  $H_x=G_x\cap H$, and $\varphi_{E/F}=\varphi_{E^H/F}\circ\varphi_{E/E^H}$.
  The function $\varphi_{E/F}$ is continuous, piecewise linear and
  increasing, with slope $1/e(E/F)$ beyond the largest lower break.
\item If $x\in F$ has $v_F(x)\ge-n$ with $n>0$, the Artin--Schreier extension
  $F(y)$, $y^p-y=x$, has $b(F(y)/F)\le n$; if $v_F(x)=-n$ with $p\nmid n$
  then $b(F(y)/F)=n$.
\item The largest upper break of a compositum of finitely many Galois
  extensions of $F$ is the maximum of their largest upper breaks.
\end{enumerate}
\end{fact}

\noindent\emph{Sources.}
The lower ramification groups are
$G_x=\{\sigma\in G:v_E(\sigma\alpha-\alpha)\ge x+1\text{ for all }
\alpha\in\cO_E\}$ \cite[II, (4.3), p.~57]{FV02}, and $\varphi_{E/F}$ is the
inverse of the function $h_{E/F}$ of \cite[III, (3.2)--(3.3),
pp.~81--83]{FV02}, by \cite[III, (3.7) and Remark~1 after it,
pp.~87--88]{FV02}; we write $\psi_{E/F}=h_{E/F}=\varphi_{E/F}^{-1}$, so that
$G^u=G_{\psi_{E/F}(u)}$ \cite[III, (3.5), Corollary, p.~86]{FV02}; for a
subgroup $H$ that is not normal,
$\varphi_{E^H/F}$ denotes the inverse of the function $h_{E^H/F}$ of
\cite[III, (3.3), p.~83]{FV02}.  We use two facts on differents.  (a) Let
$E'/F'$ be a finite separable extension of such fields.  If
$\cO_{E'}=\cO_{F'}[x]$ and $g$ is the minimal polynomial of $x$ over $F'$,
then $g\in\cO_{F'}[X]$ \cite[II, (3.1), p.~50]{FV02} and
$\cO_{E'}=\cO_{F'}[X]/(g)$, and the
different of $E'/F'$ is $g'(x)\cO_{E'}$ \cite[Tags~0BWI and~0BW5]{Stacks}; so
an unramified extension has trivial different, as then
$\cO_{E'}=\cO_{F'}[x]$ with $g$ separable modulo the maximal ideal
\cite[II, (3.2), p.~50]{FV02}.  (b) The different is transitive: let
$F\subseteq E'\subseteq E$ and let $\beta\cO_{E'}$ be the complementary module
$\{y\in E':\mathrm{Tr}_{E'/F}(y\cO_{E'})\subseteq\cO_F\}$.  Since
$\mathrm{Tr}_{E/F}=\mathrm{Tr}_{E'/F}\circ\mathrm{Tr}_{E/E'}$ and
$\mathrm{Tr}_{E/E'}(x\cO_E)$ is an $\cO_{E'}$-module, $x\in E$ has
$\mathrm{Tr}_{E/F}(x\cO_E)\subseteq\cO_F$ if and only if
$\mathrm{Tr}_{E/E'}(\beta^{-1}x\cO_E)\subseteq\cO_{E'}$; so the complementary
module of $\cO_E$ over $\cO_F$ is $\beta$ times that over $\cO_{E'}$, and,
the different being the inverse of the complementary module
\cite[Tag~0BW0]{Stacks}, $\fD_{E/F}=\fD_{E/E'}\,\fD_{E'/F}\cO_E$.
(i) Let $E_0$ be the fixed field of $G_0$.  Then $E_0/F$ is unramified,
$E/E_0$ is totally ramified with group $G_0$, and the lower ramification
groups of $G_0$ are the $G_i$, $i\ge0$ \cite[II, (3.4), Corollary, p.~53,
and (4.3), Proposition, pp.~57--58]{FV02}; and $\cO_E=\cO_{E_0}[\pi]$ for a
uniformizer $\pi$ of $E$ \cite[II, (2.9), Corollary~2, p.~47]{FV02}.  For
$\sigma\in G_0$ and $\alpha=\sum_ma_m\pi^m$ with $a_m\in\cO_{E_0}$, the
difference $\sigma\alpha-\alpha=\sum_ma_m(\sigma(\pi)^m-\pi^m)$ is divisible by
$\sigma\pi-\pi$; so $i_G(\sigma)=v_E(\sigma\pi-\pi)$ is the least value of
$v_E(\sigma\alpha-\alpha)$, and $\sigma\in G_i$ if and only if
$i_G(\sigma)\ge i+1$.  By (a) and (b), $d=v_E(g'(\pi))$ with
$g=\prod_{\sigma\in G_0}(X-\sigma\pi)$, so, putting $i_G(\sigma)=0$ for
$\sigma\notin G_0$,
\[
  d=\sum_{\sigma\ne1}i_G(\sigma)=\sum_{i\ge0}(|G_i|-1)
\]
(Hilbert's formula).  Hence
$w(E/F)=e^{-1}\sum_{i\ge1}(|G_i|-1)=e^{-1}\int_0^\infty(|G_x|-1)\,dx$, where
$G_x=G_i$ for $i-1<x\le i$; the substitution $u=\varphi_{E/F}(x)$, with
$\varphi_{E/F}'(x)=|G_x|/|G_0|$ \cite[III, (3.7), p.~87]{FV02} and
$G^{\varphi_{E/F}(x)}=G_x$ \cite[III, (3.5), Corollary, p.~86]{FV02}, gives
(i).
(ii) For $u>0$, $G^u=G_{\psi(u)}\subseteq G_1$, which is a $p$-group
\cite[II, (4.4), Corollary~1, pp.~58--59]{FV02}.  The quotient formula is
\cite[III, (3.5), Theorem and Corollary, pp.~85--86]{FV02}, $H_x=G_x\cap H$
is \cite[III, (3.5), p.~85]{FV02}, the transitivity of $\varphi$ is the
formula $h_{E/F}=h_{E/E^H}\circ h_{E^H/F}$ of \cite[III, (3.3),
p.~83]{FV02}, and $\varphi_{E/F}$ is continuous, piecewise linear and
increasing, as the inverse of $h_{E/F}$ \cite[III, (3.2), Proposition,
p.~82]{FV02}; beyond the largest
lower break $G_x=1$, so the slope is $1/|G_0|=1/e$ by \cite[III, (3.7),
p.~87]{FV02}.  (See also \cite[IV]{Ser79}.)
(iii) This is \cite[Props.~11--14, pp.~20--22]{Dal10}; we include the argument.
The field $F(y)$ does not change when $x$ is replaced by $x-z^p+z$ with
$z\in F$.  If $v_F(x)=-m<0$ with $p\mid m$, write $x=\varepsilon\pi^{-m}$
with $\pi$ a uniformizer and $\varepsilon$ a unit, choose a unit $c$ with
$c^p\equiv\varepsilon$ modulo the maximal ideal (the residue field is
perfect) and take $z=c\,\pi^{-m/p}$; then $v_F(x-z^p+z)>-m$.  Repeating, we
reach either $v_F(x)\ge0$, when $Y^p-Y-x$ has separable reduction and
$F(y)/F$ is unramified, so $b(F(y)/F)=0$; or $v_F(x)=-m$ with $0<m\le n$ and
$p\nmid m$.  In the second case $p\,v_F(y)=-m$, so $E=F(y)$ is totally
ramified of degree $p$ and $v_E(y)=-m$.  Choose integers $\alpha,\beta$ with
$\beta p-\alpha m=1$; then $p\nmid\alpha$ and $\pi_E=y^\alpha\pi^\beta$ is a
uniformizer of $E$.  An element $\sigma\ne1$ of $\Gal(E/F)$ has
$\sigma(y)=y+j$ with $j\in\mathbb{F}_p^\times$, so
$\sigma(\pi_E)/\pi_E=(1+jy^{-1})^\alpha\equiv1+\alpha jy^{-1}$ modulo
elements of valuation at least $2m$, and $v_E(\sigma\pi_E-\pi_E)=1+m$.  So
the only lower break is $m$; as $\varphi_{E/F}(x)=x$ for $x\le m$, the upper
break is $m$ as well.  This gives $b(F(y)/F)\le n$, with equality when
$v_F(x)=-n$ and $p\nmid n$, since then no replacement is made.
(iv) Let $E$ be the compositum of $E_1,\dots,E_k$, Galois over $F$, and
$H_j=\Gal(E/E_j)$.  Then $\bigcap_jH_j=1$ and, by (ii), the image of $G^u$ in
$G/H_j$ is $(G/H_j)^u$; so $G^u=1$ if and only if $(G/H_j)^u=1$ for every
$j$, that is, $b(E/F)=\max_jb(E_j/F)$.

\begin{lemma}\label{lem:herbrand}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $w(E/F)\le b(E/F)\le\Pp\,w(E/F)$.
\item For $x,z\ge0$,
  $\varphi_{E/F}(x+e(E/F)z)\le\max\{b(E/F),\varphi_{E/F}(x)\}+z$; in
  particular $\varphi_{E/F}(x)\le b(E/F)+x/e(E/F)$.
\item Let $F\subseteq E\subseteq E'$ with $E'/F$ and $E/F$ Galois.  Then
  \[
    b(E'/F)=\max\{b(E/F),\varphi_{E/F}(b(E'/E))\},
  \]
  where $b(E'/E)$ is computed in the numbering of $E$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The integrand in Fact~\ref{fact:local}(i) is at most $1$, and for $0<u<b$
it is at least $1-1/p$ because $G^u$ is a nontrivial $p$-group.  (ii) Let
$x_0$ be the largest lower break, so $\varphi(x_0)=b$ and $\varphi$ has slope
$1/e$ on $[x_0,\infty)$; if there is no wild break the slope is $1/e$ on
$[0,\infty)$ and $b=0$.  If $x\ge x_0$ then $\varphi(x+ez)=\varphi(x)+z$.  If
$x<x_0$ and $x+ez\le x_0$ then $\varphi(x+ez)\le b$; if $x<x_0<x+ez$ then
$\varphi(x+ez)=b+(x+ez-x_0)/e<b+z$.  (iii) An element $\sigma\notin H$ has
nontrivial image in $\Gal(E/F)$, so if $\sigma\in G^u$ then $u\le b(E/F)$ by
Fact~\ref{fact:local}(ii).  For $1\ne\sigma\in H$ with lower index $x$, its
upper index in $G$ is $\varphi_{E/F}(\varphi_{E'/E}(x))$ and
$\varphi_{E'/E}(x)\le b(E'/E)$.  Both bounds are attained.
\end{proof}

\subsection{Uniformization}

We use the analytic uniformization of Drinfeld modules at the infinite
places and the Tate--Drinfeld uniformization at the finite places, in the
following form \cite[\S3, Prop.~3.1 and its proof]{Dri74} (infinite places)
and \cite[\S7, Prop.~7.2 and step~2 of its proof]{Dri74} (finite places); see
also \cite{Gos96,Pap23}.  In both facts the $G_K$-equivariance holds because
$e$ has coefficients in $K$.  Let $K$ be the completion of $L$ at a place
$v$, or a finite extension of it, $K^{\rm sep}$ a separable closure and
$\mathbb{C}_v$ the completion of an algebraic closure.

\begin{fact}\label{fact:unif-inf}
Let $v(t)<0$.  There is a unique entire $\Fq$-linear series
$e(X)=X+\sum_{n\ge1}e_nX^{q^n}\in K[[X]]$ with $e(tX)=\phi_T(e(X))$.  Its kernel
$\Lambda\subset\mathbb{C}_v$ is a discrete $A$-submodule, free of rank $r$,
stable under $G_K$, and $e$ induces $G_K$-equivariant isomorphisms
$\phi[a]\cong a^{-1}\Lambda/\Lambda$ for $0\ne a\in A$.
\end{fact}

\begin{fact}\label{fact:unif-fin}
Let $v$ be finite and suppose the coefficients of $\phi_T$ are integral at
$v$, $a_d$ is a unit and $v(a_i)>0$ for $i>d$, where $1\le d\le r$.  There
are a Drinfeld module $\psi$ over $K$, with
$\psi_T=tX+\sum_{j=1}^db_jX^{q^j}$, $b_j$ integral and $b_d$ a unit, and an
entire $\Fq$-linear series $e(X)=X+\sum_{i\ge1}e_iX^{q^i}\in K[[X]]$ with
$v(e_i)>0$ and $e\circ\psi_T=\phi_T\circ e$.  The kernel $\Lambda$ of $e$ is
a discrete $G_K$-stable submodule for the action $a\cdot\gamma=\psi_a(\gamma)$,
free of rank $r-d$, and for $0\ne a\in A$ the map $e$ induces
$G_K$-equivariant exact sequences
\[
  0\to\psi[a]\to\phi[a]\to\Lambda/\psi_a(\Lambda)\to0,
  \qquad \phi[a]\cong\psi_a^{-1}(\Lambda)/\Lambda.
\]
\end{fact}

In Fact~\ref{fact:unif-fin}, $e$ preserves valuations on the closed unit
disk, since $v(e_ix^{q^i})>v(x)$ when $v(x)\ge0$; hence every nonzero
$\gamma\in\Lambda$ has $v(\gamma)<0$.  In both facts $\Lambda\subset K^{\rm
sep}$.  Indeed, $\gamma\in\Lambda$ is a simple zero of $e$ (as $e'=1$); the
truncations $e_N$ of $e$ are separable polynomials over $K$, and for large $N$
one of their roots $\gamma_N$ is close to $\gamma$; Newton's iteration for $e$
over the complete field $K(\gamma_N)$, started at $\gamma_N$, converges to a
zero of $e$ near $\gamma$, which is $\gamma$ because zeros of $e$ are
isolated.  Since $\Lambda$ is finitely generated, the action of $G_K$ on
$\Lambda$ factors through $\Gal(F/K)$ for the finite Galois extension
$F\subset K^{\rm sep}$ generated by the conjugates of a set of generators.
For $\lambda$ a prime of $A$ and $K_\lambda=\mathrm{Frac}(A_\lambda)$ we
obtain, from the exact sequences above, $G_K$-equivariant identifications
\begin{equation}\label{eq:tate-lattice}
  V_\lambda(\phi)\cong\Lambda\otimes_AK_\lambda\ (v(t)<0),\qquad
  0\to V_\lambda(\psi)\to V_\lambda(\phi)\to\Lambda\otimes_AK_\lambda\to0
  \ (v\ \text{finite}).
\end{equation}

\subsection{Conductors}

\begin{definition}\label{def:conductors}
For a place $v$ choose a prime $\lambda$ of $A$; when $v$ is finite, $\lambda$
must differ from the residue characteristic $\fp_v=\{a\in A:v(a(t))>0\}$ of
$v$.  Put
\[
  \beta_v(\phi)=\sup\{u>0:I_v^u\text{ acts nontrivially on }V_\lambda(\phi)\},
  \quad
  n_v(\phi)=\bigl(r-\dim V_\lambda^{I_v}\bigr)+\int_0^\infty
  \bigl(r-\dim V_\lambda^{I_v^u}\bigr)du .
\]
The conductor $\fst(\phi)$ is \eqref{eq:fstar-intro}, the Artin-type
conductor is $\fArt(\phi)=\sum_vn_v(\phi)[v]$, and we write
\[
  \cR(\phi)=\frac1D\sum_{v\ \text{finite, bad}}\deg v,\qquad
  \cW(\phi)=\frac1D\sum_v\beta_v(\phi)\deg v,
\]
so that $\deg\fst(\phi)/D=\cR(\phi)+\cW(\phi)$.  The finite part
$\fst^{\rm fin}(\phi)$ of the conductor is the sum of the terms of
$\fst(\phi)$ at the finite places.
\end{definition}

By Theorem~\ref{thm:local} below, $\beta_v$ and $n_v$ are finite and
independent of $\lambda$, $\beta_v=0$ at finite places of good reduction, and
$\fst(\phi)\le\fArt(\phi)$ coefficientwise.  We call $\fArt$ Artin-type
because the coefficients have characteristic $p$; we do not use any
property of Artin conductors in characteristic zero.

\subsection{Curves}

\begin{fact}\label{fact:jac}
If $p\nmid n$, the $n$-torsion of the Jacobian of a smooth projective curve
of genus $g$ over an algebraically closed field has $n^{2g}$ points
\cite[I, Thm.~7.2 and Remark~7.3, pp.~33--34; III, Remark~1.4(e),
p.~86]{Mil08}; see also \cite{Mum70}.
\end{fact}

\begin{fact}\label{fact:np}
Let $P(X)=\sum_{k=0}^Nc_kX^k$ with $c_0c_N\ne0$ over a complete field with
valuation $v$.  The largest valuation of a root of $P$ is
$\max_{k\ge1}(v(c_0)-v(c_k))/k$.  In particular $P$ has a root $\alpha$ with
$v(\alpha)\ge-\rho$ if and only if $\min_{k\ge1}(v(c_k)-k\rho)\le v(c_0)$.
\end{fact}

\begin{proof}
Let $\alpha_1,\dots,\alpha_N$ be the roots, so that
$P=c_0\prod_j(1-X/\alpha_j)$ and $c_k/c_0=(-1)^ke_k(\beta_1,\dots,\beta_N)$
with $\beta_j=\alpha_j^{-1}$ and $e_k$ the elementary symmetric polynomials.
Let $m=\min_jv(\beta_j)$ and let $\mu\ge1$ be the number of $j$ with
$v(\beta_j)=m$.  Every monomial of $e_k$ has valuation at least $km$, so
$(v(c_0)-v(c_k))/k\le-m$ for all $k\ge1$ (with $v(0)=+\infty$), and $e_\mu$
has exactly one monomial of valuation $\mu m$ while the others have larger
valuation, so equality holds for $k=\mu$.  Hence
$\max_{k\ge1}(v(c_0)-v(c_k))/k=-m=\max_jv(\alpha_j)$.  The last assertion
restates $\max_{k\ge1}(v(c_0)-v(c_k))/k\ge-\rho$.  (Equivalently, apply
\cite[(2.7)--(2.7$'$)]{Laz62} to $X^NP(1/X)$.)
\end{proof}

\subsection{Two elementary lemmas}

\begin{lemma}\label{lem:kerd}
Let $F$ be a finite extension of $k$.  Then $[F:F^p]=p$; the $F$-vector
space $\Omega^1_{F/\Fq}$ has dimension one and is spanned by $dz$ for every
$z\in F\setminus F^p$; and the kernel of $d\colon F\to\Omega^1_{F/\Fq}$ is
$F^p$.  In particular $F^p\ne F$, and $d$ does not vanish on any set of
generators of $F$ over $\Fq$.
\end{lemma}

\begin{proof}
Since $\Fq$ is perfect, $k^p=\Fq(t^p)$, and $1,t,\dots,t^{p-1}$ are linearly
independent over $\Fq(t^p)$ (clear denominators and compare the exponents of
$t$ modulo $p$); they span $k$ over $k^p$, since $k=k^p(t)$ and $t$ is a root
of $X^p-t^p$, so $[k:k^p]=p$.  The map $x\mapsto x^p$ is an isomorphism
of $F$ onto $F^p$ carrying $k$ onto $k^p$, so $[F^p:k^p]=[F:k]$, and
$[F:F^p]=[F:k^p]/[F^p:k^p]=[k:k^p]=p$.  Let $z\in F\setminus F^p$.  As $p$ is
prime, $F=F^p(z)$ with basis $1,z,\dots,z^{p-1}$ over $F^p$, and the minimal
polynomial of $z$ is $X^p-z^p$, whose derivative is zero.  Every derivation
of $F$ over $\Fq$ vanishes on $F^p$, since $D(y^p)=py^{p-1}Dy=0$, so it is
determined by its value at $z$; hence $\Omega^1_{F/\Fq}$ is spanned by $dz$.
The formal derivative with respect to $X$ preserves the ideal
$(X^p-z^p)$ of $F^p[X]$, so it induces a derivation $D_0$ of $F$ over $F^p$
with $D_0(z)=1$; hence $dz\ne0$.  Finally, for $y=\sum_{i<p}c_iz^i$ with
$c_i\in F^p$ we have $dy=\bigl(\sum_{i=1}^{p-1}ic_iz^{i-1}\bigr)dz$, which
vanishes if and only if $c_1=\dots=c_{p-1}=0$, that is, $y\in F^p$.
Since $\ker d=F^p$ is a subfield of $F$ different from $F$, it contains no set
of generators of $F$ over $\Fq$.
\end{proof}

\begin{lemma}\label{lem:moore-product}
Let $Q$ be a power of $p$, let $F$ be a field containing $\mathbb{F}_Q$, and
let $x_1,\dots,x_n\in F$.  Choose for each point of
$\PP^{n-1}(\mathbb{F}_Q)$ a representative $(c_1,\dots,c_n)$ and put
$\ell_c=\sum_jc_jx_j$.  Then
\[
  \det\bigl(x_j^{Q^i}\bigr)_{0\le i<n,\ 1\le j\le n}=\epsilon\prod_c\ell_c
\]
for some $\epsilon\in\mathbb{F}_Q^\times$ depending only on $n$, $Q$ and the
representatives.  In particular the determinant is nonzero if and only if
$x_1,\dots,x_n$ are linearly independent over $\mathbb{F}_Q$.
\end{lemma}

\begin{proof}
Let $X_1,\dots,X_n$ be indeterminates and $\cD(X)=\det(X_j^{Q^i})\in
\mathbb{F}_Q[X_1,\dots,X_n]$.  Expanding, the terms are $\pm$ distinct
monomials $\prod_jX_j^{Q^{\sigma(j)}}$, one for each bijection
$\sigma\colon\{1,\dots,n\}\to\{0,\dots,n-1\}$, so $\cD\ne0$, and $\cD$ is
homogeneous of degree $1+Q+\dots+Q^{n-1}=|\PP^{n-1}(\mathbb{F}_Q)|$.  For a
representative $c$ with $c_{j_0}\ne0$, add $c_j/c_{j_0}$ times the $j$-th
column to the $j_0$-th for every $j\ne j_0$: since $c_j^{Q^i}=c_j$, the
$j_0$-th column becomes $c_{j_0}^{-1}(L_c,L_c^Q,\dots,L_c^{Q^{n-1}})$ with
$L_c=\sum_jc_jX_j$, so the linear form $L_c$ divides $\cD$.  The $L_c$ for
distinct points are pairwise non-proportional, hence pairwise coprime
irreducible elements of the factorial ring $\mathbb{F}_Q[X_1,\dots,X_n]$, so
their product divides $\cD$; comparing degrees, $\cD=\epsilon\prod_cL_c$
with $\epsilon\in\mathbb{F}_Q^\times$.  Substituting $X_j=x_j$ gives the
identity.  The last assertion follows, since $\ell_c=0$ for some $c$ exactly
when the $x_j$ are linearly dependent over $\mathbb{F}_Q$.
\end{proof}

\section{The height and the ramification of the \texorpdfstring{$T^2$}{T\^{}2}-division field}
\label{sec:global}

In this section we prove the following bound.

\begin{theorem}\label{thm:global}
Let $\phi$ have rank $r\ge2$ over $L$, let $M=L(\phi[T^2])$, and let $S$ be a
finite set of places of $L$ containing the infinite places and the finite
places of bad reduction.  Put $R=S\cup\{v:v(t)>0\}$.  Then
\begin{align}
  \hmod(\phi)&\le\Qq\bigl[1+s\bigl(\kappa_L+\sigma_R+W_R(M/L)\bigr)\bigr],
  \label{eq:global-R}\\
  \hmod(\phi)&\le\Qq\bigl[1+s\bigl(\kappa_L+\sigma_S+W_S(M/L)+1+2r\bigr)\bigr].
  \label{eq:global-S}
\end{align}
The same bounds hold with $W_R(M'/L)$, respectively $W_S(M'/L)$, for any
finite separable $M'\supseteq M$ in place of $W_R(M/L)$, respectively
$W_S(M/L)$.
\end{theorem}

\subsection{A logarithmic estimate for Moore determinants}

Let $F$ be a finite extension of $k$ and $U\subset F$ an $\Fq$-subspace of
dimension $n\ge2$.  For a basis $x_1,\dots,x_n$ the Moore matrix
$(x_j^{q^i})_{0\le i<n,\,1\le j\le n}$ is invertible
(Lemma~\ref{lem:moore-product}), so there are unique
meromorphic differentials $\gamma_0,\dots,\gamma_{n-1}$ on $F$ with
\begin{equation}\label{eq:gamma}
  dx=\sum_{i=0}^{n-1}x^{q^i}\gamma_i\qquad(x\in U);
\end{equation}
both sides are $\Fq$-linear in $x$, so the $\gamma_i$ do not depend on the
basis.

\begin{lemma}\label{lem:moore}
Let $R$ be a finite set of places of $F$ such that at every place $v\notin
R$ all nonzero elements of $U$ have the same valuation.  If
$\gamma_{n-1}\ne0$, then
\[
  \frac{q-1}{q}\,\Hv(U)\le\kappa_F+\sigma_R .
\]
\end{lemma}

\begin{proof}
Fix a place $v$ and choose a basis $x_1,\dots,x_n$ of $U$ adapted to the
filtration by valuation: $b_j=v(x_j)$ satisfy $b_1\ge\dots\ge b_n$, and
whenever several $x_j$ have a common valuation their leading coefficients are
linearly independent over $\Fq$ in the corresponding graded piece.  The Moore
determinant $\cD=\det(x_j^{q^i})$ is, up to a factor in $\Fq^\times$, the
product of one nonzero linear form $\sum_jc_jx_j$ for each point of
$\PP^{n-1}(\Fq)$ (Lemma~\ref{lem:moore-product} with $Q=q$);
in the adapted basis the forms whose last nonzero coordinate is $j$ have
valuation $b_j$, and there are $q^{j-1}$ of them.  Hence
\begin{equation}\label{eq:moore-val}
  v(\cD)=\sum_{j=1}^nq^{j-1}b_j .
\end{equation}
A change of basis multiplies $\cD$ by an element of $\Fq^\times$, so $\cD$ is a
well-defined element of $F^\times/\Fq^\times$, and the product formula gives
\begin{equation}\label{eq:moore-pf}
  \sum_v\deg v\sum_{j=1}^nq^{j-1}b_j(v)=0 .
\end{equation}

By Cramer's rule $\gamma_{n-1}=\cD'/\cD$, where $\cD'$ is $\cD$ with the row
$(x_j^{q^{n-1}})_j$ replaced by $(dx_j)_j$.  At every place
$\ord_v(dx_j)\ge b_j-1$.  If $v\notin R$ then $b_1=\dots=b_n=b$ and, with a
uniformizer $\pi$, $dx_j=b\,x_j\,d\pi/\pi+\pi^b\,du_j$ where $u_j=\pi^{-b}x_j$;
the first part is proportional to the first row of $\cD'$ and does not
contribute, so we may use $\ord_v\ge b_j$ for the last row.  Thus the last row
has orders at least $b_j-\mathbf{1}_R(v)$.  Each term of the expansion of
$\cD'$ has order at least $\sum_jm_jb_{\sigma(j)}-\mathbf 1_R(v)$ for a
permutation $\sigma$ and the multipliers $(m_j)=(1,q,\dots,q^{n-2},1)$, and by
the rearrangement inequality the smallest such sum pairs the largest
multipliers with the smallest $b_j$:
\[
  \ord_v\cD'\ge b_1+b_2+qb_3+\dots+q^{n-2}b_n-\mathbf 1_R(v).
\]
Subtracting \eqref{eq:moore-val},
\[
  \ord_v\gamma_{n-1}\ge-(q-1)\sum_{j=2}^nq^{j-2}b_j-\mathbf 1_R(v).
\]
By \eqref{eq:moore-pf},
$\sum_v\deg v\sum_{j\ge2}q^{j-2}b_j=-q^{-1}\sum_v\deg v\,b_1$.  Summing over
$v$ with weights $\deg v$ and using $\deg\divv(\gamma_{n-1})=c_F(2g_F-2)$,
\[
  c_F(2g_F-2)\ge\frac{q-1}{q}\sum_v\deg v\,b_1(v)-\sum_{v\in R}\deg v .
\]
Since $b_1(v)=\max_{0\ne x\in U}v(x)$, dividing by $D_F$ proves the lemma.
\end{proof}

The coefficient $(q-1)/q$ does not depend on $n$ because the denominator
$\cD$ is kept until after the product formula has been applied.

\subsection{The top Kodaira--Spencer component}
\label{subsec:KS}

For $\phi$ as in \eqref{eq:phiT} put
\begin{equation}\label{eq:etatop}
  \eta_{\rm top}(\phi)=da_{r-1}-a_{r-1}\,d\log a_r ,
\end{equation}
a differential on any field containing the coefficients.  The forms
$da_i-a_i\,d\log a_r$ ($1\le i<r$) are coordinates on deformations of $\phi$
modulo scalar conjugation, since the scalar direction has coordinates
$(w_ia_i)_i=(-a_i)_i$ in characteristic $p$; in the biderivation description
of the de Rham cohomology of $\phi$ \cite{Gek89}
they represent the Kodaira--Spencer class, and $\eta_{\rm top}$ is its last
component.  In rank two, with $a_1=g$ and $a_2=\Delta$, since $q+1=1$ in the
coefficient field,
\[
  \eta_{\rm top}=dg-g\,d\log\Delta=g\,d\log j ,
\]
the differential of Gekeler's modular forms \cite{Gek88}.  We use
$\eta_{\rm top}$ only through the following two identities.

\begin{lemma}\label{lem:KS}
Let $F$ contain the coefficients of $\phi$ and suppose $U=\phi[T]\subset F$.
Then the top coefficient in \eqref{eq:gamma} for $U$ is
$\gamma_{r-1}=-\eta_{\rm top}(\phi)/t$, and for every place $v$ of $F$
\begin{equation}\label{eq:np-torsion}
  \max_{0\ne x\in\phi[T]}v(x)=\max_{1\le i\le r}\frac{v(t)-v(a_i)}{q^i-1}\ge
  c_v(\phi).
\end{equation}
In particular $H_0(\phi)\le\Hv(\phi[T])$.
\end{lemma}

\begin{proof}
Differentiating $\phi_T(x)=0$ gives $t\,dx+x\,dt+\sum_{i=1}^rx^{q^i}da_i=0$.
Substituting $x^{q^r}=-a_r^{-1}(tx+\sum_{i<r}a_ix^{q^i})$ gives
\[
  dx=-\frac1t\Bigl(x\,(dt-t\,d\log a_r)+\sum_{i=1}^{r-1}x^{q^i}
  \bigl(da_i-a_i\,d\log a_r\bigr)\Bigr),
\]
and uniqueness in \eqref{eq:gamma} gives $\gamma_{r-1}$.  The equality in
\eqref{eq:np-torsion} is Fact~\ref{fact:np} for $\phi_T(X)/X$, whose nonzero
roots are the nonzero elements of $\phi[T]$.  For the inequality: if
$v(t)\ge0$ then $b_v^0=0$ and $-v(a_i)\le v(t)-v(a_i)$; if $v(t)<0$ then
$-v(a_i)-b_v^0=v(t)-v(a_i)$.
\end{proof}

\subsection{Rotation by a degree-one isogeny}

Choose $0\ne y\in\phi[T]$ and replace $\phi$ by $y^{-1}\phi y$, which does not
change $\hmod$ or $H_0$; write $f=\phi_T$ for the new polynomial.  Then
\[
  V=y^{-1}\phi[T^2]=\ker(f\circ f),\qquad U=y^{-1}\phi[T]=\ker f,\qquad
  1\in U\subset V .
\]
Let $K=\Fq(V)$ be the field generated over $\Fq$ by $V$.

\begin{lemma}\label{lem:Kfield}
The coefficients of $f$, including $t$, lie in $K$.  Hence $K$ is a finite
extension of $k$ contained in $M=L(\phi[T^2])$.
\end{lemma}

\begin{proof}
Choose $\Fq$-independent $x_0,\dots,x_r\in V$ (possible as $\dim V=2r>r$).
The linear system $tx_j+\sum_{i=1}^ra_ix_j^{q^i}=f(x_j)$ has right side in
$U\subset V$ and invertible Moore matrix (Lemma~\ref{lem:moore-product}).
Since $y\in\phi[T]\subset M$,
$V\subset M$.
\end{proof}

For $0\ne u\in U$ put $\lambda_u=u^{q-1}$ and $B_u(X)=X^q-\lambda_uX$, an
additive polynomial with kernel $\Fq u\subseteq\ker f$.  Right division in the
ring of additive polynomials gives $f=Q\circ B_u$ (the remainder is a linear
term vanishing at $u$), and we put $f^{[u]}=B_u\circ Q$, so that
\begin{equation}\label{eq:quot}
  B_u\circ f=f^{[u]}\circ B_u .
\end{equation}
The module $f^{[u]}$ has rank $r$ and the same linear coefficient $t$.  Writing
$f=\sum_{i=0}^ra_iX^{q^i}$ and $f^{[u]}=\sum a_i'X^{q^i}$, comparison of the
coefficients of $X^{q^{r+1}}$ and $X^{q^r}$ in \eqref{eq:quot} gives
\begin{equation}\label{eq:quotcoef}
  a_r'=a_r^q,\qquad a_{r-1}'=a_{r-1}^q-\lambda_ua_r+a_r^q\lambda_u^{q^r},
\end{equation}
and therefore, since $d\log a_r'=0$ and $q$-th powers have zero differential,
\begin{equation}\label{eq:etaquot}
  \eta_{\rm top}(f^{[u]})=-d(\lambda_ua_r).
\end{equation}

\begin{lemma}\label{lem:rotation}
There is $0\ne u\in U$ with $\eta_{\rm top}(f^{[u]})\ne0$ in
$\Omega^1_{K/\Fq}$.
\end{lemma}

\begin{proof}
Suppose not.  For $u=1$, \eqref{eq:etaquot} gives $da_r=0$, and then for every
$u$ it gives $0=a_r\,d\lambda_u=-a_ru^{q-2}\,du$, so $du=0$ for all $u\in U$.
The factorization $f(X)=a_r\prod_{u\in U}(X-u)$ shows that every coefficient
of $f$, including $t$, has zero differential, hence so does every coefficient
of $f\circ f$.  Differentiating $(f\circ f)(x)=0$ for $x\in V$ gives
$t^2\,dx=0$.  So $d$ vanishes on a set of generators of $K$, hence on $K$,
which contradicts Lemma~\ref{lem:kerd}.
\end{proof}

The argument needs neither $dt\ne0$ in $K$ nor any separability of the
$j$-invariant.  For the $u$ of Lemma~\ref{lem:rotation} put
\begin{equation}\label{eq:Uprime}
  U'=f^{[u]}[T]=B_u\bigl(\{x\in V:f(x)\in\Fq u\}\bigr),
\end{equation}
an $r$-dimensional $\Fq$-subspace of $K$: indeed $f$ maps $V$ onto $U$, the
preimage of $\Fq u$ has dimension $r+1$ and contains $\ker B_u$, and
$f^{[u]}(B_u(x))=B_u(f(x))$ vanishes exactly when $f(x)\in\Fq u$.  Since
$B_u(x)=\prod_{c\in\Fq}(x-cu)$ is a product of nonzero elements of $V$
whenever it is nonzero, every place at which all nonzero elements of $V$ are
units is also such a place for $U'$.  Let $R_K$ be the set of places of $K$
at which some nonzero element of $V$ is not a unit.  By Lemma~\ref{lem:KS}
for $f^{[u]}$ over $K$, Lemma~\ref{lem:rotation} and Lemma~\ref{lem:moore},
\begin{equation}\label{eq:Uprime-bound}
  \Hv(U')\le\Qq\,(\kappa_K+\sigma_{R_K}).
\end{equation}

\subsection{The height cost of the rotation}

\begin{lemma}\label{lem:isogcost}
$H_0(f)\le H_0(f^{[u]})+1$.
\end{lemma}

\begin{proof}
Fix a place $v$ and write $c=c_v(f)$, $b=b_v^0$; recall that $f^{[u]}$ has the
same linear coefficient $t$, so $b_v^0$ is the same for both.  For any module
$g$ with linear coefficient $t$ and any scalar $z$, $c_v(z^{-1}gz)=c_v(g)-v(z)$.

Choose $z$ with $v(z)=c$ and put $f_0=z^{-1}fz$: its coefficients have
valuation at least $-b$, with equality for some nonlinear one, and
$u_0=z^{-1}u$ is a root of $f_0$.  Substituting $X=zY$ in \eqref{eq:quot}
gives $B_1\circ f_0=f_1'\circ B_1$ with $B_1(Y)=Y^q-\lambda'Y$,
$\lambda'=\lambda_uz^{1-q}$ and $f_1'=z^{-q}f^{[u]}z^q$, so
\begin{equation}\label{eq:book1}
  c_v(f^{[u]})=qc+c_v(f_1').
\end{equation}
Here $v(\lambda')=(q-1)(v(u)-c)$.  Let $m=\max\{0,(q-1)(c-v(u))\}$, choose
$\mu$ with $v(\mu)=m$, and put $B_0=\mu B_1$ and $f_0'=\mu f_1'\mu^{-1}$, so
that $B_0\circ f_0=f_0'\circ B_0$, $B_0$ has integral coefficients one of
which is a unit, and
\begin{equation}\label{eq:book2}
  c_v(f_0')=c_v(f_1')+m.
\end{equation}
We claim $c_v(f_0')\ge0$, that is, some nonlinear coefficient of $f_0'$ has
valuation at most $-b$.  Choose a scalar $\varpi$ with $v(\varpi)=b$ and put
$G=\varpi f_0=\sum_iG_iX^{q^i}$.  Then $G$ is integral, and
$\delta=\max\{i:v(G_i)=0\}$ satisfies $\delta\ge1$.  Moreover
\[
  \varpi\,B_0\circ f_0=\alpha\,G^{(q)}\circ X^q+\beta\,G,\qquad
  \alpha=\mu\varpi^{1-q},\ \beta=-\mu\lambda' ,
\]
where $G^{(q)}$ has the $q$-th powers of the coefficients of $G$.  Let $\nu=
\min(v(\alpha),v(\beta))$; since $\min(v(\mu),v(\mu\lambda'))=0$ and
$v(\alpha)\le v(\mu)$, we have $\nu\le0$.  The left side has a coefficient of
valuation exactly $\nu$: if $\nu=v(\alpha)$, the coefficient of
$X^{q^{\delta+1}}$ is $\alpha G_\delta^q+\beta G_{\delta+1}$ with
$v(\beta G_{\delta+1})>v(\beta)\ge\nu$ (or $G_{\delta+1}=0$); if
$\nu=v(\beta)<v(\alpha)$, the coefficient of $X^{q^\delta}$ is
$\alpha G_{\delta-1}^q+\beta G_\delta$ with $v(\alpha G_{\delta-1}^q)>\nu$.
\begin{itemize}
\item If $\nu<0$, the left side is not integral.  If every nonlinear
  coefficient of $f_0'$ had valuation $>-b$, then $\varpi f_0'$ (whose linear
  coefficient $\varpi t$ is integral) and $B_0$ would be integral, and so
  would $\varpi f_0'\circ B_0=\varpi B_0\circ f_0$, a contradiction.
\item If $\nu=0$ and $v(\mu)=0$, then $v(\alpha)=-b(q-1)\ge0$ forces $b=0$
  and $\bar\alpha\ne0$; the reduction of the left side is
  $\bar\alpha\,\bar G^{(q)}\circ X^q+\bar\beta\bar G$, of degree
  $q^{\delta+1}\ge q^2$, while if every nonlinear coefficient of $f_0'$ had
  positive valuation the right side would reduce to $\bar t\,\bar B_0$, of
  degree at most $q$.
\item If $\nu=0$ and $v(\mu)>0$, then $v(\beta)=0$ and $\bar B_0$ is
  linear; the reduction of the left side has degree at least $q^\delta\ge q$,
  and under the same assumption the right side would reduce to
  $\overline{\varpi t}\,\bar B_0$, of degree at most $1$.
\end{itemize}
This proves the claim.  By \eqref{eq:book1} and \eqref{eq:book2},
\[
  c_v(f^{[u]})\ge qc-m=c+(q-1)v(u)-(q-1)\bigl(v(u)-c\bigr)_+ .
\]
If $v(u_0)>0$, the vanishing of $f_0(u_0)$ forces the linear term $tu_0$ to
have valuation at least that of a nonlinear term, so
$v(t)+v(u_0)\ge-b+qv(u_0)$; hence in all cases
$(q-1)(v(u)-c)_+\le\max(0,v(t))$.  Therefore
$c_v(f^{[u]})\ge c_v(f)+(q-1)v(u)-\max(0,v(t))$.  Summing with weights
$\deg v/D_K$ over the places of $K$, the middle term vanishes by the product
formula and the last gives $h(1/t)=1$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:global}}

By \eqref{eq:H0-hmod}, the invariance of $H_0$, Lemma~\ref{lem:isogcost},
Lemma~\ref{lem:KS} for $f^{[u]}$, and \eqref{eq:Uprime-bound},
\begin{equation}\label{eq:fieldofmoduli}
  \hmod(\phi)\le H_0(f)+\tfrac1{q-1}\le H_0(f^{[u]})+\Qq\le\Hv(U')+\Qq
  \le\Qq\bigl(1+\kappa_K+\sigma_{R_K}\bigr).
\end{equation}
Note $\kappa_K+\sigma_{R_K}\ge0$, by \eqref{eq:Uprime-bound} and
$\Hv(U')\ge0$.

Now descend from $K$ to $L$ through $M=L(\phi[T^2])\supseteq K$.  Let $v$ be a
finite place of $L$ of good reduction with $v(t)=0$.  By
Lemma~\ref{lem:goodplace}(i) all nonzero elements of $\phi[T^2]$ have the
same valuation at each place of $M$ above $v$, so all nonzero elements of
$V=y^{-1}\phi[T^2]$ are units there, and $M/L$ is unramified at $v$.  Hence
every place of $M$ above a place of $R_K$ lies above $R$, and $M/L$ is
unramified outside $R$.  Let $R_M$ be the set of places of $M$ above $R$.
Lemma~\ref{lem:logRH}(ii) for $K\subseteq M$ (its last assertion, as $M/L$ is
separable and $\kappa_K+\sigma_{R_K}\ge0$) and Lemma~\ref{lem:logRH}(i) give
\[
  \kappa_K+\sigma_{R_K}\le s(\kappa_M+\sigma_{R_M})
  =s\bigl(\kappa_L+\sigma_R+W_R(M/L)\bigr).
\]
With \eqref{eq:fieldofmoduli} this is \eqref{eq:global-R}.  For
\eqref{eq:global-S}: at a place $v\notin S$ with $v(t)>0$ the reduction is
good, so $w_v(M/L)\le[M:L]^{-1}\sum_{w\mid v}f_wd_w\le2r\,v(t)$ by
Lemma~\ref{lem:goodplace}(ii); and
$\frac1D\sum_{v(t)>0}\deg v\,v(t)=h(1/t)=1$ bounds both $\sigma_{R\setminus
S}$ and $\frac1D\sum_{v\in R\setminus S}\deg v\,v(t)$.  The last assertion
follows from Lemma~\ref{lem:monotone}.  \qed

\section{The local conductor}
\label{sec:local}

\begin{theorem}\label{thm:local}
Let $v$ be a place of $L$ and $\phi$ of rank $r$ over $L$.  For $0\ne a\in A$
let $b_v(\phi[a])$ be the largest wild upper break of $L_v(\phi[a])/L_v$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\beta_v(\phi)$ and $n_v(\phi)$ are finite and do not depend on the
  allowed choice of $\lambda$.
\item Let $v$ be finite, $c=\max_i(-v(a_i))/(q^i-1)$, and let $d$ be the
  rank of the reduction of $z^{-1}\phi z$ for any $z$ with $v(z)=c$.  Then
  $r-\dim V_\lambda(\phi)^{I_v}$ equals $r-d$ if $c\in\mathbb{Z}$ and $r$
  otherwise.  In particular it vanishes exactly when $\phi$ has good
  reduction at $v$, and then $\beta_v(\phi)=0$.
\item For every nonconstant $a\in A$,
  \[
    b_v(\phi[a])\le\beta_v(\phi)+\Pp\,r\,v(a(t))\quad(v\ \text{finite}),
    \qquad b_v(\phi[a])\le\beta_v(\phi)\quad(v(t)<0).
  \]
\item $w_v(L(\phi[a])/L)\le b_v(\phi[a])$, and
  $\fst(\phi)\le\fArt(\phi)$ coefficientwise.
\end{enumerate}
\end{theorem}

\subsection{The infinite places}
\label{subsec:local-inf}

Let $v(t)<0$, $K=L_v$, and let $\Lambda$ and $F$ be as in
Fact~\ref{fact:unif-inf} and the remark after it.  By
\eqref{eq:tate-lattice}, for $u\ge0$ the subspace of
$V_\lambda(\phi)=\Lambda\otimes_AK_\lambda$ fixed by $I^u$ is
$\Lambda^{I^u}\otimes_AK_\lambda$, because invariants of a finite group acting
on a free $A$-module are the kernel of an $A$-linear map between free modules,
and $K_\lambda$ is flat over $A$.  So $\dim V_\lambda^{I^u}=\mathrm{rk}_A
\Lambda^{I^u}$ does not depend on $\lambda$, it is a step function of $u$
with finitely many jumps because $I^u$ acts through $\Gal(F/K)$, and
$\beta_v(\phi)=b(F/K)$.  Since $\phi[a]\cong a^{-1}\Lambda/\Lambda$, an element
of $I^u$ acting trivially on $\Lambda$ acts trivially on $\phi[a]$, so
$b_v(\phi[a])\le b(F/K)=\beta_v(\phi)$.  This proves (i) and (iii) at $v$.

\subsection{Principal parts}
\label{subsec:pp}

In Sections~\ref{subsec:pp}--\ref{subsec:kummer}, $F$ is a complete
discretely valued field of characteristic $p$ with finite residue field
$\kappa$, which we identify with the constant field of $F$, so that
$F=\kappa((\pi))$; we write $q=p^f$.  Let $t\in\cO_F$ and let $\psi$ be a
Drinfeld module over $F$ with good reduction of rank $d\ge1$:
$\psi_T=tX+\sum_{j=1}^db_jX^{q^j}$ with $b_j\in\cO_F$ and $b_d\in\cO_F^\times$.
Let $\bar\psi$ be the module over $\kappa\subset F$ obtained by reducing the
coefficients: $\bar\psi_T=\bar tX+\sum_j\bar b_jX^{q^j}$.  We work in the
ring of formal series $\sum_{i\le N}c_i\tau^i$ with coefficients in the
perfection of $F$, with $\tau c=c^q\tau$.

\begin{lemma}\label{lem:Vseries}
There is a series $\mathcal{V}=\sum_{i\ge0}V_i\tau^{-i}$ with all $V_i\in F$,
$V_0\equiv1\pmod{\fm}$ and $V_i\in\fm$ for $i>0$, such that
$\psi_a\mathcal{V}=\mathcal{V}\bar\psi_a$ for all $a\in A$.
\end{lemma}

\begin{proof}
It suffices to treat $a=T$.  Comparing the coefficients of $\tau^{d-i}$ in
$\psi_T\mathcal V=\mathcal V\bar\psi_T$ gives, for each $i\ge0$, an equation
$b_dV_i^{q^d}-\bar b_d^{\,q^{-i}}V_i=C_i$ with $C_i$ a polynomial in
$V_0,\dots,V_{i-1}$ and the coefficients; the coefficients of $\tau^m$ with
$m>d$ vanish on both sides.  For $i=0$, $C_0=0$ and $X^{q^d-1}=\bar b_d/b_d$
has a root $V_0\equiv1$ by Hensel's lemma.  For $i>0$, reducing the
coefficient identity with $\bar V_0=1$ and $\bar V_{i'}=0$ for $0<i'<i$ shows
$C_i\in\fm$ (the two contributions of $V_0$ are $b_{d-i}$ and $\bar
b_{d-i}$, with $b_0=t$); since the derivative $-\bar b_d^{\,q^{-i}}$ is a unit,
Hensel's lemma gives a root $V_i\in\fm$.
\end{proof}

For $m>0$ prime to $p$, $0\le e<fd$ and $\beta\in\kappa$ put
\begin{equation}\label{eq:Umeb}
  U_{m,e}(\beta)=\sum_{i=0}^{\lfloor e/f\rfloor}V_i\,
  \bigl(\beta\,\pi^{-mp^e}\bigr)^{q^{-i}}\in F .
\end{equation}
The exponents $mp^{e-fi}$ are integers, $U_{m,e}$ is additive in $\beta$ and
$\Fq$-linear, and for $\beta\ne0$ its pole order is $mp^e$ with leading
coefficient $\beta$ modulo $\fm$.

\begin{lemma}\label{lem:pp}
Every class in $F/\cO_F$ has a unique representative
\begin{equation}\label{eq:ppdecomp}
  \gamma\equiv\sum_{m,e,j}\psi_{T^j}\bigl(U_{m,e}(\beta_{m,e,j})\bigr)
  \pmod{\cO_F},
\end{equation}
with finitely many nonzero $\beta_{m,e,j}\in\kappa$, where $p\nmid m$,
$0\le e<fd$ and $j\ge0$.  For each $m$ the classes with only $m$-components
form a sub-$A$-module $\mathcal{P}_m$ of $F/\cO_F$ (for the action of $\psi$),
free of finite rank, and $F/\cO_F=\bigoplus_m\mathcal P_m$.
\end{lemma}

\begin{proof}
$\psi_{T^j}$ has integral coefficients and a unit leading coefficient of
degree $q^{dj}$, so $\psi_{T^j}(U_{m,e}(\beta))$ has pole order
$mp^{e+fdj}$, with leading coefficient a unit times $\beta^{q^{dj}}$.  Every
positive integer is uniquely of the form $mp^{e+fdj}$ with $p\nmid m$,
$0\le e<fd$, $j\ge0$, and $\beta\mapsto\beta^{q^{dj}}$ is bijective on
$\kappa$.  So the largest pole of $\gamma$ can be cancelled uniquely, and
induction on the pole order gives existence and uniqueness.  Since $\psi_c$
is multiplication by $c$ for $c\in\Fq$, $cU_{m,e}(\beta)=U_{m,e}(c\beta)$,
and $\psi_T$ maps the $(m,e,j)$-term to the $(m,e,j+1)$-term, the
decomposition is $A$-linear and $\mathcal P_m\cong A\otimes_{\Fq}\kappa^{fd}$.
\end{proof}

For $\gamma\in F$ let $M_F(\gamma)$ be the largest $m$ with some
$\beta_{m,e,j}\ne0$, or $0$ if $\gamma\in\cO_F$.  Then
$M_F(\psi_a\gamma)=M_F(\gamma)$ for $a\ne0$, and $M_F(\gamma+\gamma')\le
\max(M_F(\gamma),M_F(\gamma'))$.

\subsection{Artin--Schreier characters of Kummer extensions}

Fix a nonconstant $a\in A$ and write $B=\psi_a=\sum_{j=0}^NB_jX^{q^j}$, with
$N=d\deg a$, $B_0=a(t)$ and $B_N$ a unit;
we assume $a(t)\ne0$, which holds in all our applications since $t$ is
transcendental over $\Fq$.  On the perfection of $F$ define the
adjoint
\begin{equation}\label{eq:adjoint}
  B^\dagger(c)=\sum_{j=0}^N(B_jc)^{q^{-j}} .
\end{equation}
For additive polynomials $P,Q$ one has $(P\circ Q)^\dagger=Q^\dagger\circ
P^\dagger$.  Let $E=F(\psi[a])$, and write $[x]$ for the class of $x\in E$ in
$E/\wp(E)$, $\wp(y)=y^p-y$.  The map $E/\wp(E)\to E^{\rm perf}/\wp(E^{\rm
perf})$ is injective, because a root of $Y^p-Y-x$ is separable over $E$; in
$E^{\rm perf}/\wp(E^{\rm perf})$ we have $[cP(x)]=[P^\dagger(c)x]$, since $[y]=[y^p]$.

\begin{lemma}\label{lem:dual}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\ker B^\dagger$ has $q^N$ elements, all in $E$.
\item For $\gamma\in F$ and a root $x_0$ of $B(X)=\gamma$, the field
  $E(x_0)$ is generated over $E$ by the roots of $y^p-y=c\gamma$,
  $c\in\ker B^\dagger$.
\item If $c\in\ker B^\dagger$ then $-v_E(c)\le\Qq\,v_E(a(t))$.
\end{enumerate}
\end{lemma}

\begin{proof}
For an $\mathbb{F}_p$-linear character $\chi\colon\ker B\to\mathbb{F}_p$ let
$Q_\chi=\sum_{k<fN}c_kX^{p^k}$ be the unique $p$-additive polynomial of
degree $<q^N$ with $Q_\chi=\chi$ on $\ker B$ (the $p$-Moore matrix of an
$\mathbb F_p$-basis is invertible by Lemma~\ref{lem:moore-product} with
$Q=p$); its coefficients lie in $E$.  Since
$Q_\chi^p-Q_\chi$ vanishes on $\ker B$, it is right divisible by $B$, and the
degree forces $Q_\chi^p-Q_\chi=c_\chi B$ with $c_\chi\in E$.  Taking
adjoints, $B^\dagger(c_\chi)=Q_\chi^\dagger(1-1)=0$.  Distinct characters give
distinct $c_\chi$, since $P^p=P$ forces $P=0$ for a $p$-additive $P$.  There
are $q^N$ characters, and $B^\dagger(c)^{q^N}$ is a separable polynomial of
degree $q^N$ in $c$, since only its term $B_Nc$ has nonzero derivative.  This
proves (i).  For (ii), $Q_\chi(x_0)^p-Q_\chi(x_0)=c_\chi\gamma$, and
$\sigma\in\Gal(E(x_0)/E)$ adds $\chi(\sigma x_0-x_0)$ to $Q_\chi(x_0)$; so the
subfield generated by the $Q_\chi(x_0)$ is fixed exactly by the $\sigma$ with
$\sigma x_0=x_0$.  For (iii), if $v_E(c)<0$, the terms of
$B^\dagger(c)=0$ with $j\ge1$ have valuation at least $v_E(c)/q$, so the term
$a(t)c$ cannot be the unique term of least valuation:
$v_E(a(t))+v_E(c)\ge v_E(c)/q$.
\end{proof}

\begin{lemma}\label{lem:adjoint}
For $c\in\ker B^\dagger$ and $k\ge0$ put
$D_k(c)=\sum_{i=0}^k(cV_i)^{q^i}$, and $D_k(c)=0$ for $k<0$.  Then
$D_k(c)\in E^{q^{k+1}}$.
\end{lemma}

\begin{proof}
Write $[\,\cdot\,]_m$ for the coefficient of $\tau^m$.  Since $B^\dagger(c)=0$,
\[
  0=\sum_{i=0}^k\bigl(V_iB^\dagger(c)\bigr)^{q^{N+i}}
  =\sum_{i=0}^k\sum_{j=0}^N\bigl(cB_jV_i^{q^j}\bigr)^{q^{N+i-j}} .
\]
Work modulo the additive group $E^{q^{k+1}}$; the terms with $N+i-j\ge k+1$
drop out.  For each $s\le k$ the terms with $N+i-j=s$ add up to
$\bigl(c\,[B\mathcal V]_{N-s}\bigr)^{q^s}$, because every term of
$[B\mathcal V]_{N-s}=\sum_iB_{N-s+i}V_i^{q^{N-s+i}}$ has $i\le s\le k$.  By
Lemma~\ref{lem:Vseries}, $[B\mathcal V]_{N-s}=[\mathcal V\bar B]_{N-s}=
\sum_{j-i=N-s}V_i\bar B_j^{\,q^{-i}}$, where $\bar B=\bar\psi_a$.  Regrouping by
$j$,
\[
  \sum_{j=0}^N\bigl(\bar B_j\,D_{k-N+j}(c)\bigr)^{q^{N-j}}\in E^{q^{k+1}} .
\]
Induct on $k$.  For $j<N$, $D_{k-N+j}(c)\in E^{q^{k-N+j+1}}$ by induction, so
the $j$-th summand lies in $E^{q^{k+1}}$ (note $\bar B_j\in\kappa$ is a
$q^{k+1}$-th power).  The remaining summand is $\bar B_ND_k(c)$ with $\bar
B_N\in\kappa^\times$.
\end{proof}

\begin{lemma}\label{lem:AS-reduce}
Let $c\in\ker B^\dagger$, $p\nmid m$, $0\le e<fd$, $\beta\in\kappa$ and
$k=\lfloor e/f\rfloor$.  Then $D_k(c)^{p^{-e}}\in E$,
\[
  [\,c\,U_{m,e}(\beta)\,]=\bigl[\,D_k(c)^{p^{-e}}\beta^{p^{-e}}\pi^{-m}\,\bigr]
  \quad\text{in }E/\wp(E),
\]
and $-v_E\bigl(D_k(c)^{p^{-e}}\bigr)\le\Qq\,v_E(a(t))$.
\end{lemma}

\begin{proof}
Each term $cV_i(\beta\pi^{-mp^e})^{q^{-i}}$ lies in $E$, and raising it to the
$q^i$-th power does not change its class; this gives
$[cU_{m,e}(\beta)]=[D_k(c)\beta\pi^{-mp^e}]$.  Since $e<f(k+1)$, $p^e$
divides $q^{k+1}$, so by Lemma~\ref{lem:adjoint} $D_k(c)\beta\pi^{-mp^e}$ is
the $p^e$-th power of the element $D_k(c)^{p^{-e}}\beta^{p^{-e}}\pi^{-m}$ of
$E$, with the same class.  For the valuation: if $v_E(c)\ge0$ then $D_k(c)$
is integral; if $v_E(c)<0$ then $v_E(D_k(c))\ge q^kv_E(c)$ because the $V_i$
are integral, and $q^k\le p^e$, so
$v_E(D_k(c)^{p^{-e}})\ge v_E(c)\ge-\Qq v_E(a(t))$ by Lemma~\ref{lem:dual}(iii).
\end{proof}

\subsection{Kummer ramification}
\label{subsec:kummer}

\begin{proposition}\label{prop:kummer-bound}
For $\gamma\in F$,
$b\bigl(F(\psi[a],\psi_a^{-1}\gamma)/F\bigr)\le M_F(\gamma)+(\Pp d+\Qq)\,
v_F(a(t))$.
\end{proposition}

\begin{proof}
Let $E=F(\psi[a])$ and $E'=E(x_0)$ with $B(x_0)=\gamma$; $E'/F$ is Galois.
Decompose $\gamma$ as in \eqref{eq:ppdecomp}, plus an integral element
$\gamma_0$.  For $c\in\ker B^\dagger$, $[c\,\psi_{T^j}(U)]=[\psi_{T^j}^\dagger(c)
\,U]$, and $\psi_{T^j}^\dagger(c)\in\ker B^\dagger$ because $B$ and $\psi_{T^j}$
commute.  By Lemma~\ref{lem:AS-reduce} each class $[c\gamma]$ has a
representative of pole order at most $e(E/F)M_F(\gamma)+\Qq v_E(a(t))$, the
integral part $c\gamma_0$ contributing pole order at most $\Qq v_E(a(t))$.  By
Lemma~\ref{lem:dual}(ii), Fact~\ref{fact:local}(iii) and~(iv),
$b(E'/E)\le e(E/F)\bigl(M_F(\gamma)+\Qq v_F(a(t))\bigr)$.  By
Lemma~\ref{lem:goodplace}(ii) applied to $\psi$, $w(E/F)\le d\,v_F(a(t))$, so
$b(E/F)\le\Pp d\,v_F(a(t))$ by Lemma~\ref{lem:herbrand}(i).  Now
Lemma~\ref{lem:herbrand}(iii) and~(ii) give
$b(E'/F)\le\max\{b(E/F),\varphi_{E/F}(b(E'/E))\}\le b(E/F)+M_F(\gamma)+
\Qq v_F(a(t))$.
\end{proof}

\begin{lemma}\label{lem:kummer-exact}
Let $\lambda$ be a prime of $A$ different from the residue characteristic of
$F$, let $\Gamma\subseteq F$ be a finitely generated $\psi(A)$-submodule, and
let $u>0$.  For every $n\ge1$, the group $G_F^u$ acts trivially on
$\psi_{\lambda^n}^{-1}(\Gamma)$ if and only if, for every $\gamma\in\Gamma$,
the components of $\gamma$ in $\mathcal P_m$ for $m\ge u$ lie in
$\psi_{\lambda^n}(\bigoplus_{m\ge u}\mathcal P_m)$.  In particular the
largest upper break of $F(\psi[\lambda^\infty],\psi_{\lambda^{-\infty}}\gamma)/F$
is $M_F(\gamma)$, for every such $\lambda$.
\end{lemma}

\begin{proof}
Let $a=\lambda^n$.  Now $v_F(a(t))=0$, so $E=F(\psi[a])$ is unramified over
$F$, every $c\in\ker B^\dagger$ is integral by Lemma~\ref{lem:dual}(iii), and
reduction is a bijection from $\ker B^\dagger$ onto $\ker\bar B^\dagger$,
because $(B^\dagger(c))^{q^N}$ has unit leading and linear coefficients.  For
$c\in\ker B^\dagger$ write $\bar c$ for its reduction.  By
Lemma~\ref{lem:AS-reduce} and $D_k(c)\equiv c\pmod{\fm}$, the class
$[c\gamma]$ is represented by $\sum_m\ell_m\pi^{-m}$ plus an integral element,
with $\ell_m\in\cO_E$ and
\[
  \bar\ell_m=L_m(\bar c):=\sum_{e,j}\bigl(\beta_{m,e,j}\,\bar\psi_{T^j}^{\,\dagger}
  (\bar c)\bigr)^{p^{-e}} .
\]
As an element of the ring $\kappa[\tau_p^{-1}]$ of additive polynomials in
the inverse of $\tau_p\colon x\mapsto x^p$, the term $(e,j)$ of $L_m$ has
top degree $e+fdj$ with a nonzero coefficient when $\beta_{m,e,j}\ne0$; these
degrees are distinct, so $(\beta_{m,e,j})\mapsto L_m$ is an injective
$A$-linear map from $\mathcal P_m$ to $\kappa[\tau_p^{-1}]$, where $A$ acts on
the target by $L\mapsto L\circ\bar\psi_a^\dagger$ (because
$[c\,\psi_a(\gamma)]=[\psi_a^\dagger(c)\gamma]$).  By triangularity it is
bijective.  An element $L$ of $\kappa[\tau_p^{-1}]$ vanishes on all of
$\ker\bar\psi_a^\dagger$ if and only if it is right divisible by
$\bar\psi_a^\dagger$: write $L=Q\circ\bar\psi_a^\dagger+L'$ with $L'$ of
inverse degree $<fN$; after raising to a power of $p$, $L'$ becomes an
additive polynomial of degree $<q^N$ vanishing on the $q^N$ distinct roots
of $\bar\psi_a^\dagger$.

Suppose the components of $\gamma$ with $m\ge u$ are $\psi_a$-multiples.
Subtracting $\psi_a(\gamma')$ with $\gamma'\in F$ does not change the
extension $E(\psi_a^{-1}\gamma)$, so we may assume these components vanish;
then every class $[c\gamma]$ has a representative of pole order $<u$, so by
Fact~\ref{fact:local}(iii),(iv) all upper breaks of $E(\psi_a^{-1}\gamma)/E$
are $<u$, and as $E/F$ is unramified $G_F^u$ acts trivially.  Conversely, if
some component with $m\ge u$ is not a $\psi_a$-multiple, let $m_0$ be the
largest such and remove the larger ones as before.  Then $L_{m_0}$ does not
vanish on $\ker\bar\psi_a^\dagger$, so for some $c$ the class $[c\gamma]$ has
a representative $\ell\pi^{-m_0}+(\text{pole order}<m_0)$ with $\ell$ a unit;
removing the lower terms of order divisible by $p$ only lowers their pole
order, so by Fact~\ref{fact:local}(iii) this character has break $m_0\ge u$.
Applied to all $\gamma\in\Gamma$ this proves the equivalence.  For the last
assertion take $\Gamma=\psi(A)\gamma$: the upper bound $M_F(\gamma)$ holds at
every level, and since $\mathcal P_m$ is free of finite rank, the top
component of $\gamma$ is not divisible by $\lambda^n$ for large $n$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:local}}

The infinite places were treated in Section~\ref{subsec:local-inf}, except
for (iv).  Let $v$ be finite, $K=L_v$, and let $c$, $d$ be as in (ii).
Choose $z$ with $v(z)=c$ and $z^N\in K$ for some $N$ prime to $p$ (the
denominator of $c$ divides some $q^i-1$), and put $K'=K(z)$, a tame
extension of $K$, so that $\phi'=z^{-1}\phi z$ satisfies the hypothesis
of Fact~\ref{fact:unif-fin} over $K'$ with this $d$; let $\psi$, $\Lambda$ be
as there, and $F/K'$ the finite Galois extension through which $G_{K'}$ acts
on $\Lambda$.  The torsion of $\phi$ is $z$ times that of $\phi'$, so over
$K'$ the representations agree up to this equivariant identification.

\emph{The break.}  Let $\lambda\ne\fp_v$.  By \eqref{eq:tate-lattice},
$V_\lambda(\psi)$ is unramified and $G_F$ acts on $V_\lambda(\phi')$ through
the Kummer extensions of an $A$-basis $\gamma_1,\dots,\gamma_{r-d}$ of
$\Lambda$ over $F(\psi[\lambda^\infty])$.  By Lemma~\ref{lem:kummer-exact} and
Fact~\ref{fact:local}(iv), the largest upper break of the field cut out over
$F$ is $M=\max_iM_F(\gamma_i)$ ($M=0$ if $d=r$).
The field cut out by $V_\lambda(\phi')$ over $K'$ contains $F$, since an
element acting trivially on $V_\lambda(\phi')$ acts trivially on its
quotient $\Lambda\otimes_AK_\lambda\supseteq\Lambda$.  By
Lemma~\ref{lem:herbrand}(iii), the largest upper break of $V_\lambda(\phi)$
over $K'$ is
\begin{equation}\label{eq:beta-formula}
  \beta_{K'}=\max\{b(F/K'),\varphi_{F/K'}(M)\},
\end{equation}
which does not depend on $\lambda$.  For $u>0$, $G_K^u=G_{K'}^{e'u}$ with
$e'=e(K'/K)$, since $K'/K$ is tame; so $\beta_v(\phi)=\beta_{K'}/e'$ does not
depend on $\lambda$ either.

\emph{The fixed spaces.}  Let $u>0$ and $H=G_{K'}^u$, and let $E\subseteq F$
be the fixed field of the image of $H$ in $\Gal(F/K')$.  Then $E/K'$ is
Galois and $H=G_E^{u_E}$ with $u_E=\psi_{E/K'}(u)$, by
Fact~\ref{fact:local}(ii).  Since $H$ acts trivially on $V_\lambda(\psi)$,
$\dim V_\lambda(\phi)^H=d+\dim X$, where $X\subseteq\Lambda^H\otimes K_\lambda$
is the space of elements admitting an $H$-invariant lift.
The module $\Lambda^H$ lies in $E$; it is a free $A$-module of finite rank
(for the action through $\psi$).  We show that $X=(\ker\mathrm{pp})\otimes_AK_\lambda$,
where $\mathrm{pp}\colon\Lambda^H\to\mathcal P'$ takes the components in $\mathcal
P_m$, $m\ge u_E$, for the principal-part decomposition of $E$
(Lemma~\ref{lem:pp} over $E$), and
$\mathcal P'=\bigoplus_{u_E\le m\le M_0}\mathcal P_m$ with $M_0$ the largest
$M_E(\gamma)$ over an $A$-basis $\gamma$ of $\Lambda^H$
($M_0=0$ if $\Lambda^H=0$); by the
subadditivity and the $\psi_a$-invariance of $M_E$, $\mathrm{pp}$ takes values in
$\mathcal P'$, and $\mathrm{pp}$ is $A$-linear.  The module $\mathcal P'$ is free of
finite rank.  Write $T_\lambda(\cdot)=\varprojlim(\cdot)[\lambda^n]$.  The
sequences of Fact~\ref{fact:unif-fin} are exact sequences of finite groups,
so $0\to T_\lambda(\psi)\to T_\lambda(\phi')\to\Lambda\otimes_AA_\lambda\to0$ is
exact and $G_{K'}$-equivariant, and $H$ acts trivially on $T_\lambda(\psi)$
and on $\Lambda^H$.  For $x\in\Lambda^H\otimes_AA_\lambda$ choose a lift
$\tilde x\in T_\lambda(\phi')$ and put $\partial_x(\sigma)=\sigma\tilde x-\tilde
x\in T_\lambda(\psi)$ for $\sigma\in H$.  This does not depend on $\tilde x$,
$\partial_x$ is a homomorphism, $x\mapsto\partial_x$ is $A_\lambda$-linear, and
$x$ has an $H$-invariant lift in $V_\lambda(\phi')$ if and only if
$\partial_x=0$ (two lifts differ by an element of $V_\lambda(\psi)$, which $H$
fixes).

Let $\gamma\in\Lambda^H$ and choose $y_k$ with $\psi_{\lambda^k}(y_k)=\gamma$
and $\psi_\lambda(y_{k+1})=y_k$; then $([y_k])_k\in T_\lambda(\phi')$ lifts
$\gamma$, and the image of $\partial_\gamma(\sigma)$ in
$T_\lambda(\psi)/\lambda^n\cong\psi[\lambda^n]$ is $\sigma y_n-y_n$.  Since $H$
fixes $\psi[\lambda^n]$ and $\psi_{\lambda^n}^{-1}(\psi_a\gamma)=\psi_a(y_n)+
\psi[\lambda^n]$, Lemma~\ref{lem:kummer-exact} over $E$ with
$\Gamma=\psi(A)\gamma$ and $u_E$ in place of $u$ gives:
$\partial_\gamma\equiv0\pmod{\lambda^n}$ if and only if
$\mathrm{pp}(\gamma)\in\psi_{\lambda^n}(\mathcal P')$; here we use that $\psi_{\lambda^n}$
preserves each $\mathcal P_m$, and that the condition for $\gamma$ implies it
for every $\psi_a\gamma$.  For $x\in\Lambda^H\otimes_AA_\lambda$ and $n\ge1$
choose $\gamma\in\Lambda^H$ with $x-\gamma\in\lambda^n(\Lambda^H\otimes
A_\lambda)$; then $\partial_x-\partial_\gamma=\partial_{x-\gamma}$ has values in
$\lambda^nT_\lambda(\psi)$, and since $\mathcal P'\cap\lambda^n(\mathcal
P'\otimes_AA_\lambda)=\psi_{\lambda^n}(\mathcal P')$, we get
$\partial_x\equiv0\pmod{\lambda^n}$ if and only if $(\mathrm{pp}\otimes
A_\lambda)(x)\in\lambda^n(\mathcal P'\otimes_AA_\lambda)$.  Both
$T_\lambda(\psi)$ and $\mathcal P'\otimes_AA_\lambda$ are $\lambda$-adically
separated, so $\partial_x=0$ if and only if $(\mathrm{pp}\otimes A_\lambda)(x)=0$.  By
flatness, $X\cap(\Lambda^H\otimes_AA_\lambda)=(\ker\mathrm{pp})\otimes_AA_\lambda$, so
$X=(\ker\mathrm{pp})\otimes_AK_\lambda$, and $\dim X=\mathrm{rk}_A\ker\mathrm{pp}$ does not
depend on $\lambda$.  Only finitely many $E$ occur and the principal parts of a basis
have finite support, so $u\mapsto\dim V_\lambda^{I^u}$ is a step function
with finitely many jumps, and $n_v$ is finite.  Passing from $K'$ to $K$
rescales $u$ by $e'$.  This proves (i).

\emph{The inertia term.}  Every nonzero $\gamma\in\Lambda$ has a pole, so the
principal-part map $\Lambda\to F/\cO_F$ is injective and stays injective
after $\otimes A_\lambda$.
The argument just given, with $E=F$ and $H=G_F^u$ for some $0<u\le1$ (so
$\Lambda^H=\Lambda$, and $\mathrm{pp}$ is the full principal-part map, injective),
shows that no nonzero element of $\Lambda\otimes K_\lambda$ admits a lift
invariant under $G_F^u\subseteq I_{K'}$, so
$V_\lambda(\phi')^{I_{K'}}=V_\lambda(\psi)$, of dimension $d$.  If
$c\in\mathbb Z$ we may take $z\in K$ and $K'=K$, so the codimension is
$r-d$.
If $c\notin\mathbb Z$: for $\sigma\in G_K$, $\sigma(z)/z$ is an $N$-th root
of unity, since $z^N\in K$; and $z$ does not lie in the maximal unramified
extension of $K$, whose value group is $\mathbb Z$, so some $\sigma\in I_K$
satisfies $\sigma(z)=\zeta z$ with $\zeta\ne1$ a root of unity of order
prime to $p$.
A vector of $V_\lambda(\phi)$ fixed by $I_K$ lies in
$zV_\lambda(\psi)$; scaling it to be primitive and reducing modulo $\lambda$
gives $0\ne x=zx'\in\phi[\lambda]$ with $x'\in\psi[\lambda]$ a unit and
$\sigma x=x$.  Then $\sigma(x')=\zeta^{-1}x'$, while inertia acts trivially
on the residue of the unit $x'$; so $\bar\zeta=1$, a contradiction.  Hence
the codimension is $r$.  This proves (ii); and at good places $V_\lambda$ is
unramified, so $\beta_v=0$.

\emph{The level $a$.}  Over $F$, $\phi'[a]\cong\psi_a^{-1}(\Lambda)/\Lambda$, so
$F(\phi'[a])$ is the compositum of the fields
$F(\psi[a],\psi_a^{-1}\gamma_i)$.  If $d<r$, Proposition~\ref{prop:kummer-bound}
and $\Pp d+\Qq\le\Pp(d+1)\le\Pp r$ give
$b(F(\phi'[a])/F)\le M+\Pp r\,v_F(a(t))$; if $d=r$ then $F=K'$, $M=0$, and
the same bound follows from Lemma~\ref{lem:goodplace}(ii) and
Lemma~\ref{lem:herbrand}(i).  By Lemma~\ref{lem:herbrand}(iii),(ii) with
$v_F=e(F/K')v_{K'}$ and \eqref{eq:beta-formula},
\[
  b(K'(\phi[a])/K')\le\max\{b(F/K'),\varphi_{F/K'}(M)\}+\Pp r\,v_{K'}(a(t))
  =\beta_{K'}+\Pp r\,v_{K'}(a(t)).
\]
Dividing by $e'$ gives (iii).

\emph{(iv).}  If $M/L$ is Galois, $w_v(M/L)=w(M_w/L_v)$ for any $w\mid v$, and
Lemma~\ref{lem:herbrand}(i) gives $w_v\le b_v$.  Finally
$n_v\ge(r-\dim V^{I_v})+\int_0^{\beta_v}1\,du$, since the integrand is at
least $1$ while $I_v^u$ acts nontrivially; at finite places of bad reduction
the first term is at least $1$ by (ii).  \qed

\section{The Szpiro-type inequality}
\label{sec:szpiro}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Let $S$ consist of the infinite places and the finite places of bad
reduction, $R=S\cup\{v:v(t)>0\}$ and $M=L(\phi[T^2])$.  For $v\in R$,
Theorem~\ref{thm:local}(iv),(iii) with $a=T^2$ give $w_v(M/L)\le
\beta_v(\phi)+2\Pp r\,v(t)$ if $v$ is finite and $w_v(M/L)\le\beta_v(\phi)$ if
$v$ is infinite.  Since $\frac1D\sum_{v\ \text{finite}}\deg v\,v(t)=h(1/t)=1$,
\[
  W_R(M/L)\le\cW(\phi)+2\Pp r,\qquad
  \sigma_R\le\cR(\phi)+\sigma_\infty+\sigma_0 .
\]
Substituting into \eqref{eq:global-R} gives the first inequality, because
$\cR+\cW=\deg\fst/D$; the second follows from $\sigma_\infty,\sigma_0\le1$.
For rank two multiply by $q^2-1$, using Lemma~\ref{lem:hmod-j} and
$(q^2-1)\Qq=q(q+1)$.  The statement for $\fArt$ follows from
$\fst\le\fArt$.
\end{proof}

Keeping the wild term at the infinite places separate gives a version with
the finite conductor and a marking at infinity.

\begin{corollary}\label{cor:infmark}
For $\phi$ of rank $r\ge2$ over $L$, with $S_\infty$ the set of infinite
places,
\[
  \hmod(\phi)\le\Qq\Bigl[1+s\Bigl(\kappa_L+2+\frac{\deg\fst^{\rm fin}(\phi)}D
  +W_{S_\infty}(L(\phi[T^2])/L)+2\Pp r\Bigr)\Bigr].
\]
\end{corollary}

\begin{proof}
As above, but bound $w_v(M/L)$ by Theorem~\ref{thm:local} only at the finite
places of $R$.
\end{proof}

\begin{remark}\label{rem:field-term}
No bound of the form $\hmod(\phi)\le C\,(\kappa_L+\sigma_\infty+\sigma_0
+\deg\fst(\phi)/D)$ can hold, even in genus zero; so the constant terms of
Theorem~\ref{thm:A} cannot be dropped.  Let $L=\Fq(u)$ and $t=u^D$, with $D$ a positive multiple of $q^2-1$,
and let $\phi_T=tX+u^nX^q+X^{q^2}$ with $0<n\le qD/(q+1)$.  At the finite
places the coefficients are integral and the leading coefficient is $1$.  At
the infinite place, conjugation by $u^{D/(q^2-1)}$ gives
$tX+u^{n+D/(q+1)}X^q+u^DX^{q^2}$, and after division by $t$ the equations
$\phi_T(x)=y$ with $y$ integral have unit linear and leading coefficients and
integral middle coefficient; so every $T$-power division point is integral
and unramified there.  Hence $\fst(\phi)=0$, while $j(\phi)=u^{n(q+1)}$ is not
constant.  Here $\kappa_L=-2/D$ and $\sigma_\infty=\sigma_0=1/D$, since $L$
has genus zero and constant field $\Fq$ and the only places with $v(t)<0$
and with $v(t)>0$ are $u=\infty$ and $u=0$, both of degree one; so
$\kappa_L+\sigma_\infty+\sigma_0=0$, while, by Lemma~\ref{lem:hmod-j} and
$h(u)=h(t)/D=1/D$, $\hmod(\phi)=n(q+1)h(u)/(q^2-1)=n/(D(q-1))>0$.
\end{remark}

\subsection{Taguchi's height}
\label{subsec:taguchi}

Taguchi defined a height of Drinfeld modules from integral models at the
finite places and the covolumes of the period lattices at the infinite places
\cite{Tag93}.
We use the following stable normalization, and we do not compare it with
the other normalizations in the literature.  At an infinite place $v$ put
$e_v=-v(t)$, normalize the absolute value by $|x|_v=q^{-v(x)/e_v}$ (so
$|t|_v=q$), let $\Lambda_v$ be the period lattice of
Fact~\ref{fact:unif-inf} and $\lambda_{v,1},\dots,\lambda_{v,r}$ a basis
realizing its successive minima, and put
$D(\Lambda_v)=\prod_i|\lambda_{v,i}|_v$.  Define
\begin{equation}\label{eq:taguchi}
  h_{\rm Tag}^{\rm st}(\phi)=\frac1D\Bigl(\sum_{v\ \text{finite}}\deg v\,
  \max_i\frac{-v(a_i)}{q^i-1}-\sum_{v(t)<0}\frac{e_v\deg v}{r}\,
  \log_qD(\Lambda_v)\Bigr).
\end{equation}

\begin{lemma}\label{lem:taguchi}
$h_{\rm Tag}^{\rm st}(\phi)\le H_0(\phi)-1\le\hmod(\phi)$.  Consequently
Theorems~\ref{thm:A}, \ref{thm:global} and~\ref{thm:D} and
Corollary~\ref{cor:infmark} also bound $h_{\rm Tag}^{\rm st}(\phi)$.
\end{lemma}

\begin{proof}
At a finite place the local term equals $c_v(\phi)$, as $b_v^0=0$.  Let $v$
be infinite and $R_v=\min_{0\ne\lambda\in\Lambda_v}|\lambda|_v$.
The exponential has the product expansion
$e(X)=X\prod_{0\ne\lambda\in\Lambda_v}(1-X/\lambda)$.  Indeed, by
\cite[\S3, Prop.~3.1 and step~1) of its proof]{Dri74}, $\phi$ is isomorphic
to the module $\phi^\Gamma$ attached to a lattice $\Gamma$, whose exponential
is $e_\Gamma(X)=X\prod_{0\ne\gamma\in\Gamma}(1-X/\gamma)$, that is,
$e_\Gamma(aX)=\phi^\Gamma_a(e_\Gamma(X))$ for $a\in A$; if
$\phi_a(cX)=c\,\phi^\Gamma_a(X)$, then $X\mapsto c\,e_\Gamma(c^{-1}X)=
X\prod_{0\ne\gamma\in c\Gamma}(1-X/\gamma)$ has linear term $X$ and satisfies
the functional equation of $e$, so it equals $e$ (an $\Fq$-linear series
$X+\sum_{n\ge1}e_nX^{q^n}$ with $e(tX)=\phi_T(e(X))$
is unique over any field containing its coefficients, since comparing the
coefficients of $X^{q^n}$ gives
$(t^{q^n}-t)e_n=\sum_{i=1}^{\min(n,r)}a_ie_{n-i}^{q^i}$ with $e_0=1$, and
$t^{q^n}\ne t$ for $n\ge1$ as $t$ is transcendental over $\Fq$), and its zero set
$c\Gamma$ is $\Lambda_v$.
The product expansion shows that $e$ maps the open disk of radius $R_v$
bijectively and isometrically onto itself (for $|y|_v<R_v$ the Newton
polygon of $e(X)-y$ has exactly one root of absolute value $<R_v$, of
absolute value $|y|_v$).
A shortest period divided by $t$ gives a nonzero $T$-torsion point of
absolute value $R_v/q$; a nonzero torsion point $e(x)$ with $|x|_v<R_v/q$
would give the period $tx$ with $0<|tx|_v<R_v$.  So $R_v/q$ is the smallest
absolute value of a nonzero root of $\phi_T(X)/X$, which by
Fact~\ref{fact:np} is $\min_i(q/|a_i|_v)^{1/(q^i-1)}$; in logarithms,
$-\log_qR_v=c_v(\phi)/e_v-1$, since $b_v^0=e_v$.  Every successive minimum is
at least $R_v$, so $-\frac{e_v}{r}\log_qD(\Lambda_v)\le c_v(\phi)-e_v$.  Sum
over the infinite places and use $\frac1D\sum_{v(t)<0}e_v\deg v=h(t)=1$.
\end{proof}

\section{The converse inequality and the role of the infinite places}
\label{sec:reverse}

\begin{lemma}\label{lem:reverse-local}
Let $v$ be a place of $L$ and put
$\varepsilon_v=v(a_r)+(q^r-1)\max_i\frac{-v(a_i)}{q^i-1}\ge0$.  Then
\[
  \beta_v(\phi)\le\Pp\,\frac{r(q^r-1)q^{2-r}}{(q-1)^2}\,\varepsilon_v
  =\frac{C_{q,r}}{q^r-1}\,\varepsilon_v .
\]
\end{lemma}

\begin{proof}
Let $\ell=T$ if $v(t)\le0$ and $\ell=T-1$ if $v(t)>0$; then $\ell$ is an
allowed prime at $v$, and the linear coefficient $a$ of $\phi_\ell$ (which is
$t$ or $t-1$) satisfies $v(a)=-b$ with $b=\max(0,-v(t))=b_v^0$.  The other
coefficients of $\phi_\ell$ are those of $\phi_T$.  Over a tame extension
choose $z$ with $v(z)=c_v(\phi)$ and conjugate: then all coefficients of
$f=z^{-1}\phi_\ell z$ have valuation $\ge-b$, some nonlinear one has valuation
$-b$, and the leading coefficient has valuation $\varepsilon^0-b$ where
$\varepsilon^0=v(a_r)+(q^r-1)c_v(\phi)+b$.  We have $0\le\varepsilon^0\le\varepsilon_v$,
since $(q^r-1)c_v(\phi)\le(q^r-1)\max_i(-v(a_i))/(q^i-1)-b$.

If $-v(x)=h>B:=\varepsilon^0/(q^{r-1}(q-1))$, the leading term of $f(x)$ has
strictly smaller valuation than all others, so every root of $f$ has pole
order at most $B$.  Choose a basis $x^{(1)}_1,\dots,x^{(r)}_1$ of $\phi[\ell]$
in these coordinates and compatible chains $f(x^{(k)}_i)=x^{(k)}_{i-1}$.  If
$-v(x_{i-1})\le h_{i-1}$ with $h_{i-1}\ge0$, then by Fact~\ref{fact:np}
applied to $f(X)-x_{i-1}$ (a nonlinear coefficient of valuation $-b$ gives a
term of valuation at most $-b-q\rho$ on the disk of radius $q^\rho$, with
$\rho=(h_{i-1}-b)_+/q$) we may choose $x_i$ with pole order
$h_i\le(h_{i-1}-b)_+/q$; so $h_i\le Bq^{1-i}$ (with $x_0=0$, $h_0=0$, and
$h_1\le B$).  Multiplying $f(X)-x_{i-1}$ by a scalar of valuation
$\max(b,h_{i-1})$ makes it integral; its derivative at an integral root
has valuation $(h_{i-1}-b)_+$, and at a nonintegral root the reciprocal
polynomial gives $(h_{i-1}-b)_++(q^r-2)h_i$; by Gauss's lemma these bound the
increment of the normalized different.  The $i$-th members of the $r$ chains
generate the $\ell^i$-division field, so for every level the normalized
different over the tame base is at most
\[
  r\sum_{i\ge1}\bigl((h_{i-1}-b)_++(q^r-2)h_i\bigr)\le r(q^r-1)\sum_{i\ge1}h_i
  \le r(q^r-1)B\,\Qq=\frac{r(q^r-1)q^{2-r}}{(q-1)^2}\,\varepsilon^0 .
\]
The tame base change does not increase the wild part (the tame part of the
different contributes $e-1$ only), so the same bound holds for
$w(L_v(\phi[\ell^n])/L_v)$, and Lemma~\ref{lem:herbrand}(i) and
Theorem~\ref{thm:local}(i) give the claim, taking the supremum over $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
(a) Sum Lemma~\ref{lem:reverse-local} over $v$, using
$\frac1D\sum_v\deg v\,\varepsilon_v=(q^r-1)\hmod(\phi)$ (product formula for
$a_r$).  Since $n_v\le r(1+\beta_v)$ at the finite places of bad reduction and
the infinite places, and $n_v=0$ at the other finite places, we also get
\begin{equation}\label{eq:fArt-bound}
  \frac{\deg\fArt(\phi)}D\le r\bigl(\sigma_\infty+\cR(\phi)+C_{q,r}\hmod(\phi)\bigr).
\end{equation}
\end{proof}

\begin{proof}[Proof of Claim~C$'$]
(b) The coefficients of $\phi^{(n)}_T$ are polynomials in $t$ and the leading
one is $1$, so the reduction is good at every finite place; by
Lemma~\ref{lem:hmod-j}, $\hmod=h(t^{n(q+1)})/(q^2-1)=n/(q-1)$.

(c) At a finite place other than $t=0$ the leading coefficient $t$ is a
unit.  At $t=0$ the module has $g=t^n+1$ a unit and $\Delta=t$ of valuation
$1$, so the reduction is bad, of rank one, and $\varepsilon_0=1$; by
Lemma~\ref{lem:reverse-local}, $\deg\fst^{\rm fin}(\psi^{(n)})\le
1+C_{q,2}/(q^2-1)$.  The invariant $j=(t^n+1)^{q+1}/t$ has height $n(q+1)$,
as $n\ge1$: its numerator and denominator are coprime polynomials of degrees
$n(q+1)$ and $1$.
Claim~\ref{lem:noCM} below at $t=0$ gives $\End_{\kbar}(\psi^{(n)})=A$.
\end{proof}

\begin{claim}\label{lem:noCM}
Let $\phi$ have rank two, and suppose that at some finite place $v$ there is
a model with $g$ a unit and $v(\Delta)>0$.  Then $\End_{\kbar}(\phi)=A$.
\end{claim}

\begin{proof}
Work over the completion of an algebraic closure of $L_v$, with Gauss norms
$\|\cdot\|$ of additive polynomials.  Let $E\ne0$ commute with $\phi_T$ and
put $R=\|E\|$.  If $R>1$, then $\|E\circ\phi_T\|\le R$, while
$\|\phi_T\circ E\|\ge R^q$: the terms $gE(X)^q$ and $\Delta E(X)^{q^2}$ have
norms $R^q$ and $|\Delta|R^{q^2}$, and when these are equal the reductions of
the two scaled terms have different degrees and cannot cancel.  If $R<1$,
write $E=cE_0$ with $|c|=R$ and $\|E_0\|=1$; then
$E_0\circ\phi_T=tE_0+gc^{q-1}E_0^{(q)}\circ X^q+\Delta c^{q^2-1}E_0^{(q^2)}
\circ X^{q^2}$ reduces to $\bar E_0\circ\bar\phi_T=\bar t\bar E_0$, impossible
by degree since $\bar\phi_T=\bar t+\bar g\tau$ has degree $q$.  So every
nonzero endomorphism, and every difference of two, has norm one, and
reduction is injective on $\End(\phi)$.  After a scalar conjugation over the
residue field the reduction is $\bar t+\tau$, whose centralizer is
$\Fq[\bar t+\tau]$: the leading coefficient $e_n$ of a commuting polynomial
satisfies $e_n=e_n^q$, and one subtracts $e_n(\bar t+\tau)^n$.  This
centralizer is the image of $A$.
\end{proof}

\begin{remark}\label{rem:taguchi}
Let $C$ be the Carlitz module of $\Fq[u]$, $C_u=uX+X^q$, let $f\in\Fq[u]$ be
irreducible of degree $r\ge2$, regard $k$ as a subfield of $\Fq(u)$ through
$t=f(u)$, and let $L=\Fq(u)(C[f])$ be the Carlitz field of $f$.  In the
extended version \cite[Ch.~I, Example~2.2, Proposition~3.1 and
Corollary~3.2, pp.~8--11]{TagTh} of \cite{Tag92}, Taguchi constructs from
$C_f$ pairwise non-isomorphic modules $\eta^{(n)}$ of rank $r$ over $L$ with
good reduction at every finite place and $L$-rational $T$-torsion, and
states, deducing it from a finiteness theorem for Galois representations,
that each infinite place $w$ admits only finitely many fields
$L_w(\Lambda_w(\eta^{(n)}))$ generated by the period lattices.  In \cite{Tag99}---according to its zbMATH Open review (Zbl~0923.11089)---Taguchi
withdrew \cite[Proposition~3.1]{Tag92} at the same step and left the validity
of Example~2.2(ii) open, while reproving the finiteness of an isogeny class.  By
Section~\ref{subsec:local-inf} and Theorem~\ref{thm:local}(ii) the
finiteness statement would bound $\deg\fst(\eta^{(n)})$, which
Theorem~\ref{thm:B} excludes for pairwise non-isomorphic modules over $L$.
The finiteness statement does not hold.  For
$q=2$, $r=2$, $f=u^2+u+1$ one has $\eta^{(n)}\cong\xi^{(n)}$ over $L$, where
$\xi^{(n)}_T=tX+tX^2+t^{1-2^n}X^4$ and $h(j(\xi^{(n)}))=2^n+2$; the infinite
place of $\mathbb{F}_2(u)$ splits completely in $L$, and for a nonzero
$x\in\xi^{(n)}[T]$ of valuation $-2^n$ in $L_w=\mathbb{F}_2((1/u))$ the field
$L_w(\xi^{(n)}[T^2])$ contains the Artin--Schreier extension
$Y^2+Y=x^3/t^{2^n+1}$, whose break is $2^n-3$ for $n\ge3$ (writing
$x=\mu^{2^n}$ with $\mu^3+t\mu+t=0$, one has $x^3/t^{2^n+1}=(1+x)/t$, whose
pole order becomes $2^n-3$ after Artin--Schreier reduction).  Hence
$\beta_w(\eta^{(n)})\ge2^n-3$ for $n\ge3$ at each infinite place $w$.  (For
$n$ even,
$\xi^{(n)}$ is isomorphic over $k$ to the module of Claim~C$'$(b) with
exponent $(2^n+2)/3$, which has good reduction at every finite place.)  The
proof of \cite[Ch.~I, Proposition~3.1]{TagTh} bounds the field cut out by the
algebra generated by the image of Galois modulo $\lambda$ through the
$\lambda$-division field; in characteristic $p$ this does not bound its wild
ramification.  Corollary~3.2(i) of \cite[Ch.~I]{TagTh} fails for the
$\xi^{(n)}$ as well: with the Tate conjecture \cite{Tag95,Tag96} (see
\cite[Theorem~1.1]{CL13}) it would place
infinitely many of them, whose $j$-invariants have distinct heights, in one
isogeny class over $L$, whereas an isogeny class contains only finitely many
isomorphism classes over $\overline{L}$ \cite{Tag99},
\cite[Corollary~3.4]{BPR21}.
\end{remark}

\section{Shafarevich finiteness}
\label{sec:shaf}

\begin{theorem}\label{thm:shaf}
Fix $L$, $r\ge2$, a finite set $S$ of places of $L$ containing the infinite
places, and $H\ge0$.  Put $w=q^r-1$ and $N_i=\lfloor Dw(q^i-1)H\rfloor$.  The
number of $L$-isomorphism classes of rank-$r$ modules over $L$ with good
reduction outside $S$ and $\hmod(\phi)\le H$ is at most
\[
  w^{|S|+2g_L+r}\prod_{i=1}^{r-1}(N_i+1)^{|S|}\,q^{N_i+c_L}.
\]
\end{theorem}

\begin{proof}
The quantities $J_i=a_i^w/a_r^{q^i-1}$ ($1\le i<r$) do not change under
conjugation.  At a place of good reduction they are computed in a good model,
so they are integral outside $S$.  With $c_v=\max_i(-v(a_i))/(q^i-1)$ we have
$-v(a_i)\le(q^i-1)c_v$ and $wc_v+v(a_r)\ge0$, so
$\max(0,-v(J_i))\le(q^i-1)(wc_v+v(a_r))$; summing,
$h(J_i)\le w(q^i-1)\hmod(\phi)$.  Hence the pole divisor of $J_i$ is supported
on $S$ and has degree at most $N_i$: there are at most $(N_i+1)^{|S|}$ such
divisors $P$, and for each, $\cL(P)$ has at most $q^{\deg P+c_L}$ elements
by Riemann's inequality.

At a place of good reduction $v(a_r)\equiv0\pmod w$, since a good model is
obtained by conjugation.  So the class of $a_r$ lies in the group of
$\delta\in L^\times/L^{\times w}$ with $v(\delta)\equiv0\pmod w$ outside $S$.
This group has at most $w^{|S|+2g_L+1}$ elements: the valuations modulo $w$
at $S$ give $w^{|S|}$ possibilities; if all valuations of $\delta$ are
divisible by $w$, then $\divv\delta=wP$ with $[P]$ in the $w$-torsion of the
degree-zero class group of $L$.
This group embeds, by extension of
divisors, in the
group of degree-zero divisor classes of
$L\overline{\mathbb{F}}_L=L\otimes_{\mathbb{F}_L}\overline{\mathbb{F}}_L$.
This tensor product is a field: a monic factor over $L$ of the minimal
polynomial over $\mathbb{F}_L$ of an element of $\overline{\mathbb{F}}_L$ has
coefficients algebraic over $\mathbb{F}_L$, hence in $\mathbb{F}_L$, which is
algebraically closed in $L$.  Let $X$ be the normal projective curve with
function field $L$, smooth over the perfect field $\mathbb{F}_L$
\cite[Tags~0BY1 and~0B8X]{Stacks}, with $H^0(X,\mathcal{O}_X)=\mathbb{F}_L$.
Its base change $X_{\overline{\mathbb{F}}_L}$ is a smooth projective curve
over $\overline{\mathbb{F}}_L$ with function field $L\overline{\mathbb{F}}_L$
(it is smooth, and connected as $H^0=\overline{\mathbb{F}}_L$ below, hence
integral; its generic fibre is
$\operatorname{Spec}(L\otimes_{\mathbb{F}_L}\overline{\mathbb{F}}_L)$),
and by flat base change \cite[Tag~02KH]{Stacks} it has
$H^0=\overline{\mathbb{F}}_L$ and genus
$\dim_{\overline{\mathbb{F}}_L}H^1(X_{\overline{\mathbb{F}}_L},\mathcal{O})
=\dim_{\mathbb{F}_L}H^1(X,\mathcal{O}_X)=g_L$ (see also \cite[Prop.~8.9]{Ros02}).
So that group is $J(\overline{\mathbb{F}}_L)$ for
the Jacobian $J$ of $X_{\overline{\mathbb{F}}_L}$, of dimension $g_L$
\cite[III, Thm.~1.2 and Remark~1.4(e), p.~86]{Mil08}.  Extension of divisors preserves degrees over
the constant fields: let $v$ be a place of $L$ whose residue field
$\mathbb{F}_v$ has degree $d$ over $\mathbb{F}_L$, and $\mathbb{F}_{L,n}$ the
extension of $\mathbb{F}_L$ of degree $n$; since $L_v$ contains $\mathbb{F}_v$
(Hensel's lemma) and $\mathbb{F}_v\otimes_{\mathbb{F}_L}\mathbb{F}_{L,n}$ is a
product of $\gcd(d,n)$ fields of degree $\mathrm{lcm}(d,n)$ over
$\mathbb{F}_L$, the algebra
$L_v\otimes_LL\mathbb{F}_{L,n}=L_v\otimes_{\mathbb{F}_L}\mathbb{F}_{L,n}$ (as
$\mathbb{F}_L$ is algebraically closed in $L$) is a product of $\gcd(d,n)$
unramified extensions of $L_v$, so $v$ splits in $L\mathbb{F}_{L,n}$ into
$\gcd(d,n)$ places of degree $d/\gcd(d,n)$ over $\mathbb{F}_{L,n}$, and hence
in $L\overline{\mathbb{F}}_L$ (take $d\mid n$, and note that by the case $d=1$
a place of degree one stays one place of degree one in every further constant
field extension) into $d$ places of degree one.
Extension of divisors is also injective on classes.
Indeed, let a divisor $P_0$ of $L$ become principal, $P_0=\divv f$, over
$L\overline{\mathbb{F}}_L$; then $f$ lies in $L\mathbb{F}'$ for a finite
extension $\mathbb{F}'$ of $\mathbb{F}_L$, of degree $m$, and
$L\mathbb{F}'=L\otimes_{\mathbb{F}_L}\mathbb{F}'$ (as $\mathbb{F}_L$ is
algebraically closed in $L$), so $L\mathbb{F}'/L$ is Galois with cyclic group
$\mathrm{Gal}(\mathbb{F}'/\mathbb{F}_L)$, acting on the second factor and
generated by an element $\sigma$ restricting to the Frobenius
$b\mapsto b^{|\mathbb{F}_L|}$ of $\mathbb{F}'$; and $\mathbb{F}'$ is the
constant field of $L\mathbb{F}'$, since the constant field
$\mathbb{F}''\supseteq\mathbb{F}'$ satisfies
$[\mathbb{F}'':\mathbb{F}_L]=[L\mathbb{F}'':L]\le[L\mathbb{F}':L]
=[\mathbb{F}':\mathbb{F}_L]$ (see also \cite[Props.~8.1 and~8.3]{Ros02}); as
$\divv(\sigma f)=\sigma(P_0)=P_0$, the function $\sigma f/f$ is a constant
$c\in\mathbb{F}'^\times$, whose norm to $\mathbb{F}_L$ is
$\sigma^m(f)/f=1$.  The map $b\mapsto b^{|\mathbb{F}_L|-1}=\sigma(b)/b$
sends $\mathbb{F}'^\times$ into the kernel of the norm (by the same
telescoping product), hence onto it, as both have order
$(|\mathbb{F}'|-1)/(|\mathbb{F}_L|-1)$ in the cyclic group
$\mathbb{F}'^\times$; so $c=\sigma(b)/b$, and $f/b$ is fixed by $\sigma$,
lies in $L$ and has divisor $P_0$.  Hence the $w$-torsion of the degree-zero
class group of $L$ has at most $w^{2g_L}$ elements by Fact~\ref{fact:jac},
as $p\nmid w$; and $\delta$ is determined by $P$ up to a
constant, which modulo $w$-th powers gives at most $w$ possibilities.  Fix a
representative for each class and conjugate so that $a_r$ is that
representative.  Given $a_r$ and the $J_i$, each $a_i$ satisfies
$a_i^w=J_ia_r^{q^i-1}$, so has at most $w$ values.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
If $\deg\fst(\phi)\le B$, the finite places of bad reduction have total
degree at most $B$, so they lie in the finite set $S'$ of places of degree at
most $B$; put $S=S'\cup\{v:v(t)<0\}$.  Theorem~\ref{thm:A} bounds
$\hmod(\phi)$ in terms of $q,r,L,B$, and Theorem~\ref{thm:shaf} applies.  With
$\fArt$ in place of $\fst$ use $\fst\le\fArt$.  For the second formulation,
$\deg\fst(\phi)\le\sum_{v\in S}\deg v+\sum_{v\in S}\beta_v\deg v$ when the
reduction is good outside $S$, since $\beta_v=0$ at finite places of good
reduction (Theorem~\ref{thm:local}(ii)).
\end{proof}

By Corollary~\ref{cor:infmark}, one may equally bound the finite conductor and
the wild different of $L(\phi[T^2])$ at the infinite places.
\begin{remark}\label{rem:twist}
The two terms of $\fst$ play different roles, and the radical $\cR(\phi)$ is
needed for $L$-isomorphism classes: there are infinitely many
$L$-isomorphism classes of rank-$r$ modules with the same $\cW$ and the same
height.  For $\delta\in L^\times$ put $\phi^{(\delta)}_T=tX+\delta X^{q^r}$,
and choose $\mu\in L^{\rm sep}$ with $\mu^{q^r-1}=\delta$.  Then
$\phi^{(\delta)}=\mu^{-1}\phi^{(1)}\mu$, so $\hmod(\phi^{(\delta)})=
\hmod(\phi^{(1)})=0$.  At every place $v$ the extension $L_v(\mu)/L_v$ is
tamely ramified, as $p\nmid q^r-1$, so the elements of $I_v^u$ with $u>0$
fix $\mu$ (their image in the Galois group of a tame Galois extension
containing $\mu$ is a $p$-group by Fact~\ref{fact:local}(ii), inside an
inertia group of order prime to $p$); hence $x\mapsto\mu^{-1}x$ is
$I_v^u$-equivariant on torsion, and $\beta_v(\phi^{(\delta)})=
\beta_v(\phi^{(1)})$.  So $\cW(\phi^{(\delta)})=\cW(\phi^{(1)})$, which
involves only the infinite places, as $\phi^{(1)}$ has good reduction at
every finite place.  At a finite place $v$,
$\phi^{(\delta)}$ has good reduction if and only if $(q^r-1)\mid v(\delta)$,
since conjugation by $z\in L^\times$ changes the valuation of the leading
coefficient by $(q^r-1)v(z)$ and keeps the linear coefficient $t$, which is
integral at $v$; so the finite places of bad reduction of
$\phi^{(\delta)}$ form the finite set $\mathrm{Bad}(\delta)$ of finite places with
$(q^r-1)\nmid v(\delta)$, and there $\beta_v=0$.  Let $v_1,v_2,\dots$ be
distinct finite places of $L$ and $\delta_n\in L^\times$ with
$v_n(\delta_n)=1$.  Choose $n_1<n_2<\cdots$ inductively with $v_{n_k}\notin
\mathrm{Bad}(\delta_{n_1})\cup\dots\cup\mathrm{Bad}(\delta_{n_{k-1}})$, which is possible because
this union is finite.  For $j<k$ the module $\phi^{(\delta_{n_k})}$ has bad
reduction at $v_{n_k}$, as $q^r-1\ge3$, while $\phi^{(\delta_{n_j})}$ has
good reduction there.  Good reduction at a place is an invariant of the
$L$-isomorphism class (if $\phi''=y^{-1}\phi y$ with $y\in L^\times$ and
$z^{-1}\phi z$ is a good model, so is
$(y^{-1}z)^{-1}\phi''(y^{-1}z)=z^{-1}\phi z$), so the modules
$\phi^{(\delta_{n_k})}$ are pairwise non-isomorphic over $L$, while
$\cW(\phi^{(\delta_{n_k})})$ and $\hmod(\phi^{(\delta_{n_k})})$ do not
depend on $k$.
\end{remark}

\section{Torsion markings}
\label{sec:markings}

\begin{lemma}\label{lem:twounit}
Let $F$ be a finite extension of $k$, $z\in F$ with $dz\ne0$, and $R$ a
finite set of places such that $z-c$ is a unit outside $R$ for every
$c\in\Fq$.  Then $(q-1)h(z)\le\kappa_F+\sigma_R$.
\end{lemma}

\begin{proof}
Let $\omega=dz/(z^q-z)=dz/\prod_{c\in\Fq}(z-c)$.  Outside $R$, $\omega$ is
regular.  At a pole of $z$ of order $m$, $\ord\omega\ge-m-1+qm$.  At a zero
of $z-c$, which is a unit for the other $c'$, $\ord\omega\ge-1$; elsewhere
$\ord\omega\ge0$.  Summing,
$c_F(2g_F-2)\ge(q-1)\sum_{\text{poles}}m\deg v-\sum_{v\in R}\deg v$.
\end{proof}

\begin{theorem}\label{thm:point}
Let $\phi$ have rank $r\ge2$ and good reduction outside $S$, a finite set
containing the infinite places, and let $x\in L^{\rm sep}$ have exact order
$a$, with $a\in A$ monic of degree $n\ge r+1$.  Then
\[
  \hmod(\phi)\le K_{q,r}\,s\,\bigl(\kappa_L+\sigma_S+W_S(L(x)/L)+2n\bigr),
  \qquad K_{q,r}=\frac{2(rq^r+r+1)}{(q-1)^2}.
\]
\end{theorem}

\begin{proof}
Conjugate by $x$, so that $f=x^{-1}\phi_Tx$ preserves the $n$-dimensional
$\Fq$-space $V=x^{-1}(Ax)\ni1$.  Let $K=\Fq(V)\subseteq L(x)$.  As in
Lemma~\ref{lem:Kfield}, interpolation on $r+1$ independent elements of $V$
shows that $t$ and the coefficients of $f$ lie in $K$.  Some $z\in V$ has
$dz\ne0$, by Lemma~\ref{lem:kerd}, as $V$ generates $K$ over $\Fq$.  Let $R$ be the set of places of $K$ at which some nonzero element
of $V$ is not a unit, and $H=\kappa_K+\sigma_R$.  For $w\in V$ with $dw\ne0$,
Lemma~\ref{lem:twounit} applies to $w$ (as $w-c\in V$), so $(q-1)h(w)\le H$.
If $0\ne w\in V$ and $dw=0$, then $d(w/z)\ne0$ and $w/z-c=(w-cz)/z$ is a unit
outside $R$, so $h(w)\le h(z)+h(w/z)\le2H/(q-1)$.  In all cases $h(w)\le
2H/(q-1)$.

Choose independent $x_0=1,x_1,\dots,x_r\in V$ and put $z_j=f(x_j)\in V$.  By
Cramer's rule for the system $\sum_{i=0}^ra_ix_j^{q^i}=z_j$ (with $a_0=t$),
the point $(1:t:a_1:\dots:a_r)$ is given by determinants whose entries in the
$j$-th row are $x_j^{q^i}$ and $z_j$; bounding the pole order of each
determinant at each place by the sum of the row maxima gives
$h(1:t:a_1:\dots:a_r)\le\sum_{j=1}^rq^rh(x_j)+\sum_{j=0}^rh(z_j)
\le(rq^r+r+1)\,2H/(q-1)$.  Since $\max_i(-v(a_i))/(q^i-1)\le
\max(0,\max_i(-v(a_i)))/(q-1)$, we get $\hmod(\phi)\le K_{q,r}H$.

Finally let $R_L=S\cup\{v:v(a(t))>0\}$.  At a finite place $v\notin R_L$ of
good reduction all nonzero elements of $\phi[a]$ have the same valuation, so
those of $V$ are units, and $L(x)/L$ is unramified there
(Lemma~\ref{lem:goodplace}(i)).  By Lemma~\ref{lem:logRH} ($H\ge0$),
$H\le s\bigl(\kappa_L+\sigma_{R_L}+W_{R_L}(L(x)/L)\bigr)$.  At $v\notin S$ with
$v(a(t))>0$, $w_v(L(x)/L)\le v(a(t))$ by Lemma~\ref{lem:goodplace}(ii), and
$\frac1D\sum_v\deg v\,\max(0,v(a(t)))=h(a(t))=n$ bounds both
$\sigma_{R_L\setminus S}$ and these terms.
\end{proof}

\begin{corollary}\label{cor:squarefree}
In Theorem~\ref{thm:point}, if $C$ is a cyclic submodule of squarefree order
$a$ of degree $n\ge r+1$, the bound holds with $W_S(L(C)/L)$ in place of
$W_S(L(x)/L)$.
\end{corollary}

\begin{proof}
For a generator $x$ of $C$, $\Gal(L(x)/L(C))$ embeds in
$(A/a)^\times\cong\prod_{\lambda\mid a}(A/\lambda)^\times$, of order prime to
$p$.  So $L(x)/L(C)$ is tamely ramified, and
$W_S(L(x)/L)=W_S(L(C)/L)$ by Lemma~\ref{lem:monotone}.
\end{proof}

For a finite separable $E/L$ let $\cO_E$ denote the set of $L$-embeddings of
$E$ into $L^{\rm sep}$; the decomposition group at a place of $L^{\rm sep}$
above $v$, and its ramification subgroups $I_v^u$, act on $\cO_E$.

\begin{lemma}\label{lem:perm}
$w_v(E/L)=\int_0^\infty\bigl(1-\#(I_v^u\backslash\cO_E)/|\cO_E|\bigr)\,du$.
Equivalently the integrand is the average over $z\in\cO_E$ of
$1-1/|I_v^u z|$.
\end{lemma}

\begin{proof}
The orbits of the decomposition group on $\cO_E$ correspond to the places
$w\mid v$ of $E$, with sizes $e_wf_w$.
For one place, let $N/L_v$ be a local Galois closure of $E_w/L_v$, with group
$G$, let $H=\Gal(N/E_w)$, and for a subgroup $K$ of $G$ put
$c(K)=[G:H]-\#(K\backslash G/H)$.  For $i\ge0$ the group $G_i$ is normal in
$G$ \cite[II, (4.3), Lemma, p.~57]{FV02}, so the stabilizer in $G_i$ of a
coset $xH$ is $x(G_i\cap H)x^{-1}$ and
every $G_i$-orbit on $G/H$ has $|G_i|/|G_i\cap H|$ elements; hence
$|G_i|\,c(G_i)=[G:H]\bigl(|G_i|-|G_i\cap H|\bigr)$.  Hilbert's formula
(in the proof of Fact~\ref{fact:local}(i)) for $N/L_v$ and for $N/E_w$, whose
lower ramification groups are the $G_i\cap H$ (Fact~\ref{fact:local}(ii)),
and the transitivity of the different give
$e(N/E_w)\,d_w=\sum_{i\ge0}\bigl(|G_i|-|G_i\cap H|\bigr)$.  As
$[G:H]=e_wf_w$ and $|G_0|=e(N/E_w)\,e_w$, it follows that
$\sum_{i\ge0}\frac{|G_i|}{|G_0|}c(G_i)=f_wd_w$.  The term $i=0$ is
$c(G_0)=f_w(e_w-1)$, since the orbits of $G_0$ have
$|G_0|/|G_0\cap H|=e_w$ elements; the terms $i\ge1$ are
$\int_0^\infty\frac{|G_x|}{|G_0|}c(G_x)\,dx$, which the substitution
$u=\varphi_{N/L_v}(x)$ of Fact~\ref{fact:local}(i) turns into
$\int_0^\infty c(G^u)\,du$.  Hence
$f_w(d_w-e_w+1)=\int_0^\infty\bigl([G:H]-\#(G^u\backslash G/H)\bigr)du$.
The image of $I_v^u$ in $G$ is $G^u$ \cite[III, (3.5), Definition,
p.~86]{FV02}, so summing over the places $w\mid v$ and dividing by
$[E:L]=\sum_{w\mid v}e_wf_w$ gives the formula, by \eqref{eq:wv}.  (For the
route through Artin conductors see \cite[VI, \S2]{Ser79}.)
\end{proof}

\begin{lemma}\label{lem:trunc}
Let $C_m$ be a cyclic submodule of order $T^m$ with generator $x_m$, let
$n=\lceil m/r\rceil$ and $x_n=\phi_{T^{m-n}}(x_m)$.  At a finite place $v$,
\[
  w_v(L(x_n)/L)\le w_v(L(C_m)/L)+\Pp\,r\,m\,\max(0,v(t)),
\]
and at an infinite place $w_v(L(x_n)/L)\le w_v(L(C_m)/L)$.
\end{lemma}

\begin{proof}
Let $u_0=\Pp rm\max(0,v(t))$ at a finite $v$ and $u_0=0$ at an infinite one.
We first show: every $g\in I_v^u$ with $u>u_0$ satisfies $(g-1)^r=0$ on
$\phi[T^m]$.  At an infinite place, $g$ acts on the lattice $\Lambda$ of
Fact~\ref{fact:unif-inf} through a finite $p$-group (Fact~\ref{fact:local}(ii)),
so $g$ is unipotent on $\Lambda\otimes\mathrm{Frac}(A)$, a vector space over a
field of characteristic $p$, and $(g-1)^r=0$ on $\Lambda$ and on
$\phi[T^m]\cong T^{-m}\Lambda/\Lambda$.  At a finite place, use the notation
of the proof of Theorem~\ref{thm:local}; $g\in G_{K'}$ since $K'/K$ is tame.
By Lemma~\ref{lem:goodplace}(ii) for $\psi$ and Lemma~\ref{lem:herbrand}(i),
$b(K'(\psi[T^m])/K')\le\Pp d\,m\,v_{K'}(t)$, and $G_K^u=G_{K'}^{e(K'/K)u}$ for
$u>0$, so $g$ acts trivially on $\psi[T^m]$.  On $\Lambda/T^m\Lambda$, $g$
acts through a finite $p$-group, so $(g-1)^{r-d}=0$ there as before.  Hence
$(g-1)^{r-d+1}=0$ on $\phi[T^m]$, and $r-d+1\le r$.

If such a $g$ stabilizes $C_m$, it acts on $C_m\cong A/T^m$ by a scalar
$b\in(A/T^m)^\times$, and $(b-1)^r\equiv0\pmod{T^m}$; so $b\equiv1\pmod{T^n}$
and $g$ fixes $x_n$.  The same holds for every Galois conjugate of the pair
$(C_m,x_n)$.  Let $\cP$ be the set of conjugates of this pair; the projections
of $\cP$ to the conjugates of $C_m$ and of $x_n$ are equivariant surjections
of transitive sets, hence have fibres of constant size.  For $u>u_0$ and
$P\in\cP$, the stabilizer in $I_v^u$ of the first entry of $P$ fixes the
second, so the orbit of the second entry is no larger than that of the first.
Averaging $1-1/|I_v^u\cdot(\,\cdot\,)|$ over $\cP$ and using
Lemma~\ref{lem:perm}, the integrand for $L(x_n)$ is at most that for $L(C_m)$
when $u>u_0$, and at most $1$ when $u\le u_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Part (a) is Theorem~\ref{thm:point} and part (b) is
Corollary~\ref{cor:squarefree}.  For (c), replace the given submodule by its
submodule of order $T^{r^2+1}$, which is defined over $E$.  With $m=r^2+1$,
$\lceil m/r\rceil=r+1$, so $x_{r+1}$ in Lemma~\ref{lem:trunc} is a point of
exact order $T^{r+1}$.  By Lemma~\ref{lem:trunc} and Lemma~\ref{lem:monotone},
$W_S(L(x_{r+1})/L)\le W_S(E/L)+\Pp r(r^2+1)\theta_S$; apply
Theorem~\ref{thm:point} with $a=T^{r+1}$.
\end{proof}

The threshold $r^2+1$ in Theorem~\ref{thm:D}(c) comes from the nilpotence
argument; no optimality is asserted.  For fixed $S$ and a fixed type of
marking in Theorem~\ref{thm:D}, Theorem~\ref{thm:local}(iii) and
Theorem~\ref{thm:C}(a) give the reverse bound
$W_S(L(\text{marking})/L)\le C_{q,r}\hmod(\phi)+\Pp r\deg a$, so the wild
cost of any single marking of that type is comparable to the height.

\section{Rational points of order of degree \texorpdfstring{$r$}{r}}
\label{sec:counter}

\begin{theorem}\label{thm:counter}
Theorem~\ref{thm:E} holds.  More precisely, given $q$, $r\ge3$ and a monic
$a\in A$ of degree $r$, there are a finite extension $L$ of $\Fq(b)$, with $b$
transcendental, a separating element $t\in L$ (so $L/\Fq(t)$ is finite
separable), a finite set $S$ of places of $L$ and modules
$\phi^{(n)}$ ($n\ge0$) of rank $r$ over $L$ with characteristic map $T\mapsto
t$, good reduction outside $S$, an $L$-rational point of exact order $a$, and
$\hmod(\phi^{(n)})\to\infty$.
\end{theorem}

\begin{proof}
Let $P(X)=b(X^q-X)^q=bX^{q^2}-bX^q$ and let $\psi$ be the Drinfeld module of
characteristic $T\mapsto0$ with $\psi_T=P$ over $\Fq(b)$.  Write
$a=T^ja'$ with $T\nmid a'$.  The polynomial $\psi_{a'}$ has linear coefficient
$a'(0)\ne0$ and degree $q^{2\deg a'}$, so it is separable, and comparing the
sizes of its kernels at each prime power shows $\psi[a']\cong(A/a')^2$; take
$x'\in\psi[a']$ of exact order $a'$.  The kernel of $P$ is $\Fq$ and $P$ is
surjective on $\overline{\Fq(b)}$, so starting from $1$ and taking successive
preimages gives $x''$ of exact order $T^j$.  Then $x=x'+x''$ has exact order
$a$.  Let $W=\psi(A)x$, an $\Fq$-space of dimension $\deg a=r$ stable under
$P$, and let $L=\Fq(b,W)$, a finite extension of $\Fq(b)$.

The ratios of elements of $W$ are not all constant.  Otherwise $W=xW_0$ with
$W_0$ in the algebraic closure of $\Fq$, and the map $z\mapsto x^{-1}P(xz)=
bx^{q^2-1}z^{q^2}-bx^{q-1}z^q$ would send $W_0$ into the constants;
interpolating at two independent $z_1,z_2\in W_0$ (the matrix
$(z_i^{q^2},z_i^q)$ has determinant the $q$-th power of a Moore determinant,
nonzero by Lemma~\ref{lem:moore-product})
shows that $bx^{q^2-1}$ and $bx^{q-1}$ are constant, hence so are
$x^{q^2-q}$, $x$ and $b$, a contradiction.

Choose a separating transcendental $t\in L$.  Let $B_W(X)=X+\sum_{i=1}^r
c_iX^{q^i}$ be the additive polynomial with derivative $1$ and kernel $W$;
$c_r\ne0$.  For $N=q^n$ let $B_W^{(N)}$ and $P^{(N)}$ be obtained by raising
the coefficients to the $N$-th power, and define
\[
  \phi^{(n)}_T=t\,B_W^{(N)}+P^{(N)} .
\]
Its linear coefficient is $t$, and since $r\ge3$ while $P$ has degree $q^2$,
its degree is $q^r$ with leading coefficient $tc_r^N$; this is the only use
of $r\ge3$.  For $w\in W$, $B_W^{(N)}(w^N)=B_W(w)^N=0$ and
$P^{(N)}(w^N)=P(w)^N$, so $w\mapsto w^N$ is an $\Fq$-linear bijection
$W\to W^{(N)}$ carrying $\psi_T$ to $\phi^{(n)}_T$, hence $\psi_c$ to
$\phi^{(n)}_c$ for all $c\in A$; in particular $x^N\in L$ has exact order $a$
for $\phi^{(n)}$.  Let $S$ consist of the infinite places and the zeros and
poles of $t$, $c_r$, and the poles of $b$ and of the $c_i$.  Outside $S$ all
coefficients of $\phi^{(n)}_T$ are integral and the leading one is a unit.

By Fact~\ref{fact:np} for $B_W$, $\frac1{D_L}\sum_v\deg v\max_i
\frac{-v(c_i)}{q^i-1}=\Hv(W)$, which is positive because two elements of $W$
have a nonconstant ratio.  Subtracting the term $i=r$ (product formula for
$c_r$), there are a place $v$ and an index $i<r$ with
\begin{equation}\label{eq:gap}
  \frac{-v(c_i)}{q^i-1}>\frac{-v(c_r)}{q^r-1}.
\end{equation}
In particular $c_i\ne0$.  Let $p_i$ be the coefficient of $X^{q^i}$ in $P$
(so $p_1=-b$, $p_2=b$, $p_i=0$ for $i\ge3$).  The coefficient of $X^{q^i}$ in
$\phi^{(n)}_T$ is $a_{i,n}=c_i^N\bigl(t+(p_i/c_i)^N\bigr)$.  If $p_i=0$ or
$v(p_i/c_i)>0$, then $v(t+(p_i/c_i)^N)=v(t)$ for large $N$; if
$v(p_i/c_i)<0$, it is $Nv(p_i/c_i)<0$; if $v(p_i/c_i)=0$, write
$p_i/c_i=\zeta+\pi y$ with $\zeta$ a constant of the completion and $y$
integral, so $(p_i/c_i)^N=\zeta^N+\pi^Ny^N$; since $t$ is not constant,
$v(t+\zeta')$ is bounded over the finitely many constants $\zeta'$ of the
residue field, and so $v(t+(p_i/c_i)^N)$ is bounded above.  Hence
$-v(a_{i,n})\ge N(-v(c_i))-O_v(1)$.  Each local term of $\hmod$ minus
$-v(a_r)/(q^r-1)$ is nonnegative and the latter terms sum to zero, so
\[
  \hmod(\phi^{(n)})\ge\frac{\deg v}{D_L}\Bigl(\frac{N(-v(c_i))-O_v(1)}{q^i-1}
  -\frac{-v(t)+N(-v(c_r))}{q^r-1}\Bigr),
\]
which tends to infinity with $N$ by \eqref{eq:gap}.
\end{proof}

The point $x^N$ generates an $L$-rational cyclic submodule of order $a$, so
$W_S(L(C)/L)=0$ for it.  Thus for $r\ge3$ neither a rational point nor a
rational cyclic submodule of order of degree $r$ bounds the height; for $a=T^3$
and $r=3$ this contrasts with Claim~\ref{thm:F}(a).  Taking a multiple of
the marked point, the same holds for every order of degree less than $r$.
For squarefree orders, Theorem~\ref{thm:D}(b) and the present construction
show that degree $r+1$ is the exact threshold.

\section{Rank two: cyclic submodules of order \texorpdfstring{$T^m$}{T\^{}m}}
\label{sec:ranktwo}

In this section $\phi$ has rank two, $\phi_T=tX+gX^q+\Delta X^{q^2}$ and
$j=g^{q+1}/\Delta$.  Everything in this section is stated as a claim
(Section~\ref{subsec:status}): its numbered statements, the assertions made
in its running text, and the remark that ends it.

\subsection{Modular coordinates}

If a $T$-line of $\phi$ is generated by $1$, then $t+g+\Delta=0$, and with
$A_0=\Delta/t$,
\begin{equation}\label{eq:j-A0}
  \phi_T=tX-(t+\Delta)X^q+\Delta X^{q^2},\qquad j=t^q\frac{(1+A_0)^{q+1}}{A_0}.
\end{equation}
In the ring of additive polynomials $\phi_T=(\Delta\tau-t)(\tau-1)$, and the
quotient by the line is $(\tau-1)(\Delta\tau-t)$; its dual line is $\ker
(\Delta\tau-t)$, generated by $x_0$ with $x_0^{q-1}=t/\Delta$, and after
conjugation by $x_0$ the quotient has parameter
\begin{equation}\label{eq:dualparam}
  A_0^\vee=t^{q-1}/A_0 .
\end{equation}
Suppose the $T$-torsion is spanned by $1$ and $z$.  The monic additive
polynomial with this kernel is $(X^q-X)^q-(z^q-z)^{q-1}(X^q-X)$, so
$\Delta/t=(z^q-z)^{1-q}$.  Put $x=1/(z^{q-1}-1)$, which does not depend on
the choice of generators of the two lines; then $(z^q-z)^{q-1}=(x+1)/x^q$, and
the parameters of the lines $\langle1\rangle$ and $\langle z\rangle$ (each
normalized to be generated by $1$) are
\begin{equation}\label{eq:Apm}
  A^-=\frac{x^q}{x+1},\qquad A^+=\frac{(x+1)^q}{x},
\end{equation}
the second because exchanging the lines replaces $x$ by $-x-1$.  A cyclic
submodule of order $T^m$ is the kernel of a chain $\phi=\phi_0\to\phi_1\to
\dots\to\phi_m$ of quotients by $T$-lines that never returns along the dual
line.  At the vertex $\phi_i$ ($1\le i<m$) let $x_i$ be the parameter of the
pair (incoming dual line, outgoing line).  By \eqref{eq:dualparam} and
\eqref{eq:Apm}, consecutive parameters $x=x_i$, $y=x_{i+1}$ satisfy
\begin{equation}\label{eq:modrec}
  (x+1)^qy^q=t^{q-1}x(y+1),
\end{equation}
and the first line of $\phi$ has
\begin{equation}\label{eq:A0x1}
  A_0=t^{q-1}\frac{x_1+1}{x_1^q}.
\end{equation}
All $x_i$ lie in the field of definition of the submodule and differ from $0$
and $-1$.  Conversely, the outgoing line at a vertex is determined by
$z^{q-1}$, that is by $x_i$, and its defining polynomial $X^q-z^{q-1}X$ (after
normalizing the incoming line) is rational over any field containing the
coordinates.

\begin{claim}\label{lem:modheights}
$|h(y)-h(x)|\le(q-1)/q$ for consecutive parameters, and
$h(j)\le q(q+1)h(x_i)+2(q^2-1)+q$ for $i=1,2$.
\end{claim}

\begin{proof}
The maps $y\mapsto y^q/(y+1)$ and $x\mapsto x/(x+1)^q$ have degree $q$ over
$\Fq$, and $h(t^{q-1})=q-1$; this gives the first bound from
\eqref{eq:modrec}.  By \eqref{eq:j-A0}, $h(j)\le h(t^q)+(q+1)h(A_0)$, and by
\eqref{eq:A0x1}, $h(A_0)\le q-1+qh(x_1)$; so
$h(j)\le q(q+1)h(x_1)+q^2-1+q$, and the case $i=2$ follows from the first
bound.
\end{proof}

\subsection{The logarithmic bound}

Differentiating \eqref{eq:modrec}, with $q=0$ and $q-1=-1$ in the field,
\begin{equation}\label{eq:dlog}
  d\log x+d\log(y+1)=d\log t .
\end{equation}

\begin{claim}\label{thm:logshaf}
Let $\phi$ have rank two and good reduction outside a finite set $S$
containing the infinite places, and let a cyclic submodule of order $T^m$,
$m\ge3$, be defined over a finite separable $E/L$.  Then
\[
  h(j(\phi))\le H_{\log}:=q(q+1)\,s\,\bigl(\kappa_L+\sigma_S+W_S(E/L)+7\bigr)
  +2(q^2-1)+q .
\]
If $W\ge0$, $W_S(E/L)\le W$ and $N=\lfloor DH_{\log}\rfloor$ (with $W$ in place of
$W_S(E/L)$), the number of $L$-isomorphism classes of such $\phi$ is at most
\[
  \frac{(q^2-1)^{2g_L+|S|+1}q^{c_L}}{1-q^{-1/(q+1)}}\,(N+1)^{|S|-1}
  q^{N/(q+1)} .
\]
No hypothesis on $\End(\phi)$ is needed.
\end{claim}

\begin{proof}
Replace the submodule by its submodule of order $T^3$, and let $M\subseteq E$
be its field of definition.  Let $x=x_1$, $y=x_2$ and $K_0=k(x,y)\subseteq M$.
If $dx=dy=0$, then $dt=0$ by \eqref{eq:dlog}, and $d$ vanishes on $K_0$, which
is impossible by Lemma~\ref{lem:kerd}.  Let $R_0$ be the set of places of $K_0$ above the zeros and
poles of $t$ and the poles of $j$.  Outside $R_0$, $x,x+1,y,y+1$ are units:
if $v(t)=0$ and $j$ is integral, \eqref{eq:j-A0} forces $v(A_0)=0$, then
\eqref{eq:A0x1} gives $v(x+1)=qv(x)$, which forces $v(x)=v(x+1)=0$, and
\eqref{eq:modrec} gives $qv(y)=v(y+1)$, whence $v(y)=v(y+1)=0$.  If $dx\ne0$,
the argument of Lemma~\ref{lem:twounit} with the differential
$dx/(x(x+1))$, which has order at least $n-1$ at a pole of order $n$ of $x$
and at least $-1$ at the zeros of $x$ and $x+1$, gives
$h(x)\le\kappa_{K_0}+\sigma_{R_0}$; if $dy\ne0$ the same holds for $y$.
By Claim~\ref{lem:modheights},
\[
  h(j)\le q(q+1)(\kappa_{K_0}+\sigma_{R_0})+2(q^2-1)+q .
\]
Now $j$ is integral at the places of good reduction, so $R_0$ lies above
$R=S\cup\{v:v(t)>0\}$, and $M/L$ is unramified outside $R$
(Lemma~\ref{lem:goodplace}(i)).  By Lemma~\ref{lem:logRH}
(note $\kappa_{K_0}+\sigma_{R_0}\ge0$, as it bounds $h(x)$ or $h(y)$),
$\kappa_{K_0}+\sigma_{R_0}\le s(\kappa_L+\sigma_R+W_R(M/L))$.  At $v\notin S$
with $v(t)>0$, $w_v(M/L)\le w_v(L(\phi[T^3])/L)\le6v(t)$ by
Lemmas~\ref{lem:monotone} and~\ref{lem:goodplace}(ii); so
$\sigma_R+W_R(M/L)\le\sigma_S+1+W_S(E/L)+6$.  This proves the height bound.

For the count, $v(\Delta)\equiv0\pmod{q^2-1}$ at places of good reduction,
so as in the proof of Theorem~\ref{thm:shaf} the class of $\Delta$ modulo
$(q^2-1)$-st powers takes at most $(q^2-1)^{2g_L+|S|+1}$ values; fix a
representative.  The pole divisor $P_j$ of $j$ is supported on $S$, of degree
$n\le N$, and $(q+1)\divv g=\divv j+\divv\Delta$ gives
$g\in\cL(\lfloor(P_j-\divv\Delta)/(q+1)\rfloor)$, a space with at most
$q^{c_L+n/(q+1)}$ elements.  There are at most $(n+1)^{|S|-1}$ effective
divisors of degree $n$ supported on $S$.  Summing over $n\le N$ gives the
bound.
\end{proof}

\begin{claim}\label{prop:T2}
Let $N=p^n$, $x=t^N$, $A_0=t^{q-1}(x+1)/x^q$, $\Delta=tA_0$ and
$g=-(t+\Delta)$ over $k$.  The modules $\phi_T=tX+gX^q+\Delta X^{q^2}$ have a
$k$-rational cyclic submodule of order $T^2$, good reduction outside
$\{0,-1,\infty\}$, $\End_{\kbar}(\phi)=A$, separable $j$-invariant, and
$h(j)\ge N$.
\end{claim}

\begin{proof}
The line $\langle1\rangle$ is rational since $t+g+\Delta=0$.  At the quotient,
the dual line has parameter $t^{q-1}/A_0=x^q/(x+1)=A^-(x)$, so one of the $q$
other lines has parameter $x\in k$, and its defining polynomial is rational;
the composite kernel is cyclic of order $T^2$ and defined over $k$.  Since
$x+1=(t+1)^N$, $\Delta=t^q(t+1)^N/t^{qN}$ and $g$ are integral with $\Delta$ a
unit at every finite place other than $0,-1$.  At $t=-1$, $A_0$ has a zero of
order $N$, so $j$ has a pole of order $N$, $g$ is a unit and $v(\Delta)=N>0$;
Claim~\ref{lem:noCM} gives $\End_{\kbar}(\phi)=A$.
Finally $d\log A_0=(q-1)\,d\log t+N\,d\log(t+1)-qN\,d\log t$.  If $n\ge1$,
then $N$ and $qN$ vanish in the field and $d\log A_0=-d\log t$; if $n=0$,
then $N=1$ and $d\log A_0=d\log(t+1)-d\log t=-dt/(t(t+1))$.  In both cases
$d\log A_0\ne0$, so $d\log j=-d\log A_0/(1+A_0)\ne0$.
\end{proof}

\subsection{The bound without good reduction}

\begin{claim}\label{thm:nonlog}
Let $\phi$ have rank two, and let a cyclic submodule of order $T^m$ be
defined over a finite separable $M/L$, where $m\ge3$ if $q\ge3$ and $m\ge4$
if $q=2$.  Then $h(j(\phi))\le A_q\,s\max\{0,\kappa_L+\delta(M/L)\}+B_q$ with
$A_q,B_q$ as in Claim~\ref{thm:F}.
\end{claim}

\begin{proof}[Proof for $q\ge3$]
Let $x=x_1$, $y=x_2$, $K_0=k(x,y)\subseteq M$, and suppose first $\alpha=d\log
x\ne0$.  We claim that at every place $v$ of $K_0$, with $n=\max(0,-v(y))$,
\begin{equation}\label{eq:ordalpha}
  \ord_v\alpha\ge\frac{q-2}{q}\,n-2|v(t)| .
\end{equation}
Taking valuations in \eqref{eq:modrec},
$qv(x+1)+qv(y)=v(x)+v(y+1)+(q-1)v(t)$.
\begin{itemize}
\item If $n>0$ and $n+v(t)>0$: then $qv(x+1)-v(x)=(q-1)(n+v(t))>0$.  If
  $v(x)<0$ this reads $(q-1)v(x)>0$, and if $v(x)>0$ it reads $-v(x)>0$; so
  $v(x)=0$ and $v(x+1)=(q-1)(n+v(t))/q$.  Hence
  $\ord_v\alpha=\ord_vd(x+1)\ge(q-1)(n+v(t))/q-1$.  If $v(t)=0$ then $q\mid n$,
  and $(q-1)n/q-1\ge(q-2)n/q$; if $v(t)\ne0$ then $|v(t)|\ge1$ and
  $(q-1)(n+v(t))/q-1\ge(q-2)n/q+n/q-|v(t)|-1\ge(q-2)n/q-2|v(t)|$.
\item If $n>0$ and $n+v(t)\le0$: then $n\le|v(t)|$, and $\ord_v\alpha\ge-1\ge
  (q-2)n/q-2|v(t)|$.
\item If $n=0$ and $v(t)\ne0$: $\ord_v\alpha\ge-1\ge-2|v(t)|$.
\item If $n=0$ and $v(t)=0$: if $v(x)=0$, $\alpha$ is regular.  If $v(x)\ne0$
  then $v(y)\ge0$ and $v(y+1)=0$ (if $v(y+1)>0$ then $v(y)=0$ and the
  valuation identity gives $v(x)+v(y+1)=0$ when $v(x)>0$, or
  $(q-1)v(x)=v(y+1)$ when $v(x)<0$, both impossible); then the identity gives
  $q\mid v(x)$, and $\alpha$ is regular because $p\mid v(x)$.
\end{itemize}
Summing \eqref{eq:ordalpha} and using $\frac1{D_{K_0}}\sum_v\deg v\,|v(t)|=2$
gives $\frac{q-2}{q}h(y)\le\kappa_{K_0}+4$.
If $\alpha=0$ then $d\log(y+1)=d\log t\ne0$ by \eqref{eq:dlog}, since
otherwise $dx=dy=dt=0$ and $d$ would vanish on $K_0=k(x,y)$, contrary to
Lemma~\ref{lem:kerd}; and the substitution $(x,y)\mapsto
(-y-1,-x-1)$ preserves \eqref{eq:modrec}, so the same argument gives
$\frac{q-2}{q}h(x)\le\kappa_{K_0}+4$.  By Claim~\ref{lem:modheights},
$h(j)\le A_q(\kappa_{K_0}+4)+2(q^2-1)+q$.  Finally, with $K_s$ the separable
closure of $K_0$ in $M$, Riemann--Hurwitz and the purely inseparable step of
Lemma~\ref{lem:logRH} give $\kappa_{K_0}\le\kappa_{K_s}=p^a\kappa_M\le
s\max(0,\kappa_M)$, and $\kappa_M=\kappa_L+\delta(M/L)$.
\end{proof}

\begin{proof}[Proof for $q=2$]
Let $x,y,z$ be the parameters $x_1,x_2,x_3$ and put $a=1/(x+1)$, $b=1/z$,
$Y^2=y$, $\lambda=1/t$.  In characteristic two, \eqref{eq:modrec} for $(x,y)$
and $(y,z)$ become
\begin{equation}\label{eq:AS2}
  a^2+a=\lambda\Bigl(\frac{Y^2}{Y+1}\Bigr)^2,\qquad
  b^2+b=\lambda\Bigl(\frac{(Y+1)^2}{Y}\Bigr)^2 .
\end{equation}
Put $\xi=a(Y+1)+bY$.  Using \eqref{eq:AS2} one computes
$\xi^2+\xi=(Y^2+Y)(a+b)+\lambda$ and $(a+b)^2+(a+b)=
\lambda(1+(Y^2+Y)^{-1})^2$, and eliminating $a+b$,
\begin{equation}\label{eq:quartic}
  \xi^4+(Y^2+Y+1)\xi^2+(Y^2+Y)\xi+\lambda(Y^4+Y+1)+\lambda^2=0 .
\end{equation}
Let $K_1=k(x,y,z,Y)$, purely inseparable of degree at most two over
$K_0=k(x,y,z)\subseteq M$.  Put $\gamma=dt/t$, $\alpha=dY/Y+b\gamma$,
$\beta=dY/(Y+1)+a\gamma$.  From \eqref{eq:AS2}, $db=\gamma(b^2+b)$ and
$da=\gamma(a^2+a)$, so $\alpha=d\log(tbY)$ and $\beta=d\log(ta(Y+1))$, and
\begin{equation}\label{eq:xigamma}
  \xi\gamma=Y\alpha+(Y+1)\beta .
\end{equation}
At a place with $v(t)=0$ these forms are regular: at a zero of $Y$,
$v(b)=-v(Y)$ and $tbY$ is a unit; at a pole of $Y$, $v(b)=v(Y)$, so $tbY$ has
even valuation and its logarithmic differential is regular in characteristic
two; elsewhere $b$ is integral; and symmetrically for $\beta$.  At the other
places they have at most simple poles.  Hence for any two or three of these
forms, not all zero, the projective height of the tuple is at most
$\kappa_{K_1}+2$ (multiply by a fixed differential and use that the zeros and
poles of $t$ have normalized degree $2$).

If $\gamma=0$, then $dY\ne0$ (otherwise $da=db=0$ and $d$ vanishes on
$K_1=\Fq(t,Y,a,b)$, contrary to Lemma~\ref{lem:kerd}), and \eqref{eq:xigamma} gives $Y=\beta/(\alpha+\beta)$, so
$h(Y)\le\kappa_{K_1}+2$.  If $\gamma\ne0$, put $U=(\alpha+\beta)/\gamma$ and
$V=\beta/\gamma$, so $h(1:U:V)\le\kappa_{K_1}+2$ and $\xi=UY+V$.  Substituting
into \eqref{eq:quartic} gives a polynomial of degree at most $4$ in $Y$ with
leading coefficient $U^4+U^2+\lambda$, which is nonzero because its
differential is $d\lambda\ne0$, and with coefficient vector of height at most
$4h(1:U:V)+2$.  At a pole of the root $Y$, the leading term must tie another
term, which bounds the pole order by the local spread of the coefficients;
summing, $h(Y)\le4h(1:U:V)+2\le4\kappa_{K_1}+10$.  In both cases, by
Claim~\ref{lem:modheights} with $i=2$ and $h(y)=2h(Y)$,
$h(j)\le12h(Y)+8\le48\max(0,\kappa_{K_1})+128$.  Finally
$\kappa_{K_1}=\kappa_{K_0}/[K_1:K_0]$ and
$\kappa_{K_0}\le s\max(0,\kappa_M)$ as in the case $q\ge3$.
\end{proof}

\begin{proof}[Proof of Claim~\ref{thm:F}]
Parts (a), (b), (c) are Claims~\ref{thm:logshaf},
\ref{prop:T2} and~\ref{thm:nonlog}.
\end{proof}

By Claim~\ref{thm:nonlog}, a bound on $\delta(M/L)$ for the field of
definition of a single cyclic submodule of order $T^{m}$, $m\ge m_*$, bounds
$h(j)$, hence leaves finitely many $j$-invariants in $L$.

\section{Rank two: the different of individual division fields}
\label{sec:growth}

In this section $\phi$ has rank two.  Everything in it is stated as a claim
(Section~\ref{subsec:status}): its numbered statements and the assertions
made in its running text.  For a place $v$ and a finite separable
$M/L$ we write $\delta_v(M/L)=[M:L]^{-1}\sum_{w\mid v}f_wd_w$, so that
$\delta(M/L)=D^{-1}\sum_v\deg v\,\delta_v(M/L)$; for $M/L$ Galois this is the
local different exponent divided by the ramification index.

\subsection{Upper bounds}

\begin{claim}\label{lem:diff-upper}
Let $v$ be a place of $L$, $a_v=\max(0,v(t))$, $b_v=\max(0,-v(t))$ and
$J_v=\max(0,-v(j))$.  For $m\ge1$,
$w_v(F_m/L)\le2ma_v+\frac{2(q+1)}{q-1}J_v$, and the same bound holds for
$P_m$, $L(C_m)$, $L(x_m)$.  At a finite place of good reduction,
$\delta_v(F_m/L)\le2ma_v$.
\end{claim}

\begin{proof}
After a tame extension conjugate so that $g$ and $\Delta$ have valuations at
least $-b_v$, one of them equal to $-b_v$.  If $v(\Delta)=-b_v$, no
$T$-torsion point has a pole; otherwise $v(g)=-b_v$ and
$-v(j)=(q+1)b_v+v(\Delta)$, and by comparing terms every $T$-torsion point
has pole order at most $B_v=(J_v-qb_v)_+/(q(q-1))$.  As in the proof of
Lemma~\ref{lem:reverse-local}, lift a basis of $\phi[T]$ along chains
$\phi_T(x_i)=x_{i-1}$ with pole orders $h_i\le(h_{i-1}-b_v)_+/q$, so
$h_i\le B_vq^{1-i}$.  Multiplying $\phi_T(X)-x_{i-1}$ by a scalar of valuation
$\max(b_v,h_{i-1})$, the derivative (or that of the reciprocal polynomial)
bounds the increment of the normalized different by
$a_v+(h_{i-1}-b_v)_++(q^2-2)h_i$, since $v(t)+\max(b_v,h_{i-1})=a_v+(h_{i-1}
-b_v)_+$.  Summing over two chains of length $m$,
$\delta\le2ma_v+2(q^2-1)\Qq B_v\le2ma_v+\frac{2(q+1)}{q-1}J_v$.  The tame
base change does not increase the wild part, and Lemma~\ref{lem:monotone}
passes to subfields.  At a good place start from a good model, with all
$h_i=0$ and no extension.
\end{proof}

\begin{claim}\label{cor:diff-upper}
If $j\ne0$,
$\delta(P_m/L)\le1+2m+\bigl(2+\frac{2(q+1)}{q-1}\bigr)h(j)$, and
$\delta(F_m/L)\le1+\cB(\phi)+2m+\frac{2(q+1)}{q-1}h(j)$.  If $\phi$ has good
reduction outside $S$, then $W_S(F_m/L)\le2m\theta_S+\frac{2(q+1)}{q-1}h(j)$.
\end{claim}

\begin{proof}
The tame part of $\delta_v$ is less than $1$.  For $P_m$: at a finite place
where $j$ is a unit, conjugation by $u$ with $u^{q-1}=1/g$ gives the model
$tX+X^q+j^{-1}X^{q^2}$, defined over $L_v$ with good reduction, and it differs
from $\phi$ by a twist by a character with values in $\Fq^\times$, which acts
on $\phi[T^m]$ by scalars; so the projective representations agree, $P_m/L$ is
unramified at such a place if $v(t)=0$, and has $\delta_v\le2ma_v$ if
$v(t)>0$.  The remaining places are the infinite ones and the zeros and poles
of $j$, of normalized degree at most $1+2h(j)$.  Claim~\ref{lem:diff-upper}
and $\frac1D\sum_v\deg v\,J_v\le h(j)$, $\frac1D\sum\deg v\,a_v=1$ give the
first two bounds; the third is the sum of Claim~\ref{lem:diff-upper} over $S$.
\end{proof}

\begin{claim}\label{lem:radical}
For a point $x_m$ of exact order $T^m$,
$\cB(\phi)\le1+h(j)+2\delta(L(x_m)/L)$.
\end{claim}

\begin{proof}
The places with $v(t)>0$ contribute at most $1$, and the finite poles of $j$
at most $h(j)$.  Let $v$ be a finite place of bad reduction with $v(t)=0$
and $j$ integral, and $u$ with $u^{q^2-1}=\Delta^{-1}$.  Then $u^{-1}\phi u$
has leading coefficient $1$ and $q$-coefficient of $(q+1)$-st power $j$, so
it has good reduction.  If $(q^2-1)\mid v(\Delta)$ a scalar in $L_v$ would
give good reduction over $L_v$; so some $\sigma\in I_v$ has
$\sigma(u)=\zeta u$ with $\zeta\ne1$ a root of unity of order prime to $p$.
Every nonzero torsion point of $u^{-1}\phi u$ of order $T^m$ is a unit, so if
$\sigma$ fixed a conjugate $x$ of $x_m$, then $x'=u^{-1}x$ would satisfy
$\sigma(x')=\zeta^{-1}x'$, impossible modulo $\fm$.  So every place of
$L(x_m)$ above $v$ has $e_w\ge2$, hence $d_w\ge e_w/2$ and $\delta_v\ge1/2$.
\end{proof}

\subsection{The local lower bound}

Fix a place $v$ with $v(t)>0$, let $K=L_v$, $k_t=\Fq((t))$, $K_s$ the
separable closure of $k_t$ in $K$ and $e_s=e(K_s/k_t)$.  We write $O(1)$ for
quantities bounded in terms of $q$ and $K$ only.

\begin{claim}\label{lem:carlitz}
After adjoining $b$ with $-\Delta b^{q-1}=1$, the field $K(b,\phi[T^m])$
contains the field generated by a point of exact order $T^m$ of the Carlitz
module $C_T=tX+X^q$, and $\delta(K(b,\phi[T^m])/K)\ge e_sm-O(1)$.
\end{claim}

\begin{proof}
Choose compatible bases $x_i,y_i$ of $\phi[T^i]$ ($\phi_T(x_i)=x_{i-1}$,
$x_0=0$) and in the ring of truncated series modulo $U^m$ put
$X=\sum_ix_iU^{i-1}$, $Y=\sum_iy_iU^{i-1}$, with $\tau$ acting on
coefficients.  Then $\phi_TX=UX$ and $\phi_TY=UY$, and the Moore determinant
$W=X\,\tau Y-Y\,\tau X$ satisfies $\tau W=((t-U)/\Delta)W$, with
constant coefficient $x_1y_1^q-y_1x_1^q$, nonzero by
Lemma~\ref{lem:moore-product}.  Then $W'=W/b$ satisfies
$tW'+\tau W'=UW'$, so its coefficients form a Carlitz division chain whose
first term is nonzero.  The polynomial of points of exact order $T^m$ of the
Carlitz module is $C_{T^{m-1}}(X)^{q-1}+t$, which is Eisenstein over $k_t$;
its derivative at a root has valuation $(m-1)+(q-2)/(q-1)$, so
$\delta(k_t(C[T^m])/k_t)=m-1/(q-1)$.  By transitivity,
$\delta(K_s(C[T^m])/K_s)\ge e_s(m-1/(q-1))-\ord_{K_s}\fD_{K_s/k_t}$.  If
$K/K_s$ is purely inseparable of degree $p^a$, the $p^a$-th power map is an
isomorphism from $(K,K(C[T^m]))$ onto $(K_s,K_s(C[T^m]))$, and preserves
normalized differents.  Monotonicity gives the claim.
\end{proof}

\begin{claim}\label{lem:scalar}
$\delta_v(P_m/L)\ge e_sm-O(1)$, uniformly in $\phi$.
\end{claim}

\begin{proof}
Let $K'$ be the compositum of $K(b)$ with the tame extension of
Claim~\ref{lem:diff-upper}; $e(K'/K)$ is bounded in terms of $q$, and in the
new coordinates $g$ and $\Delta$ are integral, one of them a unit.  Let
$E=K'(\phi[T^m])$ and $D_P=K'P_m$, so $\Gal(E/D_P)$ consists of scalar
matrices.  By Claim~\ref{lem:carlitz}, $\delta(E/K')\ge e_sm-O(1)$; since
$K'P_m/P_m$ and $K'/K$ are tame, it suffices to show $\delta(E/D_P)=O(1)$.

\emph{Case I: $g$ a unit, $v(\Delta)>0$.}  The Newton polygon gives a
$T$-torsion point $z_1$ of pole order $B=v(\Delta)/(q^2-q)$.  For $0<-v(x)=h<B$
the term $gx^q$ strictly dominates in $\phi_T(x)$, so lifts $z_i$ with
$\phi_T(z_i)=z_{i-1}$ can be chosen with pole orders exactly $Bq^{1-i}$.  If
$c=\sum_{j<m}c_jT^j$ is a scalar acting on $\phi[T^m]$ through Galois, then
$\phi_c(z_m)=\sum_jc_jz_{m-j}$ has pole order $Bq^{1-m+j_0}$ for the largest
$j_0$ with $c_{j_0}\ne0$; Galois preserves pole orders, so $j_0=0$ and
$c\in\Fq^\times$.  Thus $E/D_P$ is tame and $\delta(E/D_P)<1$.

\emph{Case II: $g$, $\Delta$ units.}  The reduction of $\phi_{T^m}$ has $q^m$
distinct roots, the reductions of $T^m$-torsion points; choose $z$ whose
reduction has exact order $T^m$.  A scalar $c$ in inertia satisfies
$\phi_c(z)\equiv z$ modulo $\fm$, so $c\equiv1\pmod{T^m}$: $E/D_P$ is
unramified.

\emph{Case III: $\Delta$ a unit, $v(g)>0$.}  All nonzero $T$-power torsion
points have positive valuation.  For a chain of points $z_i$ of exact order
$T^i$ put $u_i=v(z_i)$ and $e=v(t)$.  Then $u_1\le e/(q-1)$ by the Newton
polygon, and inductively $u_i\le u_{i-1}/q$: if $u_i\le e/(q-1)$ every term of
$\phi_T(z_i)$ has valuation $\ge qu_i$, and $u_i>e/(q-1)$ would force
$u_{i-1}>qe/(q-1)$.  The valuation of the scaled $g$, if positive and finite,
lies in a lattice $\frac1{N_q}\mathbb{Z}$ with $N_q$ depending only on $q$, so
$v(g)\ge1/N_q$.  Hence there is $i_0$ depending only on $q$ and $e$ such that
for $i\ge i_0$ both $q^2u_i\le e+u_i$ and $q^2u_i\le v(g)+qu_i$; then the
term $\Delta z_i^{q^2}$ has the least valuation and $u_i\le u_{i-1}/q^2$.
Therefore every point of exact order $T^j$ has valuation at most $Cq^{-2j}$,
with $C$ depending only on $q$ and $K$.  For a scalar $c\ne1$ in inertia, let
$j=m-v_T(c-1)$; then $\phi_c(z_m)-z_m=\phi_{c-1}(z_m)$ has exact order $T^j$,
and there are at most $q^j$ scalars with a given $j$.  By Hilbert's formula
$d=\sum_{\sigma\ne1}i_G(\sigma)$ (in the proof of Fact~\ref{fact:local}(i);
see also \cite[IV, \S1, Prop.~4]{Ser79}),
with the ramification number of $\sigma$ bounded above by $v(\sigma z_m-z_m)$,
$\delta(E/D_P)\le\sum_{j=1}^mq^jCq^{-2j}\le C/(q-1)$.
\end{proof}

\subsection{From the projective field to one line}

Now let $\End_{\kbar}(\phi)=A$ and let $I=I(q,D)$ be the index bound
$C(q,D)$ of \cite[Theorem~A(a), proved in \S12]{Bak26a}; projecting
$\GL_2(\Ahat)\to\GL_2(R_m)$, $R_m=A/T^m$, the group
$G_m=\rho_{\phi,T^m}(G_L)$ has index at most $I$ in $\GL_2(R_m)$.  The orbit $\Omega$ of $C_m$ under $G_m$
has $|\Omega|\ge I^{-1}(q^m+q^{m-1})$.

\begin{claim}\label{lem:fixedlines}
Let $\sigma\in\GL_2(R_m)$ be scalar modulo $T^{m-j}$ but not modulo
$T^{m-j+1}$, with $j\ge1$.  Then
$|\Fix_\Omega(\sigma)|/|\Omega|\le b_j:=\min(1,4Iq^{-\lceil j/2\rceil})$.
\end{claim}

\begin{proof}
A line through $(1,z)$ is fixed by $\sigma=\begin{pmatrix}\alpha&\beta\\
\gamma&\epsilon\end{pmatrix}$ iff $\gamma+(\epsilon-\alpha)z-\beta z^2\equiv0
\pmod{T^m}$.  The coefficients are divisible by $T^{m-j}$, and after dividing
we get a primitive polynomial of degree at most two to be solved modulo $T^j$.
If its quadratic coefficient is a unit, a solution is within $T$-adic distance
$\lceil j/2\rceil$ of one of the two roots, which gives at most
$2q^{j-\lceil j/2\rceil}$ classes; if not, either the linear coefficient is a
unit and there is one solution, or there is none.  Lifting to $R_m$ and using
the second chart, $|\Fix_{\PP^1(R_m)}(\sigma)|\le4q^{m-\lceil j/2\rceil}$, and
$|\Omega|\ge q^m/I$.
\end{proof}

\begin{claim}\label{prop:transfer}
Put $b_0=1$ and $\mu_c=b_c-b_{c+1}$.  Then
$\delta_v(L(C_m)/L)\ge\sum_{c=0}^{m-1}\mu_c\,\delta_v(P_{m-c}/L)$.
\end{claim}

\begin{proof}
Let $J$ be the inertia group at a prime of $F_m$ above $v$ and $i(\sigma)$ the
ramification numbers of Hilbert's formula.  Write $\Omega=G_m/H$.  For each
coset $gH$ the conjugate field $g(L(C_m))$ is the fixed field of
$gHg^{-1}$, and by Hilbert's formula and transitivity its different at the
prime below is $\sum_{\sigma\in J\setminus gHg^{-1}}i(\sigma)$ in the
valuation of $F_m$.  Averaging over the cosets (each place $w$ of $L(C_m)$
above $v$ occurs for $e_wf_w$ of them) gives
\[
  \delta_v(L(C_m)/L)=\frac1{|J|}\sum_{1\ne\sigma\in J}i(\sigma)
  \Bigl(1-\frac{|\Fix_\Omega(\sigma)|}{|\Omega|}\Bigr),
\]
and in the same way $\delta_v(P_{m-c}/L)$ is $|J|^{-1}\sum i(\sigma)$ over
the $\sigma\in J$ that are not scalar modulo $T^{m-c}$.  The $\mu_c$ are
nonnegative with sum $1$.  For $\sigma$ as in Claim~\ref{lem:fixedlines},
$\sigma$ is not scalar modulo $T^{m-c}$ exactly when $c<j$, and
$\sum_{c<j}\mu_c=1-b_j\le1-|\Fix_\Omega(\sigma)|/|\Omega|$; for scalar
$\sigma$ both sides vanish.  Compare termwise.
\end{proof}

\begin{claim}\label{cor:linegrowth}
$\delta(L(C_m)/L)\ge m/s-O_{q,L}(1)$, and if $S\supseteq\{v:v(t)<0\}$ is
finite, $W_S(L(C_m)/L)\ge\theta_Sm/s-O_{q,L}(1)$.
\end{claim}

\begin{proof}
By Claim~\ref{lem:scalar}, Claim~\ref{prop:transfer},
$\sum_{c<m}\mu_c=1-b_m$ and $\sum_c c\mu_c=\sum_{j\ge1}b_j<\infty$,
$\delta_v(L(C_m)/L)\ge e_sm-O(1)$, the constant depending on $q$, $L_v$ and
$I$.  The local inseparable degree of $L_v/k_t$ equals $s$ for every $v$ with
$v(t)>0$, so $v(t)=se_s(v)$ and $\frac1D\sum_{v(t)>0}e_s(v)\deg v=1/s$.  This
gives the first bound; for the second use $w_v\ge\delta_v-1$ and
$\frac1D\sum_{v\in S,v(t)>0}e_s(v)\deg v=\theta_S/s$.
\end{proof}

\subsection{Proof of Claim~\ref{thm:G}}

Since $\End_{\kbar}(\phi)=A$, $j\ne0$ (if $g=0$ the scalars $\mathbb
F_{q^2}$ are endomorphisms).  The degrees: $\PP^1(R_m)$, the primitive vectors
of $R_m^2$, $\PGL_2(R_m)$ and $\GL_2(R_m)$ have $\asymp q^m,q^{2m},q^{3m},
q^{4m}$ elements, and a subgroup of index at most $I$ has orbits at least
$1/I$ of the full size.  Upper bounds for $\delta$: $L(C_m)\subseteq P_m$ and
$L(x_m)\subseteq F_m$, so Claim~\ref{cor:diff-upper} and
Lemma~\ref{lem:monotone} apply.  Lower bounds: each of the four fields
contains a field $L(C_m)$, so Claim~\ref{thm:nonlog} gives $h(j)\ll1+\delta$
and Claim~\ref{cor:linegrowth} gives $m\ll1+\delta$; for $L(x_m)$ and
$F_m$, Claim~\ref{lem:radical} gives $\cB\ll1+h(j)+\delta$.  As $m\ge m_*\ge3$,
$1\ll m$.  For the last statement, the upper bound is
Claim~\ref{cor:diff-upper} with Lemma~\ref{lem:monotone}, and the lower
bounds are Claim~\ref{thm:logshaf} (which needs only $m\ge3$) and
Claim~\ref{cor:linegrowth}.  \qed

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\begingroup\raggedright

\endgroup

\end{document}